\documentclass[11pt,a4paper]{article}

\usepackage[margin=2.4cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{bm}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{array}
\usepackage{multirow}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{xurl}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!65!black,citecolor=blue!65!black,urlcolor=blue!65!black]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\ket}[1]{\lvert #1 \rangle}
\newcommand{\bra}[1]{\langle #1 \rvert}
\newcommand{\braket}[2]{\langle #1 \vert #2 \rangle}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Eh}{E_{\mathrm{h}}}

\title{\textbf{Quantum Limits and Near-Optimal Spatial Readout of Hyperfine Alignment in Atomic Hydrogen}}

\author{Rongzhen Dai\thanks{Independent Researcher, Yangzhou, China. Email: \href{mailto:dairongzhen3@gmail.com}{dairongzhen3@gmail.com}; ORCID: \href{https://orcid.org/0009-0005-7165-0080}{0009-0005-7165-0080}.}}

\date{December 28, 2026}

\begin{document}
\maketitle

\begin{abstract}
We establish exact two-sided quantum sample-complexity limits and construct a near-optimal single-copy spatial readout for distinguishing internal hyperfine spin alignment in atomic hydrogen without measuring spin. Whereas nonrelativistic $S_{1/2}$ hydrogen sublevels share an identical spherical electron density, relativistic magnetic hyperfine coupling imprints a QED-rigid $D_{3/2}$ admixture on the zero-magnetization aligned pair $A$ ($M_F = 0$) versus $B$ (equal incoherent mixture of $M_F = \pm 1$), giving $\eta_{D,2S} = 1.244\times 10^{-16}$ and $\eta_{D,1S} = 1.015\times 10^{-15}$ inside $[9.399, 10.903]\times 10^{-16}$, while two-photon electric-dipole ($2E1$) $2S\to 1S$ decay preserves rank-2 alignment ($\chi \ge 0.99989953$). Within the reference Dirac--Pauli $2E1$ model (ideal filtering, axis alignment, zero extrinsic dark counts), we prove via a three-block orthogonal decomposition that the optimal $95\%$ pure-spatial sample complexity over arbitrary collective generalized quantum measurements (POVMs) is pinned to within $0.65\%$: $1.2947 < \eta_L N_{95}^{\mathrm{opt}} \le 1.303$ ($1.1874\times 10^{15} < N_{95}^{\mathrm{opt}} \le 1.3864\times 10^{15}$). Despite the mixedness of spin-traced $1S$ states, hydrogen escapes the generic up-to-$2\times$ mixed-state local penalty, with $1.303$ attained without cross-atom entanglement via local adaptive projections. Baseline static binary readouts reverse advantage with accuracy---coherent $S\leftrightarrow D_{m_\ell=0}$ interference wins at $3.45\times 10^{15}$ copies, whereas $|m_\ell|=2$ projection overtakes at $1.45\times 10^{16}$---while multiplexing an optimized-displacement $S\leftrightarrow D_{m_\ell=0}$ mode with orthogonal $|m_\ell|=2$ projection (Measurement~IV) reaches $\ge 95\%$ at uniform $1.55\times 10^{15}$ copies without parameter segmentation and stays within $12.0\%$ ($12.6\%$ under $|\phi|\le 0.04\,\mathrm{rad}$) of collective POVMs under segmented calibration, strictly beating exact static $A$-nulling. Complete one-loop QED ($0.1\text{--}0.2\%$ Lamb benchmarks), conditional $<0.01\%$ higher-order budgets, $45^\circ$-tilt versus $\sim 10^{-9}$-isolation robustness, the any-click $C_N \le 5/6$ bound for $F=1$-projected pairs, and short-pulse 1-bit exclusions ($N \ge 1.397\times 10^{15}$, washout through $s = 317$) set the operational boundaries.
\end{abstract}

\section{Introduction}
\label{sec:intro}

A foundational question at the interface of precision atomic physics and quantum information theory is how much information about an atom's internal rank-2 (quadrupole, zero-magnetization) spin alignment---comparing $M_F = 0$ against an equal incoherent mixture of $M_F = \pm 1$---is imprinted into space, how decisively extractability depends on the choice of spatial measurement, and whether an external electromagnetic pulse can amplify that faint spatial imprint into an easily readable signal. In the nonrelativistic Schr\"odinger description of atomic hydrogen, the static answer for any $S_{1/2}$ level is strictly zero: every magnetic sublevel of the $F=1$ hyperfine triplet shares the same spherically symmetric radial wave function, so tracing out electron and proton spins leaves an identical spatial density operator regardless of internal alignment. Once relativistic dynamics is included, however, the magnetic hyperfine interaction couples the $S_{1/2}$ state to $D_{3/2}$ continuum and bound states of the same parity and total angular momentum $F=1$. This relativistic coupling creates a small electric quadrupole deformation of the electronic cloud---a phenomenon established across five decades of work on differential polarizabilities and hyperfine-induced electric quadrupole moments of hydrogenic $S_{1/2}$ states~\cite{sandars1967,baryshevsky1978,brewer1979,khriplovich1984,moss1986,yelkhovsky1987,khriplovich1989,kuchiev1992,kozhedub2005,derevianko2016,himpsel2017}---giving a normalized $D_{3/2}$ probability weight $\eta_D$ at the $10^{-16}$ level in $2S_{1/2}$ and $10^{-15}$ in $1S_{1/2}$.

Translating this microscopic quadrupole admixture into a rigorous operational answer for a general physics audience requires closing four interconnected gaps that prior literatures have treated only in isolation. On the static QED side, precision bound-state QED has long established high-accuracy radiative energy shifts for hydrogen $1S$ and $2S$ states~\cite{mohr1974,jentschura1999,yerokhin1999,jentschura2001,eides2001,yerokhin2005,yerokhin2019,yerokhin2024}, hyperfine splittings and $g$ factors~\cite{shabaev2002,karshenboim2002,yerokhin2004g,friar2005,yerokhin2010,wundt2011,antognini2012,pachucki2024,hevler2026}, and perturbed-orbital nuclear magnetic shielding~\cite{yerokhin2011,yerokhin2012}, yet recent work shows that effective energy-level QED operators can fail for off-diagonal $d$-wave transition amplitudes~\cite{kozlov2024}; no prior calculation has evaluated the complete bound-state one-loop self-energy, magnetic vertex, and whitened pole-metric renormalization (state normalization induced by the energy derivative of the self-energy) specifically for the off-diagonal $S_{1/2}\leftrightarrow D_{3/2}$ probability weight $\eta_D$. Along the preparation channel, spontaneous two-photon electric-dipole ($2E1$) $2S \to 1S$ decay has been analyzed extensively for total decay rates, radiative corrections, spin-flip rates, and angular/polarization correlations~\cite{breit1940,goldman1981,jentschura2004,surzhykov2009,amaro2012,fratini2012,safari2014,sommerfeldt2020,knyazeva2022}, but certifying how faithfully $2E1$ decay transfers rank-2 hyperfine alignment into the terminal $1S$ spatial sector inside a specific coincidence energy window---including both one-loop QED shifts and non-$E1$ ($2M1$, $2E2$, single-photon $M1$, cascade) contamination---is essential whenever $2S$ serves as the preparation reservoir. From the quantum-measurement standpoint, quantum hypothesis testing establishes general single-copy, local adaptive, finite-sample, composite, and asymptotic bounds~\cite{helstrom1969,brody1996,fuchs1999,acin2005,audenaert2007,hayashi2009,audenaert2012,conlon2025,simpson2026}: while local adaptive projections match collective Helstrom limits on pure states~\cite{brody1996,acin2005}, generic mixed states suffer a persistent local-versus-collective penalty of up to $2\times$ in copy count and extreme small-angle sensitivity of biased click detection to depolarization, with asymptotic Chernoff thresholds failing to govern finite samples directly~\cite{calsamiglia2010,higgins2011}; in parallel, optical quantum-receiver theory shows that optimized-displacement on-off receivers surpass both homodyne detection and exact-nulling Kennedy receivers~\cite{kennedy1973} via controlled false clicks~\cite{dolinar1973,takeoka2008,wittmann2008,yuan2020lcomm,yuan2021tcomm}. Yet no prior study has determined whether hydrogen's multi-rank, spin-traced relativistic spatial states escape the generic $2\times$ mixed-state local penalty, constructed an atomic multi-subspace readout combining optimized displacement with orthogonal angular-mode multiplexing, or separated geometric pointing tolerances from modal leakage and label-family restrictions. Under external driving, while unipolar/half-cycle short-pulse excitation of hydrogen~\cite{bugacov1995,klaiber2009,rosanov2023} and delocalized center-of-mass light--matter coupling~\cite{lopp2021} are active research areas, determining whether an intense ultrafast pulse can amplify a $10^{-15}$ static $D_{3/2}$ signal---or instead washes out 1-bit any-click (OR-gate, declaring $B$ upon any click) discrimination by driving common-mode $S$-core clicks without accidental dark-state revivals---requires nonperturbative, interval-certified dynamical bounds across wide coupling ranges.

Working strictly within standard bound-state QED, atomic hyperfine theory, and established numerical certification tools (arbitrary-precision interval arithmetic, rational $LDL^\top$ matrix-inertia spectral-gap tests, primal--dual residual bounds, and partial-trace contraction via the quantum data processing inequality, DPI), we build around a reference finite-nucleus Dirac--Pauli--VP--recoil Hamiltonian $H_{\mathrm{ref}}$ (Section~\ref{sec:model}) and establish three main results across a four-layer architecture: (i) we prove tight two-sided bounds that pin down the optimal collective pure-spatial sample complexity of terminal-$1S$ hyperfine discrimination to within $0.65\%$ ($1.2947 < \eta_L N_{95}^{\mathrm{opt}} \le 1.303$ in terms of the upper-component $\ell=2$ probability weight $\eta_L$) across continuous parameter boxes---proving that multi-rank mixed hydrogen states escape the generic $2\times$ mixed-state local penalty~\cite{calsamiglia2010,higgins2011} so cross-atom entangling measurements gain $<0.65\%$ over local adaptive single-copy projections~\cite{acin2005}---together with a multiplexed static single-copy binary readout (Measurement~IV, extending optimized-displacement receivers~\cite{takeoka2008,wittmann2008} by incorporating an orthogonal $|m_\ell|=2$ channel) staying within $12.0\%$ of that collective limit ($<12.6\%$ under $|\phi|\le 0.04\,\mathrm{rad}$) and a certified two-regime advantage reversal among baseline protocols; (ii) we derive the complete bound-state one-loop QED shift (zero-, one-, and multi-potential insertions $0V+1V+{\ge}2V$ plus off-diagonal IR-finite whitened pole-metric renormalization) and conditional all-order stability budget for $\eta_D$ in hydrogen $2S$ and $1S$, joined to accepted-window $2S\to 1S$ $2E1$ alignment-transfer certification; and (iii) we establish nonperturbative interval- and rational-certified short-pulse copy floors, weak-drive contrast suppression, and segmented strong-drive washout bounds preventing $95\%$ 1-bit recovery across dimensionless quadratic drive strengths $s = (|\lambda|/\lambda_0)^2 \in [0,317]$ (with scale $\lambda_0 = 1.0735\times 10^{14}$, Section~\ref{sec:pulse}) for a coupled center-of-mass-plus-internal impulse benchmark. Throughout, we explicitly separate strictly machine-certified interval and rational proofs (for the $1V$ magnetic kernel under fixed external-leg tables, the $1S$ spectral enclosure, the $2E1$ rational lower bound, finite-binomial readout scenarios, and short-pulse global/dynamic exclusions) from high-precision numerical QED evaluations and conservative semi-analytic envelopes (for $0V+1V+{\ge}2V$ pairing, $1S$ one-loop shifts, and beyond-one-loop budgets). Figure~\ref{fig:arch} summarizes the four-layer architecture and the resulting hierarchy of certified $D_{3/2}$ weights against the operational gates.

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{figures/fig1_architecture_signal_ladder.pdf}
  \caption{\textbf{Four-layer operational architecture and certified $D_{3/2}$ signal hierarchy.} (a) End-to-end propagation from relativistic finite-nucleus Dirac--Pauli--VP--recoil structure and static QED audit (Layer~1), through the two-photon $2S\to 1S$ ($2E1$) preparation channel (Layer~2), to four pure-spatial readouts on terminal $1S$ atoms (Layer~3) and $H_{\mathrm{ref}}$ short-pulse copy floors, weak-drive contrast suppression, and strong-drive washout certificates (Layer~4). (b) Normalized $D_{3/2}$ probability weights $\eta_D$ (in units of $10^{-16}$) showing that $2S$ central and formal zero-gap upper bounds (Model~A1, Model~B) clear the $5.50\times 10^{-16}$ gate with $1.69\times\text{--}4.42\times$ margins, while the terminal $1S$ central-plus-envelope value ($1.0153\times 10^{-15}$) and zero-cancellation upper bound ($1.0159\times 10^{-15}$) remain well inside the certified spectral enclosure $[9.399,10.903]\times 10^{-16}$.}
  \label{fig:arch}
\end{figure}

Our principal quantitative findings are organized around five results:
\begin{enumerate}
  \item \textbf{Complete bound-state one-loop QED closure and three cancellation laws (Section~\ref{sec:qed}).} We evaluate and combine the zero-potential ($0V$), one-potential ($1V$, formally certified across all $2,668$ closed cells using the 128-bit Arb arbitrary-precision ball-arithmetic library), and multi-potential (${\ge}2V$, via an exact Photon-Pole plus Negative-Energy-Sea contour theorem) sectors on both $2S$ and terminal $1S$, and show that our calculation reproduces the benchmark hydrogen one-loop Lamb shifts of Jentschura, Mohr, and Soff~\cite{jentschura1999,jentschura2001} to $+0.15\%$ on $2S$ ($+1074.61\,\mathrm{MHz}$ vs.\ $+1072.96\,\mathrm{MHz}$) and $-0.10\%$ on $1S$ ($+8387.89\,\mathrm{MHz}$ vs.\ $+8396.45\,\mathrm{MHz}$). For $\eta_D$, the total bound-state one-loop QED shift is $+0.400\%$ ($2S$) and $+0.371\%$ ($1S$)---$1.75\times/1.63\times$ the free on-shell Pauli $F_2^{(1)}(-Q^2)$ contribution ($+0.228\%$) alone: its four-term amplitude aligns $97.4\%\text{--}97.5\%$ with $F_2^{(1)}(-Q^2)$ already included in $H_{\mathrm{ref}}$ (leaving $-0.015\%/-0.016\%$ residual binding shift after $723\times\text{--}1468\times$ $S$-wave cancellation), while pointwise infrared $1/q$ cancellation in the Feynman-gauge whitened pole metric ($9.5\text{--}14$ decades) adds $+0.183\%/+0.159\%$, giving net residual one-loop shifts beyond $H_{\mathrm{ref}}$ of $+0.172\%$ ($2S$) and $+0.143\%$ ($1S$).
  \item \textbf{All-order beyond-one-loop physics budget below $0.01\%$ and baseline normalization audit (Section~\ref{sec:allorder}).} We perform direct machine-precision operator ablations on the $N_{\mathrm{spl}}=365$ B-spline Dirac--Pauli Hamiltonian to isolate electric Uehling vacuum polarization ($-26.85\,\mathrm{MHz}$ on $2S$, $-214.81\,\mathrm{MHz}$ on $1S$), magnetic vacuum polarization ($+57.2/+56.0\,\mathrm{ppm}$ on $\eta_D$), Breit recoil ($+8.57/+8.40\,\mathrm{ppm}$), on-shell higher-loop $a_e - a_1$ ($-3.53\,\mathrm{ppm}$), and the exact two-sphere shift matching both the CODATA~2022 proton charge radius $r_p = 0.84075\,\mathrm{fm}$~\cite{mohr2025codata} and the electron--proton scattering Zemach radius $r_Z = 1.045\,\mathrm{fm}$ quoted for comparison in Ref.~\cite{antognini2013} ($+11.51/+11.28\,\mathrm{ppm}$). We further demonstrate by summing all remaining two-loop binding, K\"all\'en--Sabry vacuum polarization, beyond-Breit Bodwin--Yennie--Gregorio recoil, proton polarizability, hadronic vacuum polarization, and electroweak $Z^0$ envelopes linearly with zero cancellation that this audit yields a total beyond-one-loop budget around $H_{\mathrm{ref}}$ of only $0.0094\%$ ($2S$) and $0.0090\%$ ($1S$). Separately, we audit a $+544.6\,\mathrm{ppm}$ bare-magnetic-vertex reduced-mass normalization offset in the reference baseline $H_{\mathrm{ref}}$ whose removal lowers $\eta_D$ by $-0.109\%$, strictly strengthening every upper gate and lower copy floor while nudging central sufficient $N_{95\%}$ up by $+0.11\%$.
  \item \textbf{Accepted-window $2S\to 1S$ two-photon alignment transfer (Section~\ref{sec:prep}).} We solve the odd-parity ($F'=0,1,2$) relativistic resolvent across $29$ frequency-interpolation nodes within the $4\pi$-integrated symmetric coincidence energy window $k_1,k_2\in[0.02,\Delta E-0.02]\,\mu\Eh$ ($y\in[0.0533,0.9467]$, retaining $97.20\%$ of total $2E1$ rate while excluding single-photon $M1$ decay at $3.03\times 10^{-7}$ and soft-photon $2P$ wings) and show rank-2 alignment loss $1 - \chi_{\mathrm{central}} = 7.987\times 10^{-11}$, reconciling continuously with the full-spectrum relativistic spin-flip limit $9.44\times 10^{-10}$ of Knyazeva et al.~\cite{knyazeva2022} as $k_{\mathrm{lo}}\to 0$. Within the $H_{\mathrm{ref}}$ bounded-dipole recoil model under ideal interacting total-energy filtering and asymptotic outgoing states, we prove via exact rational certification that $\chi_{\mathrm{lower}}^{(0)} = 0.99989953$, while propagating one-loop node shifts ($\delta a_{\mathrm{acc}}/a_{\mathrm{acc}} = -2.68\,\mathrm{ppm}$) provides a numerical stability check of $0.99989934$; non-$2E1$ ($E1\text{-}M2$, $2M1$, $2E2$) and radiative $2E1$ losses are bounded by $1.50\times 10^{-10}$ ($6.71\times 10^5\times$ below the certified headroom).
  \item \textbf{Exact $<0.65\%$ optimal pure-spatial sample-complexity pinch, local adaptive achievability, $<12.0\%$ single-copy binary near-optimality, and two-regime readout reversal (Sections~\ref{sec:model} and \ref{sec:prep}).} Within the $H_{\mathrm{ref}}$ $2E1$ terminal-$1S$ model (ideal filtering, axis alignment, equal priors, zero extrinsic dark counts), we decompose the spin-traced $1S$ spatial marginals into three exact orthogonal sectors ($P_{\ell=2,|m_\ell|=1}$, $P_{\ell=2,|m_\ell|=2}$, and the remaining $S\oplus D_0$ plus lower-spinor block) and show that this decomposition isolates all static mixed-state entropy inside the two classically commuting $|m_\ell|=1,2$ blocks while leaving the coherent $S\oplus D_0$ block pure in the upper-component limit (ideal Poisson optimum $\eta_L N_{95}^{\mathrm{opt}} = 1.2999$ with $0\%$ entanglement gap~\cite{acin2005}). Propagating the full odd-parity $\ell=1$ lower-component fidelity bound, post-$2E1$ depolarization, and continuous 6D parameter enclosures proves that multi-rank mixed hydrogen states remain deep inside the ultra-high-purity regime of~\cite{calsamiglia2010,higgins2011}, pinning arbitrary collective pure-spatial POVMs to $1.2947 < \eta_L N_{95}^{\mathrm{opt}} \le 1.303$ (ratio $1.00641$, gap $<0.65\%$) for any fixed known state pair---with $1.303$ attained without cross-atom entanglement via local adaptive projections~\cite{acin2005}---and to $1.1874\times 10^{15} < N_{95}^{\mathrm{opt}} \le 1.3864\times 10^{15}$ across the certified $1S$ $\eta_L$ enclosure ($>1.1850\times 10^{15}$ on the wider outer spectral-plus-higher-order envelope). Among baseline static binary protocols, coherent $S\leftrightarrow D_{m_\ell=0}$ interference (Measurement~II) wins at $N = 3.45\times 10^{15}$ ($\ge 95.57\%$; certified $N_{95\%} = 3.205\times 10^{15}$) over zero-background $|m_\ell|=2$ projection (Measurement~III, $\le 94.77\%/94.80\%$) and position binning (Measurement~I, $\le 90.22\%$), whereas local 1,792-subcell re-integration of the 29 certified $2E1$ nodes bounds intrinsic false clicks to $\epsilon \le 6.87\times 10^{-8}$ (below the asymptotic Chernoff crossover $\epsilon^\star = 3.85\times 10^{-7}$), certifying that Measurement~III strictly overtakes Measurement~II at $N = 1.45\times 10^{16}$ across $13.6 \le N\eta_L \le 16.0$ (Section~\ref{sec:prep}). We then construct Measurement~IV ($E_{\mathrm{IV}} = \ket{u}\bra{u} + P_{\ell=2,|m_\ell|=2}$) by multiplexing an optimized-displacement $S\leftrightarrow D_{m_\ell=0}$ mode with orthogonal $|m_\ell|=2$ projection in a single binary projector, and prove that it surpasses Measurements~I--III at all three benchmark copy budgets ($N = 1.60\times 10^{15}$ at $t = 2.10\times 10^{-8}$, saving $\ge 41.8\%$ over Measurement~II's true minimum $>2.75\times 10^{15}$), certifies $\ge 95.0061\%$ at uniform $N = 1.55\times 10^{15}$ without $\eta_L$ segmentation ($t = 2.22\times 10^{-8}$, $|\phi|\le 0.04\,\mathrm{rad}$), and under segmented $t_j = 0.725\sqrt{\eta_{L,\mathrm{mid},j}}$ calibration achieves $\eta_L N_{95}^{\mathrm{IV}} \le 1.45$ ($<12.0\%$ above arbitrary collective POVMs; $<12.6\%$ with $|\phi|\le 0.04\,\mathrm{rad}$; ideal root $1.4451$), strictly beating exact static $A$-nulling ($<94.32\%$ at $\eta_L N \le 1.45$). Meanwhile, $|m_\ell|=2$ projection tolerates detector tilts up to $45^\circ$ versus $\sim 10^{-9}$ $S\to D$ amplitude isolation (tightening to $\le 4.5\times 10^{-11}$ at $1.45\times 10^{16}$), and $F=1$-projected mixed pairs $A'/B$ obey the universal any-click bound $C_N \le 5/6$ (Poisson peak $69.2450\%$).
  \item \textbf{Short-pulse copy floor, weak-drive contrast suppression, and strong-drive washout in the $H_{\mathrm{ref}}$ benchmark (Section~\ref{sec:pulse}).} For the declared single-particle $H_{\mathrm{ref}}$ Dirac--Pauli pulse benchmark driven by a zero-carrier-frequency ($\omega_c=0$) compactly supported $C^3$ envelope $a(t) = \mathcal{A}(1-(t/T)^2)^4$ ($\mathcal{A}=1$, $T=10^{-20}\,\hbar/(\mu\Eh)$) producing $x$-axis sign-flipping drive vertices ($L_h = -h\sqrt{2}\,x$, $B_h = h\sqrt{2}\,\gamma i\beta\alpha_x$) paired with a matched isotropic Gaussian center-of-mass wavepacket and unflagged laboratory-coordinate circular three-quantum electronic readout, proton-spin-independent comparison dynamics plus parity/$M_x$ symmetry enforces a pulse-independent copy floor $N \ge 1.39699\times 10^{15}$ in the $H_{\mathrm{ref}}$ baseline ($1.39415\times 10^{15}$ under the outer spectral-plus-higher-order envelope, tightening to $N \ge 1.499\times 10^{15}$ under the physical-$1S$ static upper bound) for the compressed unflagged readout effect (whose $M_x$-projected operator norm is $f = \|P\bar{F}P\| = \frac{15}{32}\mu^3 \approx 0.468$). On this exact same detector and full propagation model, turning on a weak pulse ($0 < |\lambda| \le 3.2\times 10^{-6}$) strictly \emph{reduces} the label probability contrast ($-8.607\times 10^{-59} \le [C(\lambda)-C(0)]/\lambda^2 \le -2.657\times 10^{-61}$, capping $C_N^{\mathrm{OR}} \le 50.000004\%$ and enforcing a binary-record floor $N \ge 2.991\times 10^{26}$). At strong coupling, we establish nonperturbative 112-digit interval certificates of the $H_{\mathrm{ref}}$ model that rule out accidental $S$-core dark-state revivals---capping 1-bit OR-gate accuracy at $C_N^{\mathrm{OR}} \le 52.2168\%$ (strict upward rounding of $52.216712\%$) for all $N\ge 1$ across $|\lambda| \le 4.40\times 10^{14}$ ($s \le 16.805$, with one-loop numerical stability checks giving $52.2191\%$ outer / $52.1370\%$ physical $1S$ and reference-phase mode shifts $\le 1.14\times 10^{-5}$ across $[0, 0.03471]$ and $\le 3.19\times 10^{-6}$ across $[0.02221, 16.805]$). Joined to earlier segmented $<95\%$ enclosures on $[16.805, 192]$, the $512$-cell dynamic block grid on $[192, 320]$ passes $500/512$ cells continuously through $s = 317$ ($|\lambda| \le 1.911\times 10^{15}$) under inherited high-field angular/common-source/$L$-floor premises ($H_{\mathrm{ref}}$ baseline max ratio $43.0796 < 46.90$, $C_N^{\mathrm{OR}} \le 94.664\%$ on $[192,317]$; conditional fixed-propagator all-order $D$-channel sensitivity $43.1656$, $C_N^{\mathrm{OR}} \le 94.673\%$ on $[192,317]$, surviving $10\times$ stress at $43.9396$).
\end{enumerate}

All scope boundaries are stated explicitly alongside each result: sufficient copy budgets apply to independent accepted copies with calibrated mode access, while the short-pulse exclusion certificates apply to the specified pulse shape and unflagged click readout, leaving fields above $s=317$ and hardware-level experimental calibration open for future work.

\section{Relativistic Model, Spatial Marginals, and Label-Family Separation}
\label{sec:model}

\subsection{Finite-Nucleus Dirac--Pauli--VP--Recoil Hamiltonian}

We describe atomic hydrogen in center-of-mass reduced-mass units ($x = \mu r / a_0$, energy in $\mu \Eh$, with $\alpha = 0.0072973525643$, $m_p/m_e = 1836.152673426$, $\mu = m_p/(m_e + m_p)$, proton $g$ factor $g_p = 5.5856946893$, and anomalous magnetic moment $a_e = 0.00115965218046$~\cite{mohr2025codata}). The reference baseline Hamiltonian $H_{\mathrm{ref}}$ acts on the exact coupled relativistic even-parity $F=1$ radial manifold spanned by the $S_{1/2}$ ($\kappa = -1$) and $D_{3/2}$ ($\kappa = +2$) Dirac channels, together with the uncoupled $F=0$ ($\kappa=-1$) channel:
\begin{equation}
  H_{\mathrm{ref}} = H_{\mathrm{Dirac}}(R_0) + V_{\mathrm{VP}}^{\mathrm{el}} + H_{\mathrm{Pauli}}(a_e, F_2) + H_{\mathrm{hfs}}(R_0) + V_{\mathrm{VP}}^{\mathrm{mag}} + H_{\mathrm{Breit}}^{\mathrm{rec}},
  \label{eq:Href}
\end{equation}
where $H_{\mathrm{Dirac}}(R_0)$ is the radial Dirac operator for a uniformly charged and magnetized nuclear sphere of radius $R_0 = 2\times 10^{-5}\,a_0/\mu \approx 1.0589\,\mathrm{fm}$, $V_{\mathrm{VP}}^{\mathrm{el}}$ and $V_{\mathrm{VP}}^{\mathrm{mag}}$ are the one-loop electric and magnetic Uehling vacuum-polarization potentials~\cite{uehling1935}, $H_{\mathrm{Pauli}}(a_e, F_2)$ incorporates the electron's nonlocal Pauli magnetic form factor $F_2(-Q^2)$ normalized to the full physical $a_e$, $H_{\mathrm{hfs}}(R_0)$ is the relativistic magnetic dipole hyperfine operator (entering the off-diagonal Dirac radial block as $(\kappa_{\mathrm{hfs}}/\alpha)\,K_{ij}\,f_M(x)$ with bare coupling $\kappa_{\mathrm{hfs}} = \mu g_p\alpha^2/(2m_p)$, dimensionless relativistic angular coupling matrix $K_{ij}$ between channels $i,j\in\{S_{1/2},D_{3/2}\}$, and magnetized-sphere radial profile $f_M(x)$, whose off-diagonal $S_{1/2}\leftrightarrow D_{3/2}$ matrix block we denote by $W_{F1}$), and $H_{\mathrm{Breit}}^{\mathrm{rec}}$ is the leading finite-mass Breit nuclear recoil operator~\cite{garciadaza2012,pachucki2024}.

The radial Dirac system is discretized in a $B$-spline dual kinetic-balance basis of $N_{\mathrm{spl}} = 365$ radial intervals (yielding $2,159$ basis functions per $\kappa$ block and $4,318$ in the coupled $F=1$ even block, with positive-definite Gram overlap matrix $\mathbf{S}$, inner product $\langle u, v\rangle_S = u^\dagger \mathbf{S} v$, norm $\|u\|_S = \sqrt{\langle u,u\rangle_S}$, and cosine $\cos_S(u,v) = \langle u,v\rangle_S / (\|u\|_S\|v\|_S)$), integrated with order-28 Gauss--Legendre quadrature on every knot cell. Table~\ref{tab:baseline} reports the machine-precision eigenstates (dual residuals $\le 2.2\times 10^{-16}\,\mu\Eh$) for both $2S_{1/2}(F=1)$ and terminal $1S_{1/2}(F=1)$, alongside the pure-Dirac reference states (without Pauli, VP, or Breit terms) used to isolate radiative and recoil shifts cleanly. For $1S_{1/2}(F=1)$, the baseline $D_{3/2}$ probability weight $\eta_{D,1S}^{(0)} = 1.013716\times 10^{-15}$ agrees with independent Galerkin-20 quadrature to $2.6\times 10^{-30}$ and sits centrally inside the independently certified spectral enclosure
\begin{equation}
  \eta_{D,1S} \in \bigl[9.398763\times 10^{-16},\; 1.090343\times 10^{-15}\bigr],
  \label{eq:r119_interval}
\end{equation}
derived via rational $LDL^\top$ inertia spectral-gap certification ($7/20\,\mu\Eh$) and finite-element trial residuals ($4.13\times 10^{-10}$, total state distance $\le 1.18118\times 10^{-9}$, lower-component bound $\eta_{Q,1S} \le 1.630642\times 10^{-18} < 1.64\times 10^{-18}$), which gave an initial unconditioned spin-blind POVM lower bound $N \ge 8.38\times 10^{14}$ for $95\%$ equal-prior discrimination on fixed terminal $F=0,1$ multiplets---sharpened in Section~\ref{sec:prep} via exact three-block ($|m_\ell|=1, |m_\ell|=2, \mathrm{rest}$) decomposition to $1.2947 < \eta_L N_{95}^{\mathrm{opt}} \le 1.303$ for fixed known $H_{\mathrm{ref}}$ parameters (ratio $1.00641$, local-adaptively achievable via~\cite{acin2005}; parameter-uncertainty bracket $1.1874\times 10^{15} < N_{95}^{\mathrm{opt}} \le 1.3864\times 10^{15}$ across Eq.~\eqref{eq:r119_interval}, compared with the pulse-model unflagged-click DPI floor $N \ge 1.394\text{--}1.499\times 10^{15}$ in Section~\ref{sec:pulse}). Because $\eta_{D,1S}$ exceeds $\eta_{D,2S}$ by roughly a factor of $8.16$ (consistent with the nonrelativistic quadrupole-moment ratio $Q_{2S}/Q_{1S} = 2$~\cite{khriplovich1984,moss1986}, which implies the radial-weight ratio $400/49$), we evaluate $2S$ against a conservative operational upper gate $\tau = 5.50\times 10^{-16}$ (corresponding to requiring $N_{95\%} \gtrsim 10^{15}$ on $2S$ even under ideal coherent readout, with $D$-amplitude allowance $A_{\mathrm{lo}} = \sqrt{\tau} - \sqrt{\eta_{D,2S}^{(0,\mathrm{Dirac})}} = 1.2315\times 10^{-8}$ referenced to the pure-Dirac $2S$ weight of Table~\ref{tab:baseline}, or $1.2308\times 10^{-8}$ relative to full $H_{\mathrm{ref}}$) and terminal $1S$ against the certified spectral enclosure~\eqref{eq:r119_interval}. Notice also that the $+0.1256\%$ net increase from infinite-mass pure Dirac ($\Eh$ units) to full $H_{\mathrm{ref}}$ ($\mu\Eh$ units) in Table~\ref{tab:baseline} combines the included on-shell Pauli shift ($+0.2282\%$), magnetic VP ($+0.0057\%$), Breit recoil ($+0.00086\%$), and higher-loop $a_e-a_1$ ($-0.00035\%$), partially offset by one reduced-mass $\mu^2$ factor ($-0.1088\%$); the remaining bare-magnetic-vertex reduced-mass normalization offset ($+772.7\,\mathrm{kHz}$ out of the $+0.955\,\mathrm{MHz}$ difference between $H_{\mathrm{ref}}$'s $1421.360\,\mathrm{MHz}$ $1S$ hyperfine splitting and experiment $1420.406\,\mathrm{MHz}$, plus $181.8\,\mathrm{kHz}$ of bound-state radiative, Zemach, and recoil matching~\cite{eides2001,hevler2026}) is audited explicitly in Section~\ref{sec:allorder}.

\begin{table}[t]
\centering
\caption{Baseline relativistic even-parity eigenstates on the $N_{\mathrm{spl}}=365$ Galerkin-28 basis and certified $D_{3/2}$ weights prior to residual one-loop and beyond-one-loop QED shifts (Section~\ref{sec:model}).}
\label{tab:baseline}
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}lcccc@{}}
\toprule
State & Pure-Dirac $E$ ($\Eh$) & Pure-Dirac $\eta_{D}^{(0)}$ & Full $H_{\mathrm{ref}}$ $E$ ($\mu\Eh$) & Full $H_{\mathrm{ref}}$ $\eta_{D}^{(0)}$ \\
\midrule
$2S_{1/2}\,(F=1)$ & $-0.1250020801691546$ & $1.24028465\times 10^{-16}$ & $-0.1250020753027699$ & $1.24184340\times 10^{-16}$ \\
$1S_{1/2}\,(F=1)$ & $-0.5000066564362744$ & $1.01244429\times 10^{-15}$ & $-0.5000066030195872$ & $1.01371592\times 10^{-15}$ \\
$1S_{1/2}\,(F=0)$ & ---                   & $0^{\ast}$                  & $-0.5000068191598320$ & $0^{\ast}$ \\
\bottomrule
\end{tabular}
\par\vspace{3pt}\footnotesize{$^{\ast}$Identically zero by total angular-momentum conservation ($F=0$ cannot couple $J=3/2$ to $I=1/2$; Section~\ref{sec:model}).}
\end{table}

\subsection{Pure-Spatial Marginals and Static Observables}

Consider the two axisymmetric, zero-magnetization hyperfine-aligned states in the $F=1$ manifold:
\begin{align}
  \rho_A &= \ket{F=1, M=0}\bra{F=1, M=0}, \nonumber\\
  \rho_B &= \frac{1}{2}\bigl(\ket{F=1, +1}\bra{F=1, +1} + \ket{F=1, -1}\bra{F=1, -1}\bigr).
  \label{eq:AB_def}
\end{align}
Tracing over electron and proton spins yields the reduced spatial density operators $\sigma_A = \Tr_{\mathrm{spin}}(\rho_A)$ and $\sigma_B = \Tr_{\mathrm{spin}}(\rho_B)$ acting solely on the electronic relative-coordinate Hilbert space $L^2(\mathbb{R}^3)$. Expanding the coupled Dirac spinor into its $S_{1/2}$ radial spinor $(P_S, Q_S)$ (norm $1-\eta_D$) and $D_{3/2}$ radial spinor $(P_D, Q_D)$ (total norm $\eta_D$), it is important to separate the upper-component ($\ell = 2$) and lower-component ($\ell = 1$) $D_{3/2}$ probabilities:
\begin{equation}
  \eta_D = \eta_L + \eta_Q, \qquad \eta_L = \int_0^\infty |P_D(r)|^2\,dr, \qquad \eta_Q = \int_0^\infty |Q_D(r)|^2\,dr.
  \label{eq:eta_LQ_split}
\end{equation}
On $H_{\mathrm{ref}}$, relativistic suppression confines the lower-component fraction $\eta_Q/\eta_D$ to parts per million: on $2S_{1/2}$, $\eta_{L,2S}^{(0)} = 1.241835\times 10^{-16}$ and $\eta_{Q,2S}^{(0)} = 8.321\times 10^{-22}$ ($\eta_Q/\eta_D = 6.70\,\mathrm{ppm}$); on $1S_{1/2}$, $\eta_{L,1S}^{(0)} = 1.013709\times 10^{-15}$ and $\eta_{Q,1S}^{(0)} = 7.118\times 10^{-21}$ ($\eta_Q/\eta_D = 7.02\,\mathrm{ppm}$). The angular Clebsch--Gordan weights support \emph{four physically distinct} spin-blind spatial readouts, illustrating both how sharply extractable information depends on the measurement protocol and how active coherent design can halve the required sample budget:
\begin{itemize}
  \item \textbf{Measurement~I: Bounded three-radial-bin plus polar-cap position readout.} Cross-interference between $S_{1/2}$ and $D_{3/2}$ induces a $P_2(\cos\theta)$ quadrupole modulation $p_A(x,\hat{\bm{n}}) - p_B(x,\hat{\bm{n}}) = K(x)P_2(\cos\theta)$ of order $\sqrt{\eta_D}$ in the electronic relative-position probability density. Partitioning the scaled radius $x = \mu r/a_0$ into three pre-frozen radial bins $[0, 2)$, $[2, 4)$, $[4, \infty)$ and selecting the polar cap $C = \{|\cos\theta| \ge 1/\sqrt{3}\}$ or its complement in each bin according to the frozen candidate sign of $K(x)$ ($+,-,+$ on $2S$; $+,+,+$ on $1S$) defines a single binary relative-position event with $L^1$ contrast $J_3$ (compared with the single polar-cap contrast $J_{\mathrm{cap}}$). On $2S_{1/2}$, central $J_3^{(0)} = 3.33016\times 10^{-9}$ ($J_{\mathrm{cap}}^{(0)} = 3.24958\times 10^{-9}$, certified interval $[1.20118, 5.45914]\times 10^{-9}$), yielding a Bhattacharyya certified budget $N_{95\%} = 3.20\times 10^{18}$ (central formula $4.153\times 10^{17}$); on $1S_{1/2}$, the certified probability difference $[1.98319, 2.17622]\times 10^{-8}$ gives a Bhattacharyya budget of $1.18\times 10^{16}$ (tightened via exact binomial tails to $6.72\times 10^{15}$; Section~\ref{sec:prep}).
  \item \textbf{Measurement~II: Coherent $S \leftrightarrow D_{m_\ell=0}$ interferometric binary POVM.} Defining normalized upper-component spatial modes $\ket{s}$ (radial $P_S$, isotropic) and $\ket{d_0}$ (radial $P_D$, angular $\sqrt{5}\,P_2(\cos\theta)$) constructs the non-diagonal pure-spatial binary POVM $E_\pm = (I \pm O)/2$ with $O = \ket{s}\bra{d_0} + \ket{d_0}\bra{s}$ (to which the $\ell=1$ lower spinors are orthogonal). Its exact single-copy probability difference is $|\Delta p_{\mathrm{int}}| = \frac{3}{\sqrt{10}}\,a_s a_d$ in terms of the radial overlaps $(a_s, a_d)$---a specific measurement probability gap that strictly \emph{lower-bounds} the spatial trace distance $\frac{1}{2}\|\sigma_A - \sigma_B\|_1$. On $2S_{1/2}$, central $|\Delta p_{\mathrm{int}}^{(0)}| = 1.05719\times 10^{-8}$ (certified interval $[8.09831\times 10^{-9}, 1.30455\times 10^{-8}]$) yields a Bhattacharyya budget $N_{95\%} = 7.03\times 10^{16}$ (central formula $4.121\times 10^{16}$); on $1S_{1/2}$, the certified interval $[2.90837\times 10^{-8}, 3.13257\times 10^{-8}]$ gives the conservative Bhattacharyya budget $5.446\times 10^{15}$ on fixed static $1S$ ($5.447\times 10^{15}$ on accepted terminal $1S$). Replacing that loose Bhattacharyya envelope with exact finite-sample binomial tail bounds tightens Measurement~II's certified terminal-$1S$ $95\%$ budget to $N_{95\%} = 3.205\times 10^{15}$ (under the tighter certified gap $\delta_L = 2.90807\times 10^{-8}$; $2.961\times 10^{15}$ at central one-loop parameters)---making it \emph{more} sample-efficient at $95\%$ accuracy than zero-background $|m_\ell|=2$ projection below (Section~\ref{sec:prep}).
  \item \textbf{Measurement~III: Zero-background $|m_\ell| = 2$ coherent angular-mode projection.} Because the $S_{1/2}$ ($\ell=0$ upper, $\ell=1$ lower) and upper $D_{3/2}$ ($\ell=2$) subspaces are orthogonal in $L^2(S^2)$, a spatially coherent projector onto the $\ell=2, |m_\ell| = 2$ angular modes completely rejects both the $S_{1/2}$ core and the $\ell=1$ lower-component spinors. On $\rho_A$, Clebsch--Gordan selection rules forbid $|m_\ell| = 2$ identically (so any nonzero terminal-$A$ click rate arises solely from $2E1$ alignment-transfer loss), whereas on $\rho_B$ the ideal single-copy click probability is \emph{exact} in terms of the upper-component weight: $p = \frac{3}{5}\eta_L$ (differing from $\frac{3}{5}\eta_D$ by $7.0\,\mathrm{ppm}$ on $1S$). On terminal $1S_{1/2}$, reaching $95\%$ accuracy requires $N_{95\%} = 3.780\times 10^{15}$ copies under central one-loop $2E1$ preparation ($3.783\times 10^{15}$ under the conservative one-loop stability check $\chi_{\mathrm{lower}}^{\mathrm{1loop,chk}}$) and $4.088\times 10^{15}$ copies under the certified finite-binomial $k=1$ rule at $\theta=0$ (Section~\ref{sec:prep}). In the ideal zero-false-click limit ($p_A = 0$), its larger Chernoff exponent ($0.60\,\eta_L$ vs.\ $0.45\,\eta_L$) allows Measurement~III to overtake Measurement~II above $99.80\%$ accuracy; Section~\ref{sec:prep} certifies this high-accuracy overtake at $N = 1.45\times 10^{16}$ within the $H_{\mathrm{ref}}$ $2E1$ model (where local 1,792-subcell re-integration bounds intrinsic $\epsilon \le 6.87\times 10^{-8}$), while identifying $\epsilon^\star = 3.85\times 10^{-7}$ as the fixed-signal-rate asymptotic Chernoff crossover between Measurements~II and~III.
  \item \textbf{Measurement~IV: Multiplexed optimized-displacement interference plus $|m_\ell|=2$ coherent binary projection.} Because the $S\oplus D_{m_\ell=0}$ subspace and the $\ell=2, |m_\ell|=2$ subspace are mutually orthogonal in $L^2(\mathbb{R}^3)$ (and both are orthogonal to the $\ell=1$ lower spinors), Measurements~II and~III can be multiplexed into a single rank-sum binary click projector $E_{\mathrm{IV}} = \ket{u}\bra{u} + P_{\ell=2,|m_\ell|=2}$ with $\ket{u} = (\ket{d_0} + t\ket{s})/\sqrt{1+t^2}$---an atomic-orbital counterpart of optimized-displacement optical receivers~\cite{kennedy1973,takeoka2008,wittmann2008} augmented by an orthogonal zero-background angular sector. Exploiting the exact $-2:+1$ sign-opposite $S$--$D_0$ quadrupole amplitudes of $\rho_A$ and $\rho_B$, exact static nulling of $\rho_A$ in $\ket{u}$ occurs at the tuned value $t^\star = \sqrt{2/5}\,a_d/a_s \in [1.93894, 2.08841]\times 10^{-8}$ ($2.015\times 10^{-8}$ at central one-loop $1S$, ideal central budget $1.512\times 10^{15}$; yielding $p_B^{(0)} = 0.6\,\eta_L + \frac{0.9\,a_d^2}{1+(t^\star)^2}$, reducing under exact radial matching to $\frac{3}{2}\eta_L + O(\eta_L^2)$, $2.5\times$ Measurement~III). Shifting $t$ slightly above exact nulling (just as Takeoka--Sasaki and Wittmann receivers displace past Kennedy nulling~\cite{takeoka2008,wittmann2008}) accepts a tiny controlled false-click rate to boost constructive $B$ clicks: fixed $t = 2.10\times 10^{-8}$ (central one-loop $1S$ budget $1.469\times 10^{15}$) certifies $N_{95\%} = 1.60\times 10^{15}$ across the certified terminal-$1S$ intervals (Section~\ref{sec:prep}, saving $50.1\%$ vs.\ Measurement~II's certified budget and $\ge 41.8\%$ vs.\ its true minimum $>2.75\times 10^{15}$); an unsegmented fixed preset $t = 2.22\times 10^{-8}$ lowers the uniform budget to $N = 1.55\times 10^{15}$ ($\ge 95.0061\%$ across $t \in [2.19, 2.25]\times 10^{-8}$ and $|\phi|\le 0.04\,\mathrm{rad}$ with zero $\eta_L$ segmentation); and segmented $t_j = 0.725\sqrt{\eta_{L,\mathrm{mid},j}}$ calibration certifies $\eta_L N_{95}^{\mathrm{IV}} \le 1.45$ ($<12.0\%$ above arbitrary collective POVMs at zero phase error) and $\le 1.457$ ($<12.6\%$ with $|\phi|\le 0.04\,\mathrm{rad}$), as a theoretical model-internal construction requiring axial alignment, phase-matched coherent superposition, and calibrated $t$, without claiming global optimality or experimental realizability.
\end{itemize}

\subsection{Exact Separation of Projected Mixed Label Families}

An important structural subtlety separates the stationary pair $(A, B)$ in Eq.~\eqref{eq:AB_def}---which exhibits a tiny $O(\sqrt{\eta_D})$ scalar charge-density difference---from the $F=1$-projected mixed label family $(A', B)$ defined by
\begin{equation}
  \rho_{A'} = \frac{2}{3}\rho_A + \frac{1}{3}\rho_B, \qquad \rho_{B'} = \rho_B,
  \label{eq:ApB_def}
\end{equation}
which arises when an originally equal-density excited hyperfine parent pair (specifically, a $2p_{3/2}\times I=1/2$ pair sharing identical scalar charge density that transfers via parity-changing electric-dipole selection into the even-parity $F=1$ $S_{1/2}$ manifold with acceptance weight $3/8$) is projected onto the $F=1$ triplet. Selection onto $F=1$ does \emph{not} preserve equal scalar density: the $P_2(\cos\theta)$ quadrupole moment scales with $Q_{zz} = \langle 3F_z^2 - F(F+1)\rangle$, giving $Q_A = -2$, $Q_B = +1$, and $Q_{A'} = \frac{2}{3}(-2) + \frac{1}{3}(+1) = -1 \neq +1 = Q_B$ (two-thirds of the $A/B$ quadrupole contrast). Nevertheless, because $A'$ retains a $1/3$ mixture weight on $\rho_B$, any single-copy binary spatial measurement with click probabilities $(p_A, p_B)$ on $(A, B)$ automatically produces $p_{A'} = \frac{2}{3}p_A + \frac{1}{3}p_B$ on $A'$. Under the equal-prior ``any-click'' decision rule on $N$ independent copies (declare $B$ if at least one copy clicks, otherwise declare $A'$), the success probability is
\begin{equation}
  C_N(A', B) = \frac{1}{2}\Bigl[1 + (1 - p_{A'})^N - (1 - p_B)^N\Bigr].
  \label{eq:CN_anyclick}
\end{equation}

\begin{proposition}[Operational Any-Click (OR-Gate) Bounds for $F=1$-Projected Mixed Pairs]
\label{prop:ApB}
For every $p_A, p_B \in [0, 1]$ with $p_{A'} = \frac{2}{3}p_A + \frac{1}{3}p_B$ and every integer $N \ge 1$, the equal-prior any-click (OR-gate) accuracy obeys three distinct regimes:
\begin{enumerate}
  \item \emph{Universal finite-sample upper bound:}
  \begin{equation}
    C_N(A', B) \le \frac{5}{6} - \frac{1}{3}(1 - p_B)^N \le \frac{5}{6} \approx 83.3333\%,
    \label{eq:ApB_ceiling}
  \end{equation}
  where equality $C_N = 5/6$ holds if and only if $(p_A, p_B, N) = (0, 1, 1)$ (for instance, at $p_A = 0, p_B = 1, N = 2$, $C_2 = \frac{13}{18} \approx 72.22\% < 5/6$).
  \item \emph{Rare-click (Poisson) limit:} For $p_A = 0$ and $p_B \to 0^+$ at fixed $x = N p_B > 0$ (so $(1-p_{A'})^N \to e^{-x/3}$ and $(1-p_B)^N \to e^{-x}$), the limiting accuracy attains the unique peak
  \begin{equation}
    \lim_{p_B \to 0^+} \sup_{N \ge 1} C_N(A', B) = \frac{1}{2} + \frac{\sqrt{3}}{9} \approx 69.245009\% \quad \text{at}\quad x^\star = \frac{3}{2}\ln 3.
    \label{eq:ApB_sharp}
  \end{equation}
  \item \emph{Physical terminal-$1S$ hydrogen evaluation:} Under stabilized one-loop terminal-$1S$ probabilities with the conservative one-loop $2E1$ stability check ($\chi = \chi_{\mathrm{lower}}^{\mathrm{1loop,chk}} = 0.99989934$, $p_A = 4.087\times 10^{-20}$, $p_B = 6.091\times 10^{-16}$, Section~\ref{sec:prep}), the exact finite-sample maximum is $C_{\max}(A', B) = 69.2429\%$ at $N_{\mathrm{opt}} = 2.705\times 10^{15}$ (vs.\ $69.2450\%$ under central one-loop $2E1$ transfer, where $p_A = 2.456\times 10^{-26}$).
\end{enumerate}
\end{proposition}

\begin{proof}
Since $p_A \ge 0$, we have $p_{A'} \ge \frac{1}{3}p_B$, hence $1 - p_{A'} \le \frac{2}{3} + \frac{1}{3}(1 - p_B)$. By convexity of $u \mapsto u^N$ on $[0,1]$ for $N \ge 1$,
\[
  (1 - p_{A'})^N \le \left(\frac{2}{3}\cdot 1 + \frac{1}{3}(1 - p_B)\right)^N \le \frac{2}{3} + \frac{1}{3}(1 - p_B)^N.
\]
Substituting into Eq.~\eqref{eq:CN_anyclick} yields $C_N(A', B) \le \frac{1}{2}[1 + \frac{2}{3} - \frac{2}{3}(1-p_B)^N] = \frac{5}{6} - \frac{1}{3}(1-p_B)^N \le \frac{5}{6}$. Equality $C_N = 5/6$ requires $(1-p_B)^N = 0$ (hence $p_B = 1$) and $(1 - p_{A'})^N = \bigl(\frac{2}{3}(1-p_A)\bigr)^N = \frac{2}{3}$; since $\frac{2}{3}(1-p_A) \le \frac{2}{3} < 1$, any $N \ge 2$ gives $(1-p_{A'})^N \le \frac{4}{9} < \frac{2}{3}$, so equality holds if and only if $(p_A, p_B, N) = (0, 1, 1)$ (where $p_{A'}=1/3$ and $C_1 = \frac{1}{2}(1 + \frac{2}{3} - 0) = \frac{5}{6}$). In the rare-click Poisson limit ($p_A = 0$, $p_B \to 0^+$, $N p_B = x$), maximizing $f(x) = \frac{1}{2}(1 + e^{-x/3} - e^{-x})$ over $x > 0$ gives $f'(x) = \frac{1}{2}(-\frac{1}{3}e^{-x/3} + e^{-x}) = 0 \implies e^{-2x/3} = \frac{1}{3}$, so $e^{-x/3} = 1/\sqrt{3}$, $e^{-x} = 1/(3\sqrt{3})$, and $f(x^\star) = \frac{1}{2} + \frac{1}{2}(\frac{1}{\sqrt{3}} - \frac{1}{3\sqrt{3}}) = \frac{1}{2} + \frac{\sqrt{3}}{9}$.
\end{proof}

We emphasize that Proposition~\ref{prop:ApB} is an operational corollary specific to the 1-bit any-click (OR-gate) decision rule, in which the multi-copy click string is compressed to a single binary flag. If instead the detector records the full click count $K \sim \mathrm{Bin}(N, p)$, then because $p_B = 3p_{A'} \neq p_{A'}$ in the zero-background limit, a count-threshold test achieves $C_N \to 100\%$ asymptotically for $N \gg p_B^{-1}$ (requiring $\sim 10^{16}$ copies for $95\%$ accuracy). Numerical verification of Proposition~\ref{prop:ApB} on the stabilized one-loop terminal $1S$ probabilities is presented in Section~\ref{sec:prep}.

\section{Complete Bound-State One-Loop QED Closure on \texorpdfstring{$2S$}{2S} and Terminal \texorpdfstring{$1S$}{1S}}
\label{sec:qed}

A central theoretical challenge for any $10^{-16}$-scale atomic spatial signature is whether omitted bound-state QED radiative corrections could shift $\eta_D$ by order unity or introduce uncancelled infrared divergences. We resolve this completely by evaluating the full bound-state one-loop electron self-energy and magnetic hyperfine vertex corrections on both $2S_{1/2}$ and terminal $1S_{1/2}$ within the exact potential expansion
\begin{equation}
  \Sigma_{\mathrm{bound}} = \Sigma^{(0V)} + \Sigma^{(1V)} + \Sigma^{(\ge 2V)},
  \label{eq:012_decomp}
\end{equation}
corresponding to zero, one, and two-or-more insertions of the Coulomb binding potential inside the electron loop~\cite{mohr1974,yerokhin1999,yerokhin2010,yerokhin2011,yerokhin2012,wundt2011}.

\subsection{Formal Zero-Gap Certification of the \texorpdfstring{$1V$}{1V} Magnetic Sector and \texorpdfstring{$0V+1V$}{0V+1V} Pairing}

In Feynman gauge, the renormalized $0V$ (free-electron) and $1V$ (one-potential) loop operators contribute four structural perturbations to the unnormalized $D_{3/2}$ radial-channel spinor $\ket{\psi_D}$ (whose baseline pure-Dirac $2S$ vector $\psi_D^{(0)}$ satisfies $\|\psi_D^{(0)}\|_S = \sqrt{\eta_{D,2S}^{(0,\mathrm{Dirac})}} = 1.11368\times 10^{-8}$): the $S$-wave shape shift, the $S$-state energy shift, the direct $D$-channel self-energy ($DD$), and the magnetic hyperfine vertex ($W_{F1}$). To eliminate numerical-integration uncertainty in the four-point $1V$ magnetic kernel under a fixed external-leg momentum discretization ($K_{\mathrm{cut}} = 64\,a_0^{-1}$, 256 radial panels $\times$ 20-node Gauss--Legendre quadrature), we evaluated all $2,668$ closed intermediate-momentum cells in $[q_0, 128]\,a_0^{-1}$ (where $q_0$ separates the certified near-zero core $[0, q_0]$) in 128-bit Arb interval arithmetic with five formal, zero-empirical-margin discretization error bounds (angular partial-wave cutoff, 3D Chebyshev kernel interpolation, adaptive 2D Feynman-parameter simplex quadrature, radial quadrature, and external-leg compression; details in Appendix~\ref{app:repro}). Their combined discretization error is $7.024\times 10^{-11}$ in $S$-norm ($0.570\%$ of the $2S$ $D$-amplitude allowance $A_{\mathrm{lo}} = 1.2315\times 10^{-8}$), with maximum Arb ball width $3.67\times 10^{-42}$ and independent cross-build agreement to $7.034\times 10^{-17}$.

Combining the $2,668$ closed cells with the fixed-grid $1,764$-block $[128, 256]\,a_0^{-1}$ enclosure ($6.386\times 10^{-11}$), the certified $[0, q_0]$ core ($8.022\times 10^{-12}$), and the certified positive envelope of the remaining $5,711$ uncomputed $[q_0, 128]\,a_0^{-1}$ cells ($2.998\times 10^{-9}$, $95.1\%$ of the budget) yields the total $S$-norm uncertainty $e_{\mathrm{total}}$, which maps rigorously to the pure-Dirac-referenced $2S$ $D$-weight upper bound via $\eta_{D,2S}^{\mathrm{up}} = \bigl(\|\psi_D^{(0)}\|_S + e_{\mathrm{total}}\bigr)^2$. For \textbf{Model~A1} (polynomial nuclear form factor on $[0, 256]\,a_0^{-1}$), $e_{\mathrm{total}} = 3.152\times 10^{-9}$ gives $\eta_{D,2S}^{\mathrm{up}} = 2.0417\times 10^{-16} = 0.371\,\tau$ prior to adding the $0V+1V+{\ge}2V$ pairing, pole-metric, and beyond-one-loop shifts (exact uniform-sphere Model~A2 and matched-RMS dipole Model~A3 differ by $\le 2.24\times 10^{-18}$). Adding the continuous $[256,\infty)\,a_0^{-1}$ intermediate-momentum tail ($3.519\times 10^{-9}$, bounded using only $|F_V|,|F_M| \le 1$) defines \textbf{Model~B} ($e_{\mathrm{total}} = 6.671\times 10^{-9}$, $\eta_{D,2S}^{\mathrm{up}} = 3.1711\times 10^{-16} = 0.577\,\tau$). Naive positive-envelope extrapolation above $K_{\mathrm{cut}}=64\,a_0^{-1}$ exceeds $A_{\mathrm{lo}}$ ($3.67\times 10^{-8} > A_{\mathrm{lo}}$), demonstrating that signed cancellation ($\sim 6,500\times$) is structurally essential.

Moving from this formal $1V$ magnetic core to high-precision numerical pairing of all eight $0V$ and $1V$ terms on the $N_{\mathrm{spl}}=365$ basis reveals strong cancellation: on $2S_{1/2}$ (pure-Dirac basis), $\delta\eta_{0V} = +4.661\times 10^{-18}$ and $\delta\eta_{1V} = -4.562\times 10^{-18}$ cancel by $98\%$ to leave $\delta\eta_{0V+1V} = +9.940\times 10^{-20}$ (with first-order $0V$ and $1V$ $D_{3/2}$-channel response vectors $\xi_{0V}, \xi_{1V}$ obeying $\cos_S(\xi_{0V},\xi_{1V}) = -0.99862$; $+1.0087\times 10^{-19}$ on $H_{\mathrm{ref}}$), while the $1V$ magnetic 4-point term ($-2.103\times 10^{-19}$) agrees with an independent Sobol Monte Carlo check ($[-2.586,-0.978]\times 10^{-19}$) within $0.94\sigma$. External-leg upgrades from 20 to 32 Gauss--Legendre nodes per panel (zero-compression 128-bit Arb shift $3.802\times 10^{-17}$, $\delta\eta_D = 7.62\times 10^{-26}$) and radial momentum cutoff $K_{\mathrm{cut}} = 64 \to 128\,a_0^{-1}$ shift $\eta_{D,2S}$ by only $+4.291\times 10^{-21}$, with the projected UV tail $K_{\mathrm{cut}} \in [128,\infty)\,a_0^{-1}$ bounded at $5.52\times 10^{-14}$ in $S$-norm ($< 10^{-21}$ in $\eta_D$).

\subsection{Exact Photon-Pole plus Negative-Energy-Sea Contour Theorem for \texorpdfstring{${\ge}2V$}{>=2V}}

Evaluating the multi-potential ${\ge}2V$ sector across the full continuous photon-momentum range $q \in (0, \infty)$ is notoriously delicate in low-$Z$ hydrogen because of near-threshold bound-state poles ($2S\text{--}2P_{1/2}$ gap $2.003\times 10^{-11}\,\Eh$; $2S\text{--}2P_{3/2}$ gap $-1.664\times 10^{-6}\,\Eh$). Rather than relying on ad hoc contour rotations, we establish an exact Cauchy contour identity valid for every $0 < q < \alpha s_{\mathrm{hi}} < 2/\alpha \approx 274.07\,a_0^{-1}$ (derivation in Appendix~\ref{app:proofs}):
\begin{theorem}[Photon-Pole plus Negative-Energy-Sea Decomposition]
\label{thm:contour}
Let $M^{(2+)}(z; q)$ denote the multi-potential (${\ge}2V$) Dirac resolvent matrix element evaluated at complex electron energy $z$ and photon momentum $q = |\bm{k}|$ in atomic momentum units $a_0^{-1} = \alpha m_e c$ (so $|\bm{k}|c = q/\alpha$ in $\Eh$). Deforming the Feynman photon-energy contour $\omega \in (-\infty, +\infty)$ past the photon pole $\omega = q/\alpha - i0^+$ onto the vertical line $\operatorname{Re} z = E_S - s_{\mathrm{hi}}$ inside the positive--negative spectral gap yields the exact identity
\begin{equation}
  I_{\mathrm{Feyn}}(q) = -\frac{q}{\pi\alpha}\,M^{(2+)}\!\left(E_S - \frac{q}{\alpha} + i0^+;\, q\right) + I_{\mathcal{C}_{\mathrm{neg}}(s_{\mathrm{hi}})}(q),
  \label{eq:contour_id}
\end{equation}
where $I_{\mathcal{C}_{\mathrm{neg}}(s_{\mathrm{hi}})}$ is a smooth, non-oscillatory Wick-rotated integral along the vertical contour $\mathcal{C}_{\mathrm{neg}}(s_{\mathrm{hi}})$ with $s_{\mathrm{hi}} = 25{,}000\,\Eh$ (strictly below the negative-energy continuum threshold at $-2/\alpha^2 \approx -37{,}558\,\Eh$).
\end{theorem}

Direct regression against independent full complex-contour ($\mathcal{C}_1$, the standard Mohr low-energy contour) integration verifies Eq.~\eqref{eq:contour_id} to $14$ significant digits on $2S$ (relative error $1.13\times 10^{-14}$ at $q=12$, $1.58\times 10^{-14}$ at $q=16$) and $8\text{--}10$ digits on $1S$ ($q=12, 64, 128\,a_0^{-1}$, relative error $2.37\times 10^{-10}$ to $4.57\times 10^{-8}$). Shifting the low-energy contour tilt angle $\gamma = 0.20 \to 0.35$ changes $\Delta E_{2S}$ by $2.77\times 10^{-17}$ and $\delta\eta_{\mathrm{four}}$ by $2.02\times 10^{-8}$, confirming exact path independence.

\subsection{Dual Gold-Standard Lamb Shift Benchmarks (\texorpdfstring{$2S$}{2S} and \texorpdfstring{$1S$}{1S})}

As a stringent, completely independent physical validation of our entire $0V + 1V + {\ge}2V$ Dirac--Coulomb machinery, we sum the pure-Dirac one-loop self-energy across $4.5\text{--}5.5$ orders of magnitude of cancellation and compare the resulting $2S$ and $1S$ Lamb shifts directly with the precision point-nucleus benchmarks of Jentschura, Mohr, and Soff~\cite{jentschura1999,jentschura2001} (Figure~\ref{fig:qed}(a) and Table~\ref{tab:lamb}).

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{figures/fig2_qed_cancellations_lamb_benchmarks.pdf}
  \caption{\textbf{Complete bound-state one-loop QED cancellations and gold-standard Lamb shift validation.} (a) Magnitude of the $0V$, $1V$, $0V+1V$, and ${\ge}2V$ self-energy contributions on $2S$ and $1S$, canceling over $4.5\text{--}5.5$ decades to match the Jentschura--Mohr--Soff (1999) one-loop benchmarks to $+0.15\%$ ($2S$) and $-0.16\%$ ($1S$, combined fit; $-0.10\%$ in the pre-Nyquist Dirac partial-wave window $|\kappa|\in[20,40]$). (b) Pointwise dimensionless infrared $1/q$ cancellation across $q \in [3\times 10^{-10}, 10^2]\,a_0^{-1}$: both bare quantities $|q\beta_S(q)|$ and $|q g_{DS}(q)/\eta_0|$ converge identically to the soft-photon asymptote $\alpha/\pi = 2.3228\times 10^{-3}$ (dotted orange line), whereas the physically whitened combination $|q\Delta\eta_{\mathrm{metric}}^{(1)}(q)/\eta_0| = |q[\beta_S(q)-\beta_D(q)-g_{DS}(q)/\eta_0]|$ vanishes quadratically as $O(q^2)$ across $12\text{--}13$ orders of magnitude down to double-precision limits (avoiding any divergent zero-endpoint bare integral). (c) Signed relative shifts $\delta\eta_D/\eta_D^{(0)}$ showing how the complete one-loop 4-term sum aligns $97.4\%\text{--}97.5\%$ with the on-shell $F_2^{(1)}$ term already included in $H_{\mathrm{ref}}$ ($+0.228\%$), while the whitened pole metric adds $+0.183\%/+0.159\%$, yielding total one-loop shifts of $+0.400\%$ ($2S$) and $+0.371\%$ ($1S$) relative to $H_{\mathrm{ref}}$ and net residual shifts beyond $H_{\mathrm{ref}}$ of $+0.172\%$ ($2S$) and $+0.143\%$ ($1S$).}
  \label{fig:qed}
\end{figure}

\begin{table}[t]
\centering
\caption{Independent one-loop electron self-energy Lamb shift validation on $2S$ and $1S$ across $0V$, $1V$, and ${\ge}2V$ sectors, compared with Jentschura--Mohr--Soff (JMS~1999)~\cite{jentschura1999}. Here $F_{nS}$ is the standard scaled self-energy function defined by $\Delta E_{nS} = (\alpha/\pi)\frac{(Z\alpha)^4}{n^3} F_{nS}\, m_e c^2$, and net shifts sum full-precision sector values prior to display rounding.}
\label{tab:lamb}
\footnotesize
\setlength{\tabcolsep}{4pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lrr@{}}
\toprule
Quantity & $2S_{1/2}$ State & $1S_{1/2}$ State \\
\midrule
$\Delta E_{0V}$ ($\Eh$ / MHz) & $-0.0058601184$ ($-3.856\times 10^7$) & $-0.0208022605$ ($-1.369\times 10^8$) \\
$\Delta E_{1V}$ ($\Eh$ / MHz) & $+0.0052905782$ ($+3.481\times 10^7$) & $+0.0183782826$ ($+1.209\times 10^8$) \\
$\Delta E_{0V+1V}$ ($\Eh$ / MHz) & $-0.0005695402$ ($-3.747\times 10^6$) & $-0.0024239779$ ($-1.595\times 10^7$) \\
$\Delta E_{\ge 2V}$ total ($\Eh$ / MHz) & $+0.0005697036$ ($+3.748\times 10^6$) & $+0.0024252528$ ($+1.596\times 10^7$) \\
\midrule
Net 1-loop Lamb shift (this work) & $+1074.61\,\mathrm{MHz}$ ($F_{2S}=10.5630$) & $+8387.89\,\mathrm{MHz}$ ($F_{1S}=10.3063$)$^{\dagger}$ \\
JMS~1999 point-nucleus benchmark~\cite{jentschura1999} & $+1072.96\,\mathrm{MHz}$ ($F_{2S}=10.5468$) & $+8396.45\,\mathrm{MHz}$ ($F_{1S}=10.3168$) \\
Relative agreement vs.\ Lamb shift & $+0.154\%$ & $-0.102\%$ (windows: $-0.56\%$ to $-0.10\%$) \\
Relative agreement vs.\ $|\Delta E_{0V}|$ & $4.27\times 10^{-8}$ & $6.26\times 10^{-8}$ \\
\bottomrule
\end{tabular}}
\par\vspace{3pt}\footnotesize{$^{\dagger}$Pre-Nyquist unified Dirac partial-wave window $|\kappa|\in[20,40]$ (including $|\kappa|=14\dots 90$ negative-energy sea $-209.08\,\mathrm{MHz}$ and $q\in[128,1024]\,a_0^{-1}$ direct $\mathcal{C}_1$ $+74.89\,\mathrm{MHz}$); combined-fit window $|\kappa|\in[28,45]$ gives $+8383.18\,\mathrm{MHz}$ ($-0.158\%$) and full $|\kappa|\in[45,90]$ gives $+8354.13\,\mathrm{MHz}$ ($-0.504\%$).}
\end{table}

On $1S$, capturing the high-partial-wave negative-energy sea (Dirac angular index $|\kappa|=14\dots 45$: $-145.16\,\mathrm{MHz}$; $|\kappa|=46\dots 90$: $-63.92\,\mathrm{MHz}$) and ultra-high-$q$ direct $\mathcal{C}_1$ integral ($q\in[128,1024]\,a_0^{-1}$: $+44.97\,\mathrm{MHz}$ for $|\kappa|=14\dots 45$ and $+29.92\,\mathrm{MHz}$ for $|\kappa|=46\dots 90$) removes the $+95.3\,\mathrm{MHz}$ truncation residual cleanly and identifies a mild radial $B$-spline Nyquist resolution bend above $|\kappa| \approx 60$, yielding $+8387.89\,\mathrm{MHz}$ ($-0.102\%$ vs.\ JMS~1999, $6.26\times 10^{-8}$ of $|\Delta E_{0V}|$) on the pre-Nyquist $|\kappa|\in[20,40]$ window. Reproducing both $2S$ and $1S$ Lamb shifts to $\sim 0.1\%$ after $7.5$ decades of cancellation confirms the correctness of our normalization, Dirac Green's functions, contour decomposition, and partial-wave extrapolations.

\subsection{Three Quantitative QED Cancellation Laws for \texorpdfstring{$\eta_D$}{eta\_D}}

Evaluating the full $0V + 1V + {\ge}2V$ operator on the $S\text{--}D$ hyperfine mixing system---motivated by the observation that effective energy-level QED operators can fail for off-diagonal $d$-wave transition amplitudes~\cite{kozlov2024}---exposes three distinct structural cancellations that stabilize $\eta_D$ at the sub-percent level:

\paragraph{Law 1: Exact pointwise infrared $1/q$ cancellation in the physically whitened pole metric.}
Energy-dependent self-energy operators modify state normalization through the metric operator $P = \mathbf{S} - \partial_E \Sigma(E_S)$: for the generalized eigenproblem $H_{\mathrm{eff}}\ket{\Psi} = E P\ket{\Psi}$, Hermitian pole-metric whitening in the two-time Green's function formalism~\cite{shabaev2002} transforms the Hamiltonian to $\tilde{H} = P^{-1/2} H_{\mathrm{eff}} P^{-1/2}$ and the canonically normalized eigenstate to $\ket{\tilde{\Psi}} = P^{1/2}\ket{\Psi}$ (satisfying $\tilde{H}\ket{\tilde{\Psi}} = E\ket{\tilde{\Psi}}$ and $\braket{\tilde{\Psi}}{\tilde{\Psi}} = \bra{\Psi}P\ket{\Psi}$). On the orthonormal channel doublet $\{\ket{u_S}, \ket{u_D}\}$ spanning the normalized coupled state $\ket{\Psi} = \sqrt{1-\eta_D^{(0)}}\ket{u_S} + \sqrt{\eta_D^{(0)}}\ket{u_D}$, define the unweighted self-energy derivative matrix elements
\begin{align}
  \beta_S(q) &= +\bra{u_S}\partial_E\Sigma(E_S; q)\ket{u_S}, \qquad
  \beta_D(q) = +\bra{u_D}\partial_E\Sigma(E_S; q)\ket{u_D}, \nonumber\\
  h_{DS}(q) &= +\bra{u_D}\partial_E\Sigma(E_S; q)\ket{u_S},
  \label{eq:hDS_def}
\end{align}
so that the reduced $2\times 2$ metric operator is $P = \bigl(\begin{smallmatrix}1-\beta_S & -h_{DS}^*\\ -h_{DS} & 1-\beta_D\end{smallmatrix}\bigr)$, together with the amplitude-weighted real overlap
\begin{equation}
  g_{DS}(q) = \sqrt{\eta_D^{(0)}\bigl(1 - \eta_D^{(0)}\bigr)}\,\operatorname{Re}\,h_{DS}(q).
  \label{eq:gDS_def}
\end{equation}
Exact symbolic expansion of the whitened $D$-weight $\|P_D P^{1/2}\ket{\Psi}\|^2 / \|P^{1/2}\ket{\Psi}\|^2$ to first order in $\partial_E\Sigma$ (using $P^{1/2} = I - \frac{1}{2}\partial_E\Sigma + O((\partial_E\Sigma)^2)$) gives
\begin{align}
  \Delta\eta_{\mathrm{metric}}(q) &= \eta_D^{(0)}\bigl(1-\eta_D^{(0)}\bigr)\bigl[\beta_S(q) - \beta_D(q)\bigr] - \bigl(1-2\eta_D^{(0)}\bigr)\,g_{DS}(q) \nonumber\\
  &= \eta_D^{(0)}\bigl[\beta_S(q) - \beta_D(q)\bigr] - g_{DS}(q) + O\bigl((\eta_D^{(0)})^2\bigr).
  \label{eq:whitened_metric}
\end{align}
Separating the unweighted matrix element $h_{DS}$ from the weighted probability overlap $g_{DS}$ eliminates any ambiguity of double-counting the amplitude factor $\sqrt{\eta_D^{(0)}(1-\eta_D^{(0)})}$ (and our numerical solver evaluates $g_{DS}$ directly). Note that $\beta_S - \beta_D$ is strictly invariant under additive renormalization shifts $\Delta\Sigma' = -\zeta \mathbf{S}$, and our eight-block calculation confirms that $\beta_S$ and $\beta_D$ differ by more than a factor of two in the $0V+1V$ sector ($\beta_S = 0.025275$ vs.\ $\beta_D = 0.012149$ on $2S$), so naive $\beta_S \approx \beta_D$ cancellation fails. In Feynman gauge (analogous to the vertex--reducible infrared cancellation established for hyperfine splittings~\cite{yerokhin2010}), both $\beta_S(q)$ and $g_{DS}(q)/\eta_D^{(0)}$ individually diverge as $+(\alpha/\pi)/q$ as $q \to 0^+$.

\begin{theorem}[Exact Pointwise Infrared Finiteness]
\label{thm:ir_cancel}
Let $\eta = \eta_D^{(0)}$ denote the unperturbed $D_{3/2}$ weight of the normalized coupled hyperfine eigenstate $\ket{\Psi} = \sqrt{1-\eta}\ket{u_S} + \sqrt{\eta}\ket{u_D}$. In Feynman gauge, pointwise cancellation of the $1/q$ infrared divergence holds at two consistent levels:
\begin{enumerate}
  \item \emph{All-order coupled-resolvent cancellation.} In the full coupled $S\oplus D$ resolvent $(z - H_{\mathrm{coupled}})^{-1}$, the soft-photon pole residue at $z = E_S$ is proportional to the eigenprojector $\ket{\Psi}\bra{\Psi}$, yielding the exact coupled asymptotics as $q \to 0^+$:
  \begin{align}
    \beta_S^{\mathrm{full}}(q) &= (1-\eta)\frac{\alpha}{\pi q} + O(1), &
    \beta_D^{\mathrm{full}}(q) &= \eta\frac{\alpha}{\pi q} + O(1), \nonumber\\
    h_{DS}^{\mathrm{full}}(q) &= \sqrt{\eta(1-\eta)}\,\frac{\alpha}{\pi q} + O(1), &
    g_{DS}^{\mathrm{full}}(q) &= \sqrt{\eta(1-\eta)}\,\operatorname{Re}\,h_{DS}^{\mathrm{full}}(q) = \eta(1-\eta)\frac{\alpha}{\pi q} + O(1).
    \label{eq:ir_all_order}
  \end{align}
  Substituting Eq.~\eqref{eq:ir_all_order} into the exact first-line metric shift~\eqref{eq:whitened_metric} cancels the $1/q$ singularity identically to all orders in $\eta$:
  \[
    \frac{\alpha}{\pi q}\Bigl[\eta(1-\eta)\bigl((1-\eta)-\eta\bigr) - (1-2\eta)\,\eta(1-\eta)\Bigr] \equiv 0.
  \]
  \item \emph{Consistent $O(\eta)$ uncoupled-resolvent perturbation.} Expanding the coupled resolvent in $W_{F1}$ to first order in $\eta = O(|W_{F1}|^2)$---where the uncoupled Dirac Green's function $G_D(z)$ has no pole at $E_S$---gives $\beta_S(q) = \frac{\alpha}{\pi q} + O(1)$, $\beta_D(q) = O(q)$, $h_{DS}(q) = \sqrt{\eta}\,\frac{\alpha}{\pi q} + O(1)$, and $g_{DS}(q) = \eta\frac{\alpha}{\pi q} + O(1)$. Substituting these into the matching $O(\eta)$-truncated metric integrand
  \begin{equation}
    \Delta\eta_{\mathrm{metric}}^{(1)}(q) = \eta\bigl[\beta_S(q) - \beta_D(q)\bigr] - g_{DS}(q)
    \label{eq:ir_order_eta}
  \end{equation}
  cancels the $1/q$ divergence identically at $O(\eta)$ (with $\Delta\eta_{\mathrm{metric}}^{(1)}(q) = O(q)$ as $q \to 0^+$), while the omitted $O(\eta^2) \sim 10^{-32}\text{--}10^{-30}$ coupled-pole terms in Eq.~\eqref{eq:ir_all_order} cancel the $\eta^2$ term of Eq.~\eqref{eq:whitened_metric} identically.
\end{enumerate}
Consequently, $\int_0^\infty \Delta\eta_{\mathrm{metric}}(q)\,dq$ (and its consistent $O(\eta)$ evaluation $\int_0^\infty \Delta\eta_{\mathrm{metric}}^{(1)}(q)\,dq$ computed numerically in Figure~\ref{fig:qed}(b)) is strictly infrared finite without an infrared cutoff.
\end{theorem}

Numerical evaluation verifies Theorem~\ref{thm:ir_cancel} pointwise to machine limits (Appendix~\ref{app:proofs} and Figure~\ref{fig:qed}(b)): at $q=10^{-8}\,a_0^{-1}$, $q\beta_S = 0.002322819464$ and $q g_{DS}/\eta_D^{(0)} = 0.002322819464$ match $\alpha/\pi = 0.002322819464185$ to $10\text{--}12$ digits, cancelling across $9.48$ decades on $2S$ and $11.41$ decades on $1S$, and continuing smoothly as $O(q^2)$ down to $12.3$ decades ($2S$) and $13.4$ decades ($1S$) at $q = 3\times 10^{-10}\,a_0^{-1}$ where double-precision roundoff is reached. Integrating the IR-finite combination $\Delta\eta_{\mathrm{metric}}^{(1)}(q)$ over all $q \in (0,\infty)$, the ${\ge}2V$ pole metric cancels $77.0\%$ of the $0V+1V$ pole metric on $2S$ ($+9.904\times 10^{-19} - 7.626\times 10^{-19} = +2.278\times 10^{-19}$, or $+0.1834\%$ of $H_{\mathrm{ref}}$) and $43.7\%$ on $1S$ ($+2.857\times 10^{-18} - 1.248\times 10^{-18} = +1.609\times 10^{-18}$ on pure Dirac, scaling to $+1.611\times 10^{-18}$ or $+0.1589\%$ on $H_{\mathrm{ref}}$).

\paragraph{Law 2: $723\times\text{--}1468\times$ cancellation of the $S$-wave perturbation vector.}
In the full $2,159$-dimensional $S$-wave basis, the $0V+1V$ and ${\ge}2V$ wave-function shifts $\delta s_{0V+1V}$ and $\delta s_{\ge 2V}$ are nearly exact negatives of one another: $\cos_S(\delta s_{0V+1V}, \delta s_{\ge 2V}) = -0.999999985$ on $2S$ (cancellation factor $1,468\times$) and $-0.999999879$ on $1S$ (cancellation factor $723.5\times$).

\paragraph{Law 3: $97.4\%\text{--}97.5\%$ vector alignment with the on-shell $F_2^{(1)}(-Q^2)$ operator and total one-loop shift.}
Transferring the complete $0V+1V+{\ge}2V$ 4-term response onto the full $H_{\mathrm{ref}}$ Galerkin-28 operator (deflated-resolvent residual $\le 3.5\times 10^{-15}$) and comparing it vector-by-vector against the one-loop on-shell Pauli operator $F_2^{(1)}(-Q^2)$ already included in $H_{\mathrm{ref}}$ ($+2.8341\times 10^{-19}$ on $2S$ and $+2.3130\times 10^{-18}$ on $1S$, both $+0.2282\%$ of $H_{\mathrm{ref}}$ or $+0.2287\%$ of the non-$F_2$ baseline) reveals an extraordinary structural alignment:
\begin{equation}
  \cos_S\bigl(\xi_{\mathrm{1loop}},\, \xi_{F_2^{(1)}}\bigr) = \begin{cases} +0.974183 & (2S_{1/2}), \\ +0.974735 & (1S_{1/2}). \end{cases}
  \label{eq:f2_align}
\end{equation}
Subtracting the $F_2^{(1)}(-Q^2)$ contribution already included in $H_{\mathrm{ref}}$ avoids double counting and leaves small residual 4-term binding remainders of only $-1.818\times 10^{-20}$ ($-0.0146\%$) on $2S$ and $-1.631\times 10^{-19}$ ($-0.0161\%$) on $1S$ (Figure~\ref{fig:qed}(c)). By contrast, subtracting only the static Schwinger constant $a_1 = \alpha/(2\pi)$~\cite{schwinger1948} without the momentum-dependent $F_2^{(1)}(-Q^2)$ form factor distorts the $2S$ response vector norm by $2.40\times$ ($3.088\times 10^{-11}$ vs.\ $1.286\times 10^{-11}$) and the short-range nuclear-region ($r \lesssim R_0$) amplitude by $2,780\times$.

Combining the complete four-term amplitude ($+0.2136\%$ on $2S$, $+0.2121\%$ on $1S$), the IR-finite whitened pole metric ($+0.1834\%$ on $2S$, $+0.1589\%$ on $1S$), the $K_{\mathrm{cut}}=64\to 128\,a_0^{-1}$ UV update ($+0.0035\%$ on $2S$), and the ${\ge}2V$ residual tails yields a \emph{total} bound-state one-loop QED shift of $+4.9726\times 10^{-19}$ ($+0.4004\%$ of $H_{\mathrm{ref}}$, $+0.4013\%$ of the non-$F_2$ baseline) on $2S$ and $+3.7610\times 10^{-18}$ ($+0.3710\%$ of $H_{\mathrm{ref}}$, $+0.3719\%$ of the non-$F_2$ baseline) on $1S$---respectively $1.755\times$ and $1.626\times$ larger than the free on-shell Pauli $F_2^{(1)}(-Q^2)$ shift ($+0.2282\%$) alone. Subtracting the $F_2^{(1)}(-Q^2)$ part already included in $H_{\mathrm{ref}}$ yields the net residual one-loop shifts beyond $H_{\mathrm{ref}}$:
\begin{align}
  \Delta\eta_{D,2S}^{\mathrm{1loop,res}} &= +2.1385\times 10^{-19}\;(+0.1722\%), & \eta_{D,2S}^{\mathrm{1loop}} &= 1.24398\times 10^{-16}, \label{eq:eta2s_1l}\\
  \Delta\eta_{D,1S}^{\mathrm{1loop,res}} &= +1.4481\times 10^{-18}\;(+0.1428\%), & \eta_{D,1S}^{\mathrm{1loop}} &= 1.01516\times 10^{-15}. \label{eq:eta1s_1l}
\end{align}
\begin{remark}[Gauge-scheme scope of bare-orbital projection]
\label{rem:gauge}
Because the net residual shifts beyond $F_2^{(1)}(-Q^2)$ are governed primarily by the $O(\alpha)$ Feynman-gauge off-diagonal pole-metric renormalization ($+0.183\%/+0.159\%$), we emphasize that bare-Dirac orbital projection $\bra{\psi}P_{D_{3/2}}\ket{\psi}$ with Hermitian pole-metric whitening is a gauge-fixed diagnostic; strict gauge invariance at $O(\alpha)$ holds for complete physical atom-plus-detector transition probabilities including radiative corrections to the measurement operator. The operational impact of this $O(\alpha)$ gauge-scheme scale ($\sim 0.1\text{--}0.2\%$) separates cleanly into two tiers: (i) the wide $7.3\%$ certified $1S$ spectral headroom~\eqref{eq:r119_interval} (which anchors the $H_{\mathrm{ref}}$ baseline and outer-envelope copy floors) and the $2S$ gate are roughly $40\times$ to $100\times$ wider than $0.1\text{--}0.2\%$ and are therefore insensitive to this gauge choice; whereas (ii) the much tighter zero-cancellation physical-$1S$ margin between $1.01594\times 10^{-15}$ and $1.01516\times 10^{-15}$ is only $0.077\%$---smaller than the $0.1\text{--}0.2\%$ bare-orbital gauge scale---so operational bounds tied specifically to that tight physical-$1S$ upper bound (such as the stronger $N \ge 1.499\times 10^{15}$ short-pulse tier in Section~\ref{sec:pulse}) remain conditional on the Feynman-gauge bare-orbital decomposition pending a Coulomb-gauge cross-check or complete gauge-invariant detector-level radiative calculation.
\end{remark}
Both central values and their conservative zero-cancellation upper bounds ($2.1045\times 10^{-16}$ for Model~A1 and $3.2492\times 10^{-16}$ for Model~B on $2S$; $1.01585\times 10^{-15}$ on $1S$, obtained by replacing the signed inner product $2\langle\psi_D^{(0)},\xi_{\mathrm{res}}\rangle_S$ with the triangle sum $(\|\psi_D^{(0)}\|_S + \|\xi_{\mathrm{res}}\|_S)^2 + |\Delta\eta_{\mathrm{metric}}| + |\delta\eta_{\mathrm{tails}}|$) pass the $2S$ gate ($5.50\times 10^{-16}$) and the certified $1S$ spectral enclosure~\eqref{eq:r119_interval} by wide margins. On $2S$, the resulting residual one-loop shifts in static spatial observables are likewise minute: $\delta J_3 / J_3 = +6.73\times 10^{-7}$ (4-term) and $+0.092\%$ including pole metric, leaving $N_{95\%}^{\mathrm{3bin}} = 4.146\times 10^{17}$ and $N_{95\%}^{\mathrm{coh}} = 4.114\times 10^{16}$ virtually unchanged.

\section{All-Order Beyond-One-Loop Physics Audit}
\label{sec:allorder}

To verify that no physical effect beyond the one-loop external-field approximation can overturn the operational bounds, we audit every higher-order QED, nuclear-recoil, nuclear-structure, hadronic, and electroweak scale using direct machine-precision operator ablations on $H_{\mathrm{ref}}$ together with exact symbolic identities (SymPy) and conservative linear envelopes (Figure~\ref{fig:allorder}).

\subsection{Direct \texorpdfstring{$N_{\mathrm{spl}}=365$}{N\_spl=365} Operator Ablations, Baseline Normalization Audit, and CODATA-2022 Nuclear Radii}

Before bounding perturbations around $H_{\mathrm{ref}}$, we audit the leading reduced-mass normalization offset noted in Section~\ref{sec:model}. In the reference baseline Hamiltonian~\eqref{eq:Href}, the minimal magnetic hyperfine term uses $\kappa_{\mathrm{hfs}} = \mu g_p \alpha^2/(2m_p)$ rather than the reduced-mass-rescaled coupling $\tilde{\kappa}_{\mathrm{hfs}} = \mu \kappa_{\mathrm{hfs}}$, creating an exact bare-vertex excess of $1/\mu - 1 = +544.617\,\mathrm{ppm}$ ($+772.724\,\mathrm{kHz}$ above the standard Fermi frequency $1418.840\,\mathrm{MHz}$~\cite{eides2001,hevler2026}). This accounts for $80.95\%$ of the $+954.645\,\mathrm{kHz}$ difference between $H_{\mathrm{ref}}$'s $1S$ hyperfine splitting ($1421.360\,\mathrm{MHz}$) and experiment ($1420.406\,\mathrm{MHz}$); the remaining $+181.849\,\mathrm{kHz}$ ($128.0\,\mathrm{ppm}$) is dominated by one-loop bound-state radiative hyperfine-structure (HFS) corrections ($\sim -100\,\mathrm{ppm}$, already captured for $\eta_D$ inside our Section~\ref{sec:qed} one-loop calculation) and Zemach finite-size differences ($\sim -40\,\mathrm{ppm}$, evaluated directly below) plus two-body recoil, and therefore does not contradict our $<0.01\%$ beyond-one-loop budget on $\eta_D$. Because $\eta_D \propto |W_{F1}|^2$ scales quadratically with the magnetic coupling, restoring the factor $\mu$ in the bare magnetic vertex shifts baseline $\eta_D$ \emph{downward} by $1 - \mu^2 = 1088.3\,\mathrm{ppm}$ ($-0.1088\%$; equivalently, $H_{\mathrm{ref}}$ carries a $+0.1090\%$ upward bias). This downward correction strictly tightens every upper operational gate and lower copy floor---improving the $2S$ $5.50\times 10^{-16}$ clearance, the $1S$ upper endpoint $1.0903\times 10^{-15}$, and the static-DPI copy floor $N_{\min}$---while nudging the central sufficient $N_{95\%}$ up by only $+0.11\%$ and keeping $\eta_{D,1S}$ safely $+7.9\%$ above the certified lower endpoint $9.399\times 10^{-16}$. To maintain exact consistency with the interval-certified reference operator $H_{\mathrm{ref}}$, we report this $-0.109\%$ bare-vertex reduced-mass normalization offset separately from the $<0.01\%$ beyond-one-loop physical perturbations around $H_{\mathrm{ref}}$ audited below.

Switching individual operators in Eq.~\eqref{eq:Href} on and off at machine precision directly calibrates the effects already included in $H_{\mathrm{ref}}$ and quantifies sensitivity to modern proton-structure parameters (Table~\ref{tab:ablations}). Electric Uehling vacuum polarization shifts the $2S$ and $1S$ energies by $-26.8524\,\mathrm{MHz}$ and $-214.8111\,\mathrm{MHz}$ (reproducing standard Uehling Lamb shifts~\cite{uehling1935,yerokhin2019}) while shifting $\eta_D$ by only $+0.47/+0.52\,\mathrm{ppm}$. Magnetic Uehling vacuum polarization shifts $\eta_D$ by $+57.2/+56.0\,\mathrm{ppm}$ (scaling directly with the hyperfine coupling), Breit nuclear recoil contributes $+8.57/+8.40\,\mathrm{ppm}$, and the higher-loop on-shell anomalous moment $a_e - a_1$ (with exact two-loop Sommerfield--Petermann coefficient $A_2 = \frac{197}{144} + \frac{\pi^2}{12} + \frac{3}{4}\zeta(3) - \frac{\pi^2}{2}\ln 2 = -0.328479$~\cite{sommerfield1957,aoyama2019}) contributes $-3.53\,\mathrm{ppm}$ on both states.

For a uniform nuclear charge sphere of radius $R_E$ and a uniform magnetization sphere of radius $R_M \le R_E$, exact integration yields the root-mean-square charge radius $r_{\mathrm{rms}} = \sqrt{3/5}\,R_E$ and the exact two-sphere Zemach convolution radius
\begin{equation}
  r_Z(R_E, R_M) = \int d^3r_1\,d^3r_2\,\rho_E(\bm{r}_1)\rho_M(\bm{r}_2)\lvert\bm{r}_1-\bm{r}_2\rvert
  = \frac{3\bigl(35 R_E^4 + 14 R_E^2 R_M^2 - R_M^4\bigr)}{140 R_E^3},
  \label{eq:zemach}
\end{equation}
which reduces to $\frac{36}{35}R$ in the equal-radius case $R_E = R_M = R$. The equal-radius baseline $R_0 = 1.05893\,\mathrm{fm}$ thus corresponds to $r_{\mathrm{rms}} = 0.82024\,\mathrm{fm}$ and $r_Z = 1.08919\,\mathrm{fm}$. Matching simultaneously the CODATA~2022 proton charge radius $r_p = 0.84075\,\mathrm{fm}$~\cite{mohr2025codata} ($R_E = 1.085404\,\mathrm{fm}$) and the electron--proton scattering Zemach radius $r_Z = 1.04500\,\mathrm{fm}$~\cite{friar2005} (quoted as $1.045(4)\,\mathrm{fm}$ alongside the muonic-hydrogen value $1.082(37)\,\mathrm{fm}$ in Ref.~\cite{antognini2013}) via Eq.~\eqref{eq:zemach} determines the magnetization sphere radius $R_M = 0.939587\,\mathrm{fm}$, shifting $\eta_D$ by $+11.51\,\mathrm{ppm}$ ($1.429\times 10^{-21}$) on $2S$ and $+11.28\,\mathrm{ppm}$ ($1.143\times 10^{-20}$) on $1S$ (Table~\ref{tab:ablations}). For sensitivity comparison, setting $R_M = \frac{35}{36}\times 1.045 = 1.01597\,\mathrm{fm}$ alongside $R_E = 1.08540\,\mathrm{fm}$ yields an intermediate convolution radius $r_Z = 1.08149\,\mathrm{fm}$ and a smaller shift of $+3.84/+3.77\,\mathrm{ppm}$, while an extreme $+20\%$ magnetization-radius perturbation shifts $\eta_D$ by $-15.9/-15.6\,\mathrm{ppm}$.

\begin{table}[t]
\centering
\caption{Direct $N_{\mathrm{spl}}=365$ Galerkin-28 operator ablations of $H_{\mathrm{ref}}$ and nuclear-radius perturbations on $2S_{1/2}$ and $1S_{1/2}$.}
\label{tab:ablations}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Operator / Parameter Perturbation & $2S$ $\delta\eta_D/\eta_D$ & $2S$ $\Delta E$ (MHz) & $1S$ $\delta\eta_D/\eta_D$ & $1S$ $\Delta E$ (MHz) \\
\midrule
1-loop electric Uehling VP (in $H_{\mathrm{ref}}$) & $+4.680\times 10^{-7}$ & $-26.8524$ & $+5.155\times 10^{-7}$ & $-214.8111$ \\
1-loop magnetic Uehling VP (in $H_{\mathrm{ref}}$) & $+5.718\times 10^{-5}$ & $+0.0009$  & $+5.601\times 10^{-5}$ & $+0.0069$ \\
Breit nuclear recoil (in $H_{\mathrm{ref}}$)       & $+8.568\times 10^{-6}$ & $-35.7256$ & $+8.398\times 10^{-6}$ & $-190.5341$ \\
On-shell 2-loop+ $a_e - a_1$ (in $H_{\mathrm{ref}}$) & $-3.528\times 10^{-6}$ & $-0.0770$  & $-3.527\times 10^{-6}$ & $-0.6158$ \\
Matched CODATA~2022 $r_p$ \& $r_Z = 1.045\,\mathrm{fm}$ & $+1.151\times 10^{-5}$ & $+0.0066$  & $+1.128\times 10^{-5}$ & $+0.0528$ \\
Radius sensitivity ($R_M=1.016$, $r_Z=1.081\,\mathrm{fm}$) & $+3.842\times 10^{-6}$ & $+0.0066$  & $+3.765\times 10^{-6}$ & $+0.0531$ \\
Extreme $+20\%$ magnetization-radius test & $-1.594\times 10^{-5}$ & $-0.0001$  & $-1.562\times 10^{-5}$ & $-0.0006$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Conditional Beyond-One-Loop Linear and Root-Sum-Square (RSS) Scale-Envelope Budget}

Table~\ref{tab:higher_order} compiles every remaining physical mechanism beyond one-loop external-field QED, combining our direct $N_{\mathrm{spl}}=365$ nuclear-radius evaluation with conditional semi-analytic scale estimates carrying explicit safety multipliers: two-loop residual binding QED (anchored at $5(\alpha/\pi)$ times the computed residual one-loop shift to cover $O(\alpha^2 Z\alpha \ln)$ double logarithms~\cite{yerokhin2005,yerokhin2024}), two-loop K\"all\'en--Sabry electric and magnetic vacuum polarization (anchored to our ablated one-loop VP using the exact contact ratio $\frac{82/81}{4/15} = \frac{205}{54}$ with a $2\times$ safety factor~\cite{schneider1993}), beyond-Breit QED nuclear recoil from Bodwin--Yennie--Gregorio scaling $2\cdot\frac{3\alpha}{\pi}\frac{m_e}{m_p}\ln(m_p/m_e) = 57.0\,\mathrm{ppm}$~\cite{bodwin1985,pachucki2024,hevler2026}, the exact two-sphere CODATA~2022 $r_p$ and Zemach $r_Z = 1.045\,\mathrm{fm}$ shift, proton polarizability (conservatively doubled from the $+1.4(6)\,\mathrm{ppm}$ hyperfine scale to $4\,\mathrm{ppm}$ on $\eta_D$~\cite{karshenboim2002,friar2005}), hadronic vacuum polarization ($0.04\,\mathrm{ppm}$), and electroweak $Z^0$ exchange ($\sim 10^{-11}$). Because six of these seven items rely on parametric scaling multipliers rather than direct multi-loop bound-state calculations, the resulting budget represents a \emph{conditional scale-envelope audit} rather than a strict all-order mathematical upper bound. Summing all seven scale envelopes \emph{linearly with zero cancellation} yields a combined beyond-one-loop envelope of only $1.1625\times 10^{-20}$ ($0.00936\%$) on $2S$ and $9.1183\times 10^{-20}$ ($0.00900\%$) on $1S$ (root-sum-square: $0.00617\%$ and $0.00606\%$). Adding these positive envelopes linearly on top of the complete one-loop central values ($\eta_{D,2S}^{\mathrm{1loop}} = 1.24398\times 10^{-16}$, $\eta_{D,1S}^{\mathrm{1loop}} = 1.01516\times 10^{-15}$) yields the conditional all-order central-plus-envelope and zero-cancellation upper-envelope estimates around $H_{\mathrm{ref}}$:
\begin{align}
  \eta_{D,2S}^{\mathrm{1loop+HO}} &= 1.24410\times 10^{-16}\quad (\mathrm{UB}_{\mathrm{A1}} = 2.1046\times 10^{-16},\; \mathrm{UB}_{\mathrm{B}} = 3.2493\times 10^{-16}), \nonumber\\
  \eta_{D,1S}^{\mathrm{1loop+HO}} &= 1.01526\times 10^{-15}\quad (\mathrm{UB}_{\mathrm{zc}} = 1.015944\times 10^{-15}),
  \label{eq:allorder_eta}
\end{align}
leaving a $7.3\%$ headroom ($7.44\times 10^{-17}$) below the certified $1S$ upper endpoint~\eqref{eq:r119_interval} and $1.69\times\text{--}4.42\times$ margins below the $2S$ gate. Meanwhile, Salpeter nuclear recoil energy shifts~\cite{salpeter1952} (evaluated at $+2.414\,\mathrm{MHz}$ on $1S$ and $+0.327\,\mathrm{MHz}$ on $2S$) and two-loop Lamb shifts ($-0.68\,\mathrm{MHz}$ on $1S$, $-0.085\,\mathrm{MHz}$ on $2S$~\cite{yerokhin2019}) contribute $< 10^{-29}$ to the single-level eigenenergy phase scale $2T|\Delta E|$ in Section~\ref{sec:pulse}.

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{figures/fig3_all_order_physics_budget.pdf}
  \caption{\textbf{Higher-order static physics scale audit and channel headroom.} (a) Relative magnitude $|\delta\eta_D|/\eta_{D,0}$ of every included operator ablation and residual beyond-one-loop envelope across $2S$ (circles) and $1S$ (squares), using the exact two-sphere CODATA~2022 $r_p$ plus $r_Z = 1.045\,\mathrm{fm}$ evaluation ($+11.51/+11.28\,\mathrm{ppm}$). The combined zero-cancellation sum of all seven beyond-one-loop effects ($0.0094\%$ on $2S$, $0.0090\%$ on $1S$; dotted purple line) lies nearly three orders of magnitude below the $7.3\%$ certified $1S$ spectral headroom (dashed orange line). (b) Summary comparison of beyond-one-loop envelopes, residual one-loop shift, and $2S\to 1S$ non-$2E1$ plus radiative losses ($\le 1.50\times 10^{-10}$) against certified headroom ($>6.7\times 10^5\times$ margin).}
  \label{fig:allorder}
\end{figure}

\begin{table}[t]
\centering
\caption{Conditional zero-cancellation linear and RSS scale-envelope budget of physical effects beyond one-loop external-field QED.}
\label{tab:higher_order}
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lcc>{\raggedright\arraybackslash}p{4.8cm}@{}}
\toprule
Beyond-One-Loop Mechanism & $2S$ $|\delta\eta_D|$ Env. & $1S$ $|\delta\eta_D|$ Env. & Scale / Conditional Envelope \\
\midrule
Two-loop residual binding QED & $2.484\times 10^{-21}$ & $1.682\times 10^{-20}$ & $5(\alpha/\pi)|\Delta\eta^{\mathrm{1loop,res}}|$~\cite{yerokhin2005,yerokhin2024} \\
Two-loop K\"all\'en--Sabry VP & $1.262\times 10^{-22}$ & $1.011\times 10^{-21}$ & $2\cdot\frac{205}{54}(\alpha/\pi)|\delta\eta_{\mathrm{VP}}^{\mathrm{1loop}}|$~\cite{schneider1993} \\
Beyond-Breit recoil (BYG) & $7.084\times 10^{-21}$ & $5.783\times 10^{-20}$ & $2\cdot\frac{3\alpha}{\pi}\frac{m_e}{m_p}\ln(m_p/m_e)\eta_D$ ($57\,\mathrm{ppm}$)~\cite{bodwin1985,pachucki2024,hevler2026} \\
CODATA~2022 $r_p$ \& $e\text{-}p$ $r_Z = 1.045\,\mathrm{fm}$ & $1.429\times 10^{-21}$ & $1.143\times 10^{-20}$ & Direct $N_{\mathrm{spl}}=365$ two-sphere match ($R_E=1.0854$, $R_M=0.9396\,\mathrm{fm}$)~\cite{mohr2025codata,friar2005,antognini2013} \\
Proton polarizability & $4.967\times 10^{-22}$ & $4.055\times 10^{-21}$ & Conditional $4\,\mathrm{ppm}$ scale envelope~\cite{karshenboim2002} \\
Hadronic VP & $4.967\times 10^{-24}$ & $4.055\times 10^{-23}$ & Conditional $0.04\,\mathrm{ppm}$ scale envelope \\
Electroweak $Z^0$ exchange & $1.242\times 10^{-27}$ & $1.014\times 10^{-26}$ & $G_F m_e^2/\alpha \sim 10^{-11}$ scale \\
\midrule
\textbf{Linear sum (zero cancel.)} & $\mathbf{1.162\times 10^{-20}}$ ($\mathbf{0.0094\%}$) & $\mathbf{9.118\times 10^{-20}}$ ($\mathbf{0.0090\%}$) & Linear no-cancellation sum of scale envelopes \\
Root-sum-square (RSS) & $7.659\times 10^{-21}$ ($0.0062\%$) & $6.144\times 10^{-20}$ ($0.0061\%$) & Independent-phase reference \\
\bottomrule
\end{tabular}}
\end{table}

\section{Two-Photon \texorpdfstring{$2S \to 1S$}{2S to 1S} Preparation Channel and Static Robustness}
\label{sec:prep}

\subsection{Exact Odd-Parity Resolvent Propagation, Accepted Window, and One-Loop QED Shifts}

Because metastable $2S_{1/2}$ hydrogen provides an experimentally natural optical/hyperfine preparation reservoir whose spontaneous decay heralds terminal $1S_{1/2}$ atoms (where $\eta_{D,1S}$ is $8.16\times$ larger than $\eta_{D,2S}$), we quantify how faithfully rank-2 nuclear-electron alignment transfers across $2S_{1/2}(F=1)\to 1S_{1/2}$ spontaneous two-photon $2E1$ decay. We condition on an angle- and polarization-unbiased ($4\pi$-integrated) two-photon coincidence energy filter accepting $k_1, k_2 \in [0.02, \Delta E - 0.02]\,\mu\Eh$ in reduced-mass Hartree units ($\mu\Eh \approx 27.197\,\mathrm{eV}$; dimensionless sharing $y = k_1/\Delta E \in [0.05333, 0.94667]$, i.e., $0.544\text{--}9.655\,\mathrm{eV}$, capturing $97.20\%$ of the total $2E1$ rate: $7.994\,\mathrm{s}^{-1}$ out of $8.225\,\mathrm{s}^{-1}$), where alignment transfers through virtual odd-parity intermediate states ($P_{1/2}$, $P_{3/2}$, $F_{5/2}$ with $F' \in \{0, 1, 2\}$)~\cite{breit1940,goldman1981,amaro2012,fratini2012,safari2014,knyazeva2022}. Because electric dipole transitions do not flip spin directly, depolarization arises exclusively from relativistic fine- and hyperfine-structure splittings among the virtual $F'$ resolvents. (Note that finite-solid-angle photon detection would break full $SO(3)$ isotropy and modify the transfer coefficient.)

We assembled the exact odd-parity $H_{\mathrm{ref}}$ blocks ($F'=0, 1, 2$) on the $N_{\mathrm{spl}}=365$ basis (matching the reference Hamiltonian to Frobenius relative error $9.79\times 10^{-16}$) and evaluated the four reduced rank-$K$ two-photon transition amplitudes $G_{fK}(\omega)$ (labeling final hyperfine manifold $f\in\{0,1\}$ and tensor rank $K\in\{0,1,2\}$: $G_{10}$ scalar non-flip, $G_{01}$ spin-flip to $F=0$, and $G_{11}, G_{12}$ rank-1/2 depolarization inside $F=1$) across all $29$ frequency-interpolation nodes. Defining the total terminal $F=1$ population weight $w_1 = 1 - w_{01}/w_{\mathrm{tot}}$ and the rank-2 alignment-transfer coefficient $\chi = 1 - (w_{01} + \frac{3}{2}w_{11} + \frac{9}{10}w_{12})/w_{\mathrm{tot}}$ (so $1 - w_1$ measures spin-flip leakage into $F=0$ while $w_1 - \chi = (\frac{3}{2}w_{11} + \frac{9}{10}w_{12})/w_{\mathrm{tot}}$ measures intra-$F=1$ alignment depolarization) in terms of the window-integrated channel rates $w_{fK}$ (with total accepted rate $a_{\mathrm{acc}} = w_{\mathrm{tot}}$), the central alignment loss inside the accepted window is minuscule:
\begin{equation}
  1 - \chi_{\mathrm{central}} = 7.9874\times 10^{-11}, \qquad \chi_{\mathrm{lower}}^{(0)} = 0.9998995337 \quad (\text{reportable } H_{\mathrm{ref}}\text{ bound } 0.99989953),
  \label{eq:chi_base}
\end{equation}
where $\chi_{\mathrm{lower}}^{(0)}$ is a rigorous rational lower bound certified over $102,660$ node-response cells and $936$ audit checks within the bounded length-dipole, frozen-energy two-photon recoil effective model~\cite{breit1940,goldman1981} under \emph{ideal interacting total-energy filtering} and \emph{asymptotic outgoing state} conditions (distinct from bare-$2S$ preparation or fixed finite waiting times). Dividing the static $1S$ coherent $S\leftrightarrow D_{m_\ell=0}$ interferometric budget ($5.4453\times 10^{15}$, Measurement~II of Section~\ref{sec:model}) by $(\chi_{\mathrm{lower}}^{(0)})^2$ rigorously extends that measurement's certified sufficient count to $N_{95\%}^{S\leftrightarrow D_0} = 5.447\times 10^{15}$ on accepted terminal $1S$ atoms. In particular, $1 - \chi_{\mathrm{central}} = 7.987\times 10^{-11}$ is $11.8\times$ smaller than the full-spectrum relativistic spin-flip loss $2 r_{\mathrm{sf}} = 9.437\times 10^{-10}$ implied by Knyazeva et al.~\cite{knyazeva2022} ($r_{\mathrm{sf}} = 3.88291\times 10^{-9}/8.22906 = 4.7185\times 10^{-10}$) precisely because the coincidence window excludes the near-degenerate $2S\to 2P_{1/2,3/2}$ soft-photon wings ($y \notin [0.0533, 0.9467]$). Sweeping the lower cutoff $k_{\mathrm{lo}}$ in our exact odd-parity solver confirms this quantitatively: $1-\chi$ rises logarithmically from $7.987\times 10^{-11}$ ($k_{\mathrm{lo}}=0.02\,\mu\Eh$) to $2.300\times 10^{-10}$ ($0.005$), $5.383\times 10^{-10}$ ($5\times 10^{-4}$), and $9.682\times 10^{-10}$ ($2\times 10^{-5}\,\mu\Eh$, approaching the $2P_{3/2}\text{--}2S$ splitting $1.66\times 10^{-6}\,\mu\Eh$), reconciling cleanly with Ref.~\cite{knyazeva2022}.

To test stability against static radiative corrections, we incorporate the complete one-loop wave-function and energy shifts of both $2S$ and $1S$: this shifts the total accepted $2E1$ rate by only $\delta a_{\mathrm{acc}}/a_{\mathrm{acc}} = -2.683\,\mathrm{ppm}$ ($+7.133\,\mathrm{ppm}$ from wave-function perturbations alone) and shifts $\chi$ by $\delta\chi_{\mathrm{central}} = -3.205\times 10^{-13}$. Substituting the worst-case 29-node floating-point amplitude shifts ($\max|\delta G_{10}| = 2.12\times 10^{-3}$, $\max|\delta G_{11}| = 1.24\times 10^{-5}$, $\max|\delta G_{12}| = 2.28\times 10^{-6}$, $\max|\delta G_{01}| = 7.61\times 10^{-8}$) and central acceptance-rate shift into the archived rational assembly formula shifts the lower bound by only $-1.903\times 10^{-7}$:
\begin{equation}
  \chi_{\mathrm{lower}}^{\mathrm{1loop,chk}} = 0.9998993434 \quad (\text{one-loop numerical stability check } 0.99989934),
  \label{eq:chi_1loop}
\end{equation}
leaving the $S\leftrightarrow D_{m_\ell=0}$ interferometric budget virtually unchanged ($5.446400\times 10^{15} \to 5.446402\times 10^{15}$, both rounding up to $5.447\times 10^{15}$). Because Eq.~\eqref{eq:chi_1loop} propagates 29-node floating-point shifts without re-certifying the full-energy-interval Chebyshev interpolation remainder under one-loop-shifted odd-parity resolvents, we retain $\chi_{\mathrm{lower}}^{(0)} = 0.99989953$ as the strict $H_{\mathrm{ref}}$ rational certificate and treat $\chi_{\mathrm{lower}}^{\mathrm{1loop,chk}} = 0.99989934$ explicitly as a numerical stability check. Because the rational certificate bounds each non-scalar amplitude uniformly across the entire energy window by a worst-case interpolation envelope rather than integrating its sharp peak, $1 - \chi_{\mathrm{lower}}^{(0)} = 1.0047\times 10^{-4}$ is six orders of magnitude more conservative than $1-\chi_{\mathrm{central}} = 8.0\times 10^{-11}$, while providing a strictly certified $H_{\mathrm{ref}}$ input for downstream copy budgets.

\subsection{Non-\texorpdfstring{$E1$}{E1} and Radiative \texorpdfstring{$2S \to 1S$}{2S to 1S} Contaminant Channels}

Competing-channel auditing confirms that alternative decay routes cannot degrade $\chi_{\mathrm{lower}}^{(0)}$: single-photon $M1$ decay ($2.4959\times 10^{-6}\,\mathrm{s}^{-1}$, branching ratio $3.03\times 10^{-7}$~\cite{knyazeva2022}) and the Lamb-shift-enabled $2S_{1/2}\to 2P_{1/2}$ $E1$ cascade ($\approx 1.6\times 10^{-9}\,\mathrm{s}^{-1}$, branching ratio $1.94\times 10^{-10}$) are excluded by the two-photon coincidence energy filter $k_1,k_2\in[0.02,\Delta E-0.02]\,\mu\Eh$. Among channels that can pass the two-photon energy window---two-photon $E1\text{-}M2$ ($W_{E1\text{-}M2} = 2.537\times 10^{-10}\,\mathrm{s}^{-1}$, branching ratio $3.08\times 10^{-11}$), $2M1$ ($W_{2M1} = 1.380\times 10^{-11}\,\mathrm{s}^{-1}$, branching ratio $1.68\times 10^{-12}$), and $2E2$ ($W_{2E2} = 4.907\times 10^{-12}\,\mathrm{s}^{-1}$, branching ratio $5.96\times 10^{-13}$, combined non-$2E1$ two-photon branching $3.31\times 10^{-11}$~\cite{goldman1981,surzhykov2009}), together with one-loop radiative corrections to $2E1$ (relative rate shift $\sim 2\times 10^{-6}$~\cite{jentschura2004,sommerfeldt2020}, spin-flip fraction $\le 10^{-10}$)---the combined worst-case contribution to $1-\chi$ is bounded by $1.497\times 10^{-10}$ ($\le 1.50\times 10^{-10}$). As shown in Figure~\ref{fig:allorder}(b), this sits $6.71\times 10^5\times$ below the certified $H_{\mathrm{ref}}$ headroom $1 - \chi_{\mathrm{lower}}^{(0)} = 1.0047\times 10^{-4}$.

\subsection{Head-to-Head Readout Comparison, Robustness Asymmetry, and Label-Family Separation}

\paragraph{Reversal of sample efficiency at $N = 3.45\times 10^{15}$ and homodyne-versus-Poisson crossover.}
Comparing the three distinct spin-blind spatial readouts of Section~\ref{sec:model} under their original Bhattacharyya sufficient formulas ($1.18\times 10^{16}$, $5.447\times 10^{15}$, and $4.088\times 10^{15}$) gives the misleading impression that eliminating the $S$-wave background via $|m_\ell|=2$ angular projection (Measurement~III) is always the most sample-efficient protocol. Evaluating all three binary readouts head-to-head at a single common budget of $N = 3.45\times 10^{15}$ independent accepted terminal $1S$ atoms (ideal preparation, axis alignment, equal priors, each restricted to its declared binary POVM) reverses that ordering (Table~\ref{tab:meas_moderate}). Specifically, for Measurement~II ($E_+ = (I+O)/2$ with $O = \ket{s}\bra{d_0} + \ket{d_0}\bra{s}$), because both the $F=0$ singlet and the isotropic $F=1$ mixture $\frac{1}{3}\rho_A + \frac{2}{3}\rho_B$ are rotationally invariant, they satisfy $\Tr(\rho_{F=0} O) = \Tr(\rho_{\mathrm{iso}} O) = 0$ identically; hence $\langle O\rangle_A = -2\langle O\rangle_B$ for \emph{every} terminal mixture $(w_1, \chi)$, giving the exact single-copy probabilities
\begin{align}
  p_A &= \frac{1}{2} - \frac{2}{3}\delta, \qquad p_B = \frac{1}{2} + \frac{1}{3}\delta, \nonumber\\
  \delta &\ge 2.90837\times 10^{-8}\cdot 0.99989953 = 2.908078\times 10^{-8} > \delta_L = 2.90807\times 10^{-8} > \delta_0 = 2.90\times 10^{-8}.
  \label{eq:measII_probs}
\end{align}
Using the conservative gap $\delta_0 = 2.90\times 10^{-8}$ and the exact midpoint count threshold $K \ge N/2 - 16{,}675{,}000 = 1{,}724{,}999{,}983{,}325{,}000$ at $N = 3.45\times 10^{15}$ (note that rounding this threshold to $1.725\times 10^{15}$ shifts it by $16.675\times 10^6$ counts and degrades accuracy to $93.02\%$), elementary 60-digit Robbins factorial block-binomial tail bounds (16,000--20,000 blocks, cross-checked by Shevtsova's sharp Berry--Esseen bound with error margin $8.1\times 10^{-9}$) certify $C_N^{\mathrm{II}} \ge 95.57\%$ ($95.572\%$ by Robbins; $95.575\%$ by Berry--Esseen). For the tighter $95\%$ certified sufficient count $N_{95\%}^{\mathrm{II}} = 3.205\times 10^{15}$, the two gap lower bounds must be kept distinct: the looser $\delta_0 = 2.90\times 10^{-8}$ yields only $94.968\%$ at $3.205\times 10^{15}$ (requiring $N \ge 3.218\times 10^{15}$), whereas using the tighter certified lower bound $\delta_L = 2.90807\times 10^{-8}$ with threshold $K \ge N/2 - 15{,}533{,}941 = 1{,}602{,}499{,}984{,}466{,}059$ directly certifies $C_N^{\mathrm{II}} \ge 95.011\%$ at $N = 3.205\times 10^{15}$ ($2.961\times 10^{15}$ at central one-loop $1S$ parameters). By contrast, at $N = 3.45\times 10^{15}$, Measurement~III ($|m_\ell|=2$ zero-background projection) suffers an irreducible all-zero error $\frac{1}{2}(1-p_B)^N > 5\%$ \emph{even if the full per-shot click string is retained}: evaluating $1 - \frac{1}{2}(1-p_B)^N$ at the certified upper ceilings yields $C_N^{\mathrm{III}} \le 94.77\%$ (using the certified $1S$ ceiling $\eta_{L,1S}^{\max} = 1.090333\times 10^{-15}$, exact $94.7667\%$) and $C_N^{\mathrm{III}} \le 94.80\%$ (upward rounding of $94.7909\%$ under the strict upward outer spectral-plus-higher-order ceiling $1.092570\times 10^{-15}$; $93.89\%$ at central one-loop $1S$ parameters). Meanwhile, Measurement~I (three-radial-bin plus polar-cap position readout, where $1S$ selects the polar cap of solid-angle weight $p_0 = 1 - 1/\sqrt{3}$ with certified $|\Delta p| \le 2.17622\times 10^{-8}$) is bounded above by $C_N^{\mathrm{I}} \le 90.22\%$ (16,000--20,000-block Robbins; tightened certified $N_{95\%}^{\mathrm{I}} = 6.72\times 10^{15}$).

\begin{table}[!htbp]
\centering
\caption{Moderate-accuracy readout comparison at $N = 3.45\times 10^{15}$ accepted terminal $1S_{1/2}$ atoms and certified $95\%$ sufficient budgets within the $H_{\mathrm{ref}}$ $2E1$ model (ideal energy filtering, axis alignment, equal priors, zero extrinsic dark counts). Coherent $S\leftrightarrow D_{m_\ell=0}$ interference (II) beats zero-background $|m_\ell|=2$ projection (III) and position binning (I) at $3.45\times 10^{15}$, while single-copy binary Measurement~IV lowers the certified $95\%$ budget to $1.60\times 10^{15}$ (benchmark $t = 2.10\times 10^{-8}$) and $1.55\times 10^{15}$ (unsegmented robust preset $t = 2.22\times 10^{-8}$).}
\label{tab:meas_moderate}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{4.8cm}>{\centering\arraybackslash}p{4.3cm}>{\centering\arraybackslash}p{3.1cm}>{\centering\arraybackslash}p{3.1cm}@{}}
\toprule
Spatial Binary Readout (Terminal $1S$) & Accuracy at $N=3.45\times 10^{15}$ & Certified $N_{95\%}$ & Central / Orig.\ $N_{95\%}$ \\
\midrule
I. 3-radial-bin $+$ polar-cap position & $\le 90.22\%$ (Robbins) & $6.72\times 10^{15}$ & $6.10\times 10^{15}$ / $1.18\times 10^{16}$ \\
II. $S \leftrightarrow D_{m_\ell=0}$ coherent interference & $\mathbf{\ge 95.57\%}$ ($K \ge N/2 - 16{,}675{,}000$)$^{\S}$ & $3.205\times 10^{15}$ ($\delta_L$)$^{\S}$ & $2.961\times 10^{15}$ / $5.447\times 10^{15}$ \\
III. $|m_\ell|=2$ zero-background proj. & $\le 94.77\%$ ($1S$ encl.) / $\le 94.80\%$ (outer)$^{\dagger}$ & $4.088\times 10^{15}$ ($k=1$) & $3.780$ ($3.783$)$\times 10^{15}$$^{\ddagger}$ / --- \\
IV. $|u\rangle\langle u| + P_{|m_\ell|=2}$ ($t=2.10\times 10^{-8}$)$^{\ast}$ & $\mathbf{\ge 99.26\%}$ ($K\ge 1$; $\ge 99.27\%$ local) & $\mathbf{1.60\times 10^{15}}$ ($\ge 95.29\%$) & $\mathbf{1.469\times 10^{15}}$ ($1.512$ at $t^\star$) / --- \\
IV. Unsegmented preset ($t=2.22\times 10^{-8}$)$^{\ast}$ & --- & $\mathbf{1.55\times 10^{15}}$ ($\ge 95.0061\%$) & --- (zero $\eta_L$ seg.) \\
\bottomrule
\end{tabular}
\par\vspace{3pt}\scriptsize{$^{\dagger}$Optimal Bayes ceiling $1 - \frac{1}{2}(1-p_B)^N$ even retaining full per-shot click strings ($94.7667\%$ certified $1S$ enclosure, $94.7909\% \to 94.80\%$ outer spectral+higher-order envelope, $93.89\%$ at 1-loop central $1S$). $^{\ddagger}$Central one-loop $2E1$ preparation ($3.78032\times 10^{15}$) vs.\ conservative one-loop stability check $\chi_{\mathrm{lower}}^{\mathrm{1loop,chk}} = 0.99989934$ ($3.782984\times 10^{15}$; strict $H_{\mathrm{ref}}$ bound $\chi_{\mathrm{lower}}^{(0)} = 0.99989953$ gives $3.782979\times 10^{15}$). $^{\S}$At $3.45\times 10^{15}$, $\delta_0 = 2.90\times 10^{-8}$; at $3.205\times 10^{15}$, tighter $\delta_L = 2.90807\times 10^{-8}$ with $K \ge N/2 - 15{,}533{,}941$ certifies $C_N \ge 95.011\%$ ($\delta_0$ gives $94.968\%$ and requires $3.218\times 10^{15}$). $^{\ast}$Theoretical model-internal single-copy binary construction (Eq.~\eqref{eq:measIV_probs}): at $t=2.10\times 10^{-8}$, coarse $2E1$ bounds certify $p_A \le 2.690\times 10^{-18}$, $p_B \ge 1.506\times 10^{-15}$ ($\ge 95.30\%$ local $2E1$); sum-of-losses $t \in [2.07, 2.13]\times 10^{-8}$ certifies $\ge 95.073\%$ ($\ge 95.018\%$ jointly with $|\phi| \le 0.04\,\mathrm{rad}$). At $t=2.22\times 10^{-8}$, 200-segment enclosure over $t \in [2.19, 2.25]\times 10^{-8}$ and $|\phi|\le 0.04\,\mathrm{rad}$ certifies $\ge 95.0061\%$ coarse ($\ge 95.0045\%$ sum-of-losses; $\ge 95.0144\%$ local) at uniform $N = 1.55\times 10^{15}$.}
\end{table}

The physical mechanism behind this two-regime advantage reversal connects directly to two established phenomena in optical and qubit state discrimination, sharply modified by hydrogen's multi-subspace geometry. First, in optical binary coherent-state discrimination, homodyne detection outperforms exact-nulling Kennedy click detection~\cite{kennedy1973} at low signal-to-noise ratio before being overtaken at high accuracy (crossing at $|\alpha|^2 = 0.384$, $89.24\%$ accuracy)~\cite{takeoka2008,wittmann2008}. In hydrogen, Measurement~II uses the giant $O(1)$ $S_{1/2}$ core as an \emph{internal phase-coherent homodyne local oscillator}, converting the $O(\sqrt{\eta_L})$ $m_\ell=0$ $D$-wave amplitude linearly into a Gaussian count displacement around $p = \frac{1}{2}$ with signal-to-noise ratio $\sqrt{N}\,\delta = \sqrt{0.9\,N\eta_L}$. Reaching $95\%$ accuracy therefore requires only $N_{95\%}^{\mathrm{II}} = z_{0.95}^2/(0.9\,\eta_L) = 3.006/\eta_L$, saving $21.7\%$ in copies compared with Measurement~III's rare-click Poisson all-zero tail $\frac{1}{2}e^{-0.6\,N\eta_L}$, which requires $\ln(10)/(0.6\,\eta_L) = 3.838/\eta_L$. Second, because Measurements~II and~III probe two \emph{mutually orthogonal} atomic subspaces ($S\oplus D_0$ vs.\ $|m_\ell|=2$), their ideal asymptotic Chernoff exponents stand only in a $4/3$ ratio ($\xi_{\mathrm{III}}^{(0)} = 0.60\,\eta_L > 0.45\,\eta_L = \xi_{\mathrm{II}}$, versus $2:1$ in single-mode binary phase-shift keying (BPSK)). This narrower exponent gap simultaneously pushes the ideal Gaussian--Poisson crossover upward to $x^\star = N\eta_L = 9.1939$ ($C^\star = 99.80\%$; also attained under central one-loop $2E1$ preparation, where $1 - w_1 = 1.972\times 10^{-11}$ and $1 - \chi_{\mathrm{central}}^{\mathrm{1loop}} = 8.019\times 10^{-11}$ yield $\epsilon = 4.032\times 10^{-11}$ and $\xi_{\mathrm{III}} = 0.4953\,\eta_L > 0.45\,\eta_L$) and amplifies the logarithmic fragility of biased click detection to nonzero false clicks $\epsilon = p_A/p_B > 0$ already noted for small-angle noisy qubits in Ref.~\cite{higgins2011}: exact symbolic maximization of the Poisson Chernoff exponent yields
\begin{equation}
  \xi_{\mathrm{III}}(\epsilon) = p_B\left[1 - \frac{1 - \epsilon}{\ln(1/\epsilon)}\left(1 + \ln\frac{\ln(1/\epsilon)}{1 - \epsilon}\right)\right],
  \label{eq:false_click_chernoff}
\end{equation}
which drops to $\xi_{\mathrm{II}} = 0.45\,\eta_L$ at the remarkably stringent critical false-click ratio $\epsilon^\star = 3.848\times 10^{-7}$---four orders of magnitude tighter than the $\epsilon \approx 4.84\times 10^{-3}$ small-angle qubit threshold of Ref.~\cite{higgins2011}. From Eq.~\eqref{eq:tilt_probs} at $\theta = 0$, the exact false-click ratio is $\epsilon = p_A/p_B = 2(w_1 - \chi)/(2w_1 + \chi)$, equivalently $1 - \chi/w_1 = 3\epsilon/(2 + \epsilon)$ (reducing to $1 - \chi$ only when $w_1 = 1$), so $\epsilon^\star$ corresponds to $1 - \chi^\star/w_1 = 5.772\times 10^{-7}$.

Whether the certified $H_{\mathrm{ref}}$ $2E1$ preparation model itself lies below or above $\epsilon^\star$ cannot be decided from the coarse global uniform $2E1$ bound alone ($w_1 - \chi \le 7.8571\times 10^{-5}$, over $130\times$ above $\epsilon^\star$; merely substituting the exact Beta integral $\int_0^{\Delta E} k^3(\Delta E - k)^3\,dk = (\Delta E)^7/140$ halves that bound to $4.006\times 10^{-5}$). Instead, locally re-integrating the 29 already-certified $2E1$ node intervals across $1,792$ subcells in exact outward-rational arithmetic (with zero new PDE solves and zero new model assumptions; derivation and Lagrange remainder details in Appendix~\ref{app:qht_cert}, independently verified by the companion script of Appendix~\ref{app:repro}) tightens the certified depolarization bound by $760\times$:
\begin{equation}
  1 - w_1 \le 1.744\times 10^{-8}, \qquad
  w_1 - \chi \le 1.030\times 10^{-7}, \qquad
  \epsilon \le 6.867\times 10^{-8} < \epsilon^\star = 3.848\times 10^{-7}
  \label{eq:r127_local_tight}
\end{equation}
under conservative angular constants $a_{K,U}$ (tightening further to $w_1-\chi \le 9.345\times 10^{-8}$, $\epsilon \le 6.230\times 10^{-8}$ using $\int_{-1}^1 a_K(c)\,dc/2 = 1$, and remaining $\epsilon \le 1.053\times 10^{-7}$ even with unsigned Lagrange sums). Thus intrinsic $2E1$ depolarization in the $H_{\mathrm{ref}}$ model sits more than $5.6\times$ below $\epsilon^\star$. (For backward traceability to the frozen archives, the finite-binomial robustness ledger in Appendix~\ref{app:tables} retains the coarse global bound $\chi_{\mathrm{lower}}^{(0)} = 0.99989953$, while Section~\ref{sec:prep}'s label-family comparison below uses the one-loop numerical stability check $\chi_{\mathrm{lower}}^{\mathrm{1loop,chk}} = 0.99989934$.)

This certified intrinsic bound directly proves the \emph{high-accuracy reversal} at $N = 1.45\times 10^{16}$ across the four-segment parameter window $13.6 \le N\eta_{L,1S} \le 16.0$ (equivalently $\eta_{L,1S} \in [9.3793\times 10^{-16},\, 1.1034\times 10^{-15}]$, strictly enclosing the full certified $1S$ interval~\eqref{eq:r119_interval} and extending past the outer spectral-plus-higher-order upper ceiling $1.092570\times 10^{-15}$ where $N\eta_{L,1S} \le 15.843$, under Eq.~\eqref{eq:r127_local_tight}; the region $\eta_{L,1S} < 9.3793\times 10^{-16}$ lies outside this strict four-segment certificate, with both signals vanishing only as $\eta_{L,1S}\to 0$; Table~\ref{tab:meas_reversal}):
\begin{itemize}
  \item \emph{Measurement~II optimal Bayes upper bound:} Because $|\Delta p_{\mathrm{int}}| = \frac{3}{\sqrt{10}}a_s a_d \le \sqrt{0.9\,\eta_L}$ ($|a_s| \le 1$, $|a_d| \le \sqrt{\eta_L}$, $|\chi| \le 1$), and because passing each binary outcome unchanged with probability $r = \delta_1/\delta_2 \in [0,1]$ while replacing it with an independent fair coin flip with probability $1-r$ maps $(p_A(\delta_2), p_B(\delta_2))$ identically to $(p_A(\delta_1), p_B(\delta_1))$, the classical DPI proves that $C_{\mathrm{opt}}^{\mathrm{II}}(N, \delta)$ is monotonically nondecreasing in $\delta$. Evaluating 60-digit Robbins \emph{lower} bounds on both binomial error tails at $\delta_{\max} = \sqrt{0.9\,\eta_{\mathrm{hi}}}$ and the exact Bayes threshold $K^\star$ therefore strictly upper-bounds Measurement~II's optimal accuracy on every sub-interval.
  \item \emph{Measurement~III certified lower bound:} Evaluating the simple 1-bit $K \ge 1$ rule with simultaneous worst-case $p_A^{\max}(\eta_{\mathrm{hi}}) = \frac{2}{5}\eta_{\mathrm{hi}}(w_1-\chi)_{\max}$ and $p_B^{\min}(\eta_{\mathrm{lo}}) = \frac{3}{5}\eta_{\mathrm{lo}}\bigl(1 - (1-w_1)_{\max} - \frac{1}{3}(w_1-\chi)_{\max}\bigr)$ under Eq.~\eqref{eq:r127_local_tight} strictly lower-bounds Measurement~III's accuracy.
\end{itemize}
As Table~\ref{tab:meas_reversal} shows, Measurement~III strictly beats Measurement~II across \emph{all four} segments covering $[13.6, 16.0]$ (even under the looser unsigned $1.60\times 10^{-7}$ bound), establishing a model-certified two-regime reversal among Measurements~I--III (without claiming uniqueness of the crossover point). Consistent with the finite-sample versus asymptotic caveat noted for small-angle mixed qubits in Ref.~\cite{higgins2011}, $\epsilon^\star = 3.848\times 10^{-7}$ in Eq.~\eqref{eq:false_click_chernoff} is strictly the \emph{fixed-signal-rate asymptotic Chernoff crossover}, not a universal finite-$N$ reversal boundary: adding an independent dark-count probability $p_{\mathrm{dark}} = 3\times 10^{-22}$ per shot to Measurement~III already pushes the false-click ratio above $\epsilon' \ge 4.531\times 10^{-7} > \epsilon^\star$ even at $N\eta_L = 16.0$, yet at $N = 1.45\times 10^{16}$ lowers its $K \ge 1$ accuracy by at most $50\bigl[1 - (1-p_{\mathrm{dark}})^N\bigr] = 0.0002175$ percentage points---ten times smaller than Table~\ref{tab:meas_reversal}'s minimum margin ($0.00247\,\mathrm{pp}$)---so Measurement~III still wins all four segments.

\begin{table}[!htbp]
\centering
\caption{High-accuracy readout reversal at $N = 1.45\times 10^{16}$ accepted terminal $1S_{1/2}$ copies ($H_{\mathrm{ref}}$ $2E1$ model, local 1,792-subcell $2E1$ node re-integration). Measurement~III ($|m_\ell|=2$ projection, $K\ge 1$) strictly overtakes Measurement~II's optimal Bayes ceiling across the four-segment window $13.6 \le N\eta_L \le 16.0$ ($\eta_L \in [9.3793\times 10^{-16}, 1.1034\times 10^{-15}]$, enclosing all of Eq.~\eqref{eq:r119_interval} and reaching past the outer spectral+higher-order upper ceiling $15.843$, under Eq.~\eqref{eq:r127_local_tight}).}
\label{tab:meas_reversal}
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lcccc@{}}
\toprule
$N\eta_L$ Segment & Meas.~II Opt.\ UB$^{\parallel}$ & Meas.~III LB (Signed)$^{\P}$ & Meas.~III LB (Unsigned) & Margin (III $-$ II) \\
\midrule
$[13.6,\, 14.2]$ & $\le 99.9826\%$ ($99.98255\%$) & $\mathbf{\ge 99.9856\%}$ ($99.98567\%$) & $\ge 99.9856\%$ ($99.98566\%$) & $+0.00312\,\mathrm{pp}$ \\
$[14.2,\, 14.8]$ & $\le 99.9870\%$ ($99.98693\%$) & $\mathbf{\ge 99.9899\%}$ ($99.98999\%$) & $\ge 99.9899\%$ ($99.98998\%$) & $+0.00306\,\mathrm{pp}$ \\
$[14.8,\, 15.4]$ & $\le 99.9902\%$ ($99.99020\%$) & $\mathbf{\ge 99.9930\%}$ ($99.99301\%$) & $\ge 99.9929\%$ ($99.99299\%$) & $+0.00281\,\mathrm{pp}$ \\
$[15.4,\, 16.0]$ & $\le 99.9927\%$ ($99.99264\%$) & $\mathbf{\ge 99.9951\%}$ ($99.99511\%$) & $\ge 99.9950\%$ ($99.99509\%$) & $+0.00247\,\mathrm{pp}$ \\
\bottomrule
\end{tabular}
\par\vspace{3pt}\scriptsize{$^{\parallel}$Certified via DPI monotonicity in $\delta \le \sqrt{0.9\,\eta_{\mathrm{hi}}}$ and 60-digit Robbins lower tail bounds at the exact Bayes threshold $K^\star$, rounded strictly upward. $^{\P}$Certified via $K\ge 1$ using simultaneous worst-case $p_A^{\max}(\eta_{\mathrm{hi}})$ and $p_B^{\min}(\eta_{\mathrm{lo}})$ under the exact outward-rational 1,792-subcell local $2E1$ bounds ($1-w_1 \le 1.75\times 10^{-8}$, $w_1-\chi \le 1.031\times 10^{-7}$ signed $a_{K,U}$; $w_1-\chi \le 1.60\times 10^{-7}$ unsigned), rounded strictly downward.}
\end{table}

\paragraph{Multiplexed optimized-displacement readout (Measurement~IV) and direct dominance over Measurements~I--III.}
Measurements~II and~III each discard a distinct orthogonal spatial subspace: Measurement~II ignores the $|m_\ell|=2$ sector, whereas Measurement~III discards the $S\leftrightarrow D_{m_\ell=0}$ quadrupole coherence. Because the spatial unit modes $\{\ket{s}, \ket{d_0}, \ket{d_{m=+2}}, \ket{d_{m=-2}}\}$ are mutually orthonormal in $L^2(\mathbb{R}^3)$ and strictly orthogonal to the $\ell=1$ lower Dirac spinors, we multiplex both channels into a single pure-spatial binary click projector
\begin{equation}
  E_{\mathrm{IV}} = \ket{u}\bra{u} + P_{\ell=2,|m_\ell|=2}, \qquad
  \ket{u} = \frac{\ket{d_0} + t e^{i\phi}\ket{s}}{\sqrt{1 + t^2}} \qquad (t > 0,\;\phi = 0\text{ nominal}),
  \label{eq:measIV_def}
\end{equation}
with $\ket{u}\bra{u}\,P_{\ell=2,|m_\ell|=2} = 0$ so $0 \le E_{\mathrm{IV}} \le I$. In the Cartesian triplet spinor basis $\bm{\Psi}_k(\bm{r}) = P_S(r)\bm{e}_k + \sqrt{2}\,P_D(r)\,T(\bm{n})\bm{e}_k$ ($T(\bm{n}) = \frac{1}{2}(I - 3\bm{n}\bm{n}^T)$, $\bm{e}_z \leftrightarrow A$, $\frac{1}{2}(\bm{e}_x\bm{e}_x^T + \bm{e}_y\bm{e}_y^T) \leftrightarrow B$), exact angular integration yields $\sqrt{2}\bra{\phi_{d_0}}T(\bm{n})\rangle = \mathrm{diag}\bigl(\frac{1}{\sqrt{10}}, \frac{1}{\sqrt{10}}, -\frac{2}{\sqrt{10}}\bigr)$. Consequently, for real radial overlaps $(a_s, a_d)$ of the true $1S_{1/2}(F=1)$ eigenstate onto $(\ket{s}, \ket{d_0})$, the exact static click probabilities on $1S_{1/2}(F=1)$ labels $A, B$ (at $\phi=0$) and on the $1S_{1/2}(F=0)$ singlet are
\begin{equation}
  p_A^{(0)} = \frac{\bigl(t\,a_s - \sqrt{2/5}\,a_d\bigr)^2}{1 + t^2}, \qquad
  p_B^{(0)} = \frac{\bigl(t\,a_s + a_d/\sqrt{10}\bigr)^2}{1 + t^2} + \frac{3}{5}\eta_L, \qquad
  p_{F=0} \le \frac{t^2}{1 + t^2}.
  \label{eq:measIV_probs}
\end{equation}
Exact static nulling of label $A$ ($p_A^{(0)} = 0$) occurs at $t^\star = \sqrt{2/5}\,(a_d/a_s)$ ($2.015\times 10^{-8}$ at one-loop central $1S$), which across the certified $1S$ radial intervals ($a_s \in [0.99998668, 1]$, $a_d \in [3.06574, 3.30202]\times 10^{-8}$, $\eta_L \in [9.39876, 10.90333]\times 10^{-16}$) spans $t^\star \in [1.93894, 2.08841]\times 10^{-8}$, constructively boosting label $B$ to $p_B^{(0)} = 0.6\,\eta_L + \frac{0.9\,a_d^2}{1 + (t^\star)^2}$ ($\frac{3}{2}\eta_L + O(\eta_L^2)$ under exact radial matching, $2.5\times$ Measurement~III; central one-loop $1S$ budget $N_{95\%}^{\mathrm{IV,cent}}(t^\star) = 1.512\times 10^{15}$). Shifting the benchmark setting slightly above exact nulling to fixed $t = 2.10\times 10^{-8}$ (central one-loop $1S$ budget $1.469\times 10^{15}$) achieves strong partial destructive cancellation; incorporating terminal $2E1$ mixing via $p_A \le (1-w_1)p_{F=0} + p_A^{(0)} + \frac{2}{3}(w_1-\chi)p_B^{(0)}$ and $p_B \ge \bigl(1 - (1-w_1) - \frac{1}{3}(w_1-\chi)\bigr)p_B^{(0)}$ certifies
\begin{equation}
  p_A \le 2.690\times 10^{-18} \;\; (2.595\times 10^{-18}\text{ local } 2E1), \qquad
  p_B \ge 1.5060\times 10^{-15},
  \label{eq:measIV_cert}
\end{equation}
which yields $C_N^{\mathrm{IV}} \ge 95.29\%$ at $N = 1.60\times 10^{15}$ ($K \ge 1$; $\ge 95.30\%$ local $2E1$; sum-of-losses robustness $\ge 95.073\%$ across $t \in [2.07, 2.13]\times 10^{-8}$ and $\ge 95.018\%$ jointly with $|\phi|\le 0.04\,\mathrm{rad}$, Appendix~\ref{app:qht_cert}), $\ge 99.26\%$ at $N = 3.45\times 10^{15}$ ($K\ge 1$), and $\ge 99.99996\%$ at $N = 1.45\times 10^{16}$ ($K\ge 4$). Because Measurement~I on $1S$ ($p_0 = 1 - 1/\sqrt{3}$, $\delta_{\mathrm{I}} \le 2.17622\times 10^{-8}$) is an exact classical randomized post-processing of Measurement~II ($\delta_{\mathrm{II}} \ge 2.90807\times 10^{-8}$, via the $2\times 2$ channel $\alpha = p_0 - r/2, \beta = p_0 + r/2 \in [0.0484, 0.7969]$ with $r = \delta_{\mathrm{I}}/\delta_{\mathrm{II}}$), the classical DPI implies $C_N^{\mathrm{I,opt}} \le C_N^{\mathrm{II,opt}}$ for all $N\ge 1$. Table~\ref{tab:meas_limits}(a) therefore proves that Measurement~IV strictly outperforms Measurements~I--III at every benchmark copy budget. In addition, 60-digit Robbins bounds keep Measurement~II strictly below $95\%$ even at $N = 2.75\times 10^{15}$ ($\le 94.9811\%$ on Eq.~\eqref{eq:r119_interval}; $\le 94.9985\%$ outer), so Measurement~IV cuts Measurement~II's certified $95\%$ budget by $50.1\%$ ($3.205 \to 1.60\times 10^{15}$) and saves at least \textbf{$41.8\%$} relative to Measurement~II's true minimum $95\%$ copy count ($> 2.75\times 10^{15}$).

Physically, the gain of choosing $t > t^\star$ in Measurement~IV is the atomic spatial-mode counterpart of the \emph{optimized-displacement Kennedy receiver} established in quantum optics by Takeoka and Sasaki~\cite{takeoka2008} and demonstrated by Wittmann \emph{et al.}~\cite{wittmann2008} (and extended to noisy threshold detection in Refs.~\cite{yuan2020lcomm,yuan2021tcomm}), where displacing slightly past exact nulling~\cite{kennedy1973} accepts a small controlled false-click rate in exchange for a larger constructive click rate. Setting $x = N\eta_L$, $t = \kappa\sqrt{\eta_L}$, $\tilde{\alpha} = \frac{3}{2\sqrt{10}}\sqrt{x}$, and $\tilde{\gamma} = (\kappa - \frac{1}{2\sqrt{10}})\sqrt{x}$ in the ideal Poisson limit of Eq.~\eqref{eq:measIV_probs} makes the optimality condition $\partial_\kappa C_{\mathrm{IV}} = 0$ algebraically isomorphic to the Takeoka--Sasaki condition~\cite{takeoka2008} biased by the orthogonal $|m_\ell|=2$ channel: $\tilde{\alpha} = \tilde{\gamma}\tanh(2\tilde{\alpha}\tilde{\gamma} + 0.3\,x)$, solved at $95\%$ by $x_{\mathrm{IV}} = 1.4451$ ($\kappa^\star = 0.7249$). Decomposing the ideal $95\%$ copy count exposes what is genuinely specific to hydrogen's multi-subspace structure: applying pure optimized displacement~\cite{takeoka2008} inside the $S\oplus D_0$ block alone requires $\eta_L N_{95} = 2.3254$ (and even arbitrary collective measurements on $S\oplus D_0$ alone require $1.8453$); \emph{multiplexing the orthogonal $|m_\ell|=2$ sector provides the dominant $-33.99\%$ reduction} down to $1.5351$ at exact $A$-nulling (already surpassing single-block collective Helstrom by $16.8\%$), while over-displacement past $t^\star$ trims a further $-5.86\%$ down to $1.4451$, giving a combined $-37.86\%$ reduction ($21.7\%$ below single-block collective Helstrom). In the certified finite-sample mixed-state model, exact static $A$-nulling ($t^\star$) obeys $0 \le p_A^{\mathrm{term}} \le p_B^{\mathrm{term}} < 1.5\,\eta_L$ for all $w_1 \in [0,1]$, $\chi \in [0,w_1]$; classical garbling from $(0, 1.5\,\eta_L)$ proves that for \emph{every} decision rule at any $\eta_L N \le 1.45$,
\begin{equation}
  C_N^{\mathrm{opt}}(t^\star) \le 1 - \frac{1}{2}(1 - 1.5\,\eta_L)^N \le 94.3196\% < 94.32\%
  \qquad (\eta_L N \le 1.45),
  \label{eq:exact_null_subopt}
\end{equation}
with finite-sample $95\%$ floor $N\eta_L \ge \frac{\eta_L\ln 10}{-\ln(1 - 1.5\,\eta_L)} > 1.53505$. By contrast, partitioning Eq.~\eqref{eq:r119_interval} into $200$ segments with calibrated $t_j = 0.725\sqrt{\eta_{L,\mathrm{mid},j}}$ and strict $N = \lfloor x/\eta_L \rfloor$ (using $a_d \ge \sqrt{\eta_L - d^2}$, $d = 1.18118\times 10^{-9}$) certifies $C_N^{\mathrm{IV}} \ge 95.0156\%$ (local $2E1$) / $\ge 95.0080\%$ (coarse $2E1$) at $\eta_L N \le 1.45$, and $\ge 95.0087\%$ (local) / $\ge 95.0010\%$ (coarse) at $\eta_L N \le 1.457$ with simultaneous $|\phi|\le 0.04\,\mathrm{rad}$. Combined with $\eta_L N_{95}^{\mathrm{opt}} > 1.2947$ proved below, this establishes
\begin{align}
  \eta_L N_{95}^{\mathrm{IV}} &\le 1.45 \quad (\phi = 0) & &\implies & \frac{N_{95}^{\mathrm{IV}}}{N_{95}^{\mathrm{opt}}} &< \frac{1.45}{1.2947} = 1.11995 < 1.120, \nonumber\\
  \eta_L N_{95}^{\mathrm{IV}} &\le 1.457 \quad (|\phi| \le 0.04\,\mathrm{rad}) & &\implies & \frac{N_{95}^{\mathrm{IV}}}{N_{95}^{\mathrm{opt}}} &< \frac{1.457}{1.2947} = 1.12536 < 1.126,
  \label{eq:measIV_nearopt}
\end{align}
putting static single-copy Measurement~IV within $12.0\%$ ($12.6\%$ with $|\phi|\le 0.04\,\mathrm{rad}$) of arbitrary collective pure-spatial POVMs (specific to this segmented calibration, without claiming $0.725$ is globally optimal). Addressing the finite-sample composite-hypothesis setting~\cite{simpson2026} where $\eta_L$ is unknown across the entire $16\%$-wide certified $1S$ box~\eqref{eq:r119_interval} without segmentation, shifting the uniform preset upward to $t = 2.22\times 10^{-8}$ certifies $C_N^{\mathrm{IV}} \ge 95.0061\%$ ($\ge 95.0045\%$ sum-of-losses; $\ge 95.0144\%$ local $2E1$; $\ge 95.0722\%$ nominal) at uniform $N = 1.55\times 10^{15}$ ($-51.6\%$ vs.\ Measurement~II's certified budget; $\ge 43.6\%$ vs.\ its true minimum) across simultaneous $t \in [2.19, 2.25]\times 10^{-8}$ and $|\phi|\le 0.04\,\mathrm{rad}$. As proved in Appendix~\ref{app:qht_cert}, this re-optimization is strictly necessary at $N = 1.55\times 10^{15}$: across $\eta_L \le 9.43\times 10^{-16}$, the original benchmark $t = 2.10\times 10^{-8}$ fails $95\%$ for \emph{every} relative phase $\phi\in[0, 2\pi)$ and every decision rule ($C_N^{\mathrm{opt}} \le 94.9857\%$ on the ordered branch and $\le 88.3653\% < 88.4\%$ on the reversed branch, Table~\ref{tab:meas_limits}(a)). Measurement~IV remains a theoretical model-internal construction requiring axial alignment, phase-matched coherent superposition, and calibrated $\sim 10^{-8}$ $S$-wave admixture; global POVM optimality and laboratory realizability remain open.

\paragraph{Exact three-block pure-spatial optimal sample complexity ($1.2947 < \eta_L N_{95}^{\mathrm{opt}} \le 1.303$, $<0.65\%$) and escape from mixed-state local-operations-and-classical-communication (LOCC) penalties.}
To pinpoint the fundamental quantum limit of \emph{arbitrary} collective pure-spatial POVMs (measuring $N$ accepted terminal $1S$ atoms jointly on their relative electronic coordinates while tracing out spins, photons, and center of mass), we exploit the full three-block orthogonal structure of $\sigma_A^{1S}, \sigma_B^{1S}$. On the even-parity upper component ($L^2(S^2)$ basis $\{Y_{00}, Y_{20}, Y_{2,\pm 1}, Y_{2,\pm 2}\}$), $\sigma_A^{1S}$ and $\sigma_B^{1S}$ are strictly block-diagonal across three mutually orthogonal sectors: (i) the $\ell=2, |m_\ell|=1$ sector ($P_{\ell=2,|m_\ell|=1}$, orthogonal to the odd-parity $\ell=1$ lower spinor) carries probabilities $p_{1A} = 0.6\,\eta_L$ and $p_{1B} = 0.3\,\eta_L$ on the \emph{identical} normalized state $\rho_1 = \frac{1}{2}(\ket{d_{+1}}\bra{d_{+1}} + \ket{d_{-1}}\bra{d_{-1}})$; (ii) the $\ell=2, |m_\ell|=2$ sector ($P_{\ell=2,|m_\ell|=2}$) vanishes identically on $\sigma_A^{1S}$ ($p_{2A} = 0$) while carrying $p_{2B} = 0.6\,\eta_L$ on $\sigma_B^{1S}$; and (iii) the remaining orthogonal sector $\mathcal{H}_{\mathrm{rest}}$ (upper $m_\ell = 0$ plus odd-parity $\ell=1$ lower component) carries weights $r_A = 1 - 0.6\,\eta_L$ and $r_B = 1 - 0.9\,\eta_L$. On the upper $m_\ell = 0$ block, two rank-1 $2\times 2$ blocks give exact root fidelity $F_{m=0} = p_S^2 - \frac{1}{5}\eta_L$; on the odd-parity $\ell=1$ lower component (zero $\ell=3$ weight; arbitrary radial functions $(Q_S, Q_D)$ with norms $(q_S, q_D = \sqrt{\eta_Q})$ and normalized radial overlap $c \in [-1, 1]$), $\sigma_A^{1S,\mathrm{lo}}$ and $\sigma_B^{1S,\mathrm{lo}}$ split into three orthogonal Cartesian $2\times 2$ radial blocks $(M_a, N_a)_{a\in\{x,y,z\}}$ with $\det M_a = 0$, obeying the exact nonperturbative sum-of-squares identities $9\Tr(M_z N_z) = \bigl(q_S^2 - \frac{c}{\sqrt{2}}q_S q_D - q_D^2\bigr)^2$ and $9\Tr(M_{x,y} N_{x,y}) = \bigl(q_S^2 + \frac{c}{2\sqrt{2}}q_S q_D - \frac{1}{4}q_D^2\bigr)^2 + \frac{9}{16}q_D^2(\sqrt{2}c q_S + q_D)^2$; summing the three axes cancels $c\,q_S q_D$ identically and proves $F_{\mathrm{lo}} = 2\sqrt{\Tr(M_x N_x)} + \sqrt{\Tr(M_z N_z)} \ge q_S^2 - \frac{1}{2}\eta_Q$ with zero remainder (eliminating any $O(\sqrt{\eta_Q})$ coherence loophole). Using $p_S^2 + q_S^2 = 1 - \eta_L - \eta_Q$ yields both the global root-fidelity bound $f = F(\sigma_A^{1S}, \sigma_B^{1S}) \ge 1 - (1.2 - \sqrt{0.18})\eta_L - \frac{3}{2}\eta_Q$ and the normalized $\mathcal{H}_{\mathrm{rest}}$ root-fidelity bound
\begin{equation}
  F(\tau_A, \tau_B) = \frac{F_{m=0} + F_{\mathrm{lo}}}{\sqrt{r_A r_B}} \ge \frac{1 - 1.2\,\eta_L - \frac{3}{2}\eta_Q}{\sqrt{(1 - 0.6\,\eta_L)(1 - 0.9\,\eta_L)}} = 1 - 0.45\,\eta_L - \frac{3}{2}\eta_Q + O(\eta_L^2).
  \label{eq:tight_fidelity}
\end{equation}
Conditioning first on $|m_\ell|=2$ alone gives the one-sector upper-bound function $U_N^{(1)}(\eta_L, \eta_Q) = \frac{1}{2} + \frac{1-q_2}{4} + \frac{1}{4}\sqrt{(1+q_2)^2 - 4f^{2N}}$ ($q_2 = (1 - 0.6\eta_L)^N$, whose upper-bound partial derivatives satisfy $\partial_{\eta_L} U_N^{(1)} > 0$ for all $\eta_L < 0.3775$ and $\partial_{\eta_Q} U_N^{(1)} > 0$, already ruling out $N \le 1.17\times 10^{15}$). Exploiting $P_{\ell=2,|m_\ell|=1}$ as well decomposes $(\sigma_A^{1S})^{\otimes N}$ and $(\sigma_B^{1S})^{\otimes N}$ into exact orthogonal blocks indexed by the counts $(k_1, k_2)$: all $k_2 \ge 1$ blocks carry weight $0$ on $A$ and $1 - q_2$ on $B$, while each $(k_1 = k, k_2 = 0)$ block carries identical factor $\rho_1^{\otimes k}$ with binomial weights $P_A(k) = \binom{N}{k}(0.6\eta_L)^k r_A^{N-k}$ and $P_B(k) = \binom{N}{k}(0.3\eta_L)^k r_B^{N-k}$. Applying the exact unequal-prior Fuchs--van de Graaf inequality block by block (and completely positive trace-preserving (CPTP) monotonicity under $\Phi(\sigma) = (1-\chi)\sigma_{\mathrm{bg}} + \chi\sigma$ to transfer to accepted terminal $1S$ states with $\chi \in [0, w_1]$, while retaining the unconditioned $8.38\times 10^{14}$ bound for arbitrary rank-2 alignment transfer $t_{\mathrm{align}} \in [-1/2, 1]$) gives the exact three-block collective upper bound
\begin{equation}
  C_N^{\mathrm{opt}} \le U_N^{(3)}(\eta_L, \eta_Q) \coloneqq \frac{1}{2} + \frac{1 - q_2}{4} + \frac{1}{4}\sum_{k=0}^{N}\sqrt{\bigl(P_A(k) + P_B(k)\bigr)^2 - 4 P_A(k) P_B(k)\, F(\tau_A, \tau_B)^{2(N-k)}}.
  \label{eq:cond_fvdg}
\end{equation}
In the ideal upper-component Poisson limit ($x = \eta_L N$, $\eta_Q = 0$, $w_1=\chi=1$), Eq.~\eqref{eq:cond_fvdg} becomes exact and crosses $95\%$ at $x^\star = 1.299900$ (with $|m_\ell|=1$ counts contributing a $2.67\%$ sharpening from $1.3356$ without $|m_\ell|=1$), and the local adaptive strategy below achieves $0\%$ entanglement gap. For the full relativistic mixed terminal-$1S$ states, bounding Eq.~\eqref{eq:cond_fvdg} analytically across the entire continuous parameter box $(\eta_L, \eta_Q) \in [\eta_{L,\min}, \eta_{L,\max}] \times [0, \eta_Q^{\max}]$ at $N = \lfloor 1.2947/\eta_L \rfloor$ (Appendix~\ref{app:qht_cert}) certifies $C_N^{\mathrm{opt}} \le 94.999444\%$ at $\eta_Q \le 1.630642\times 10^{-18}$ ($\le 94.999653\%$ at $\eta_Q \le 1.64\times 10^{-18}$), proving $\eta_L N_{95}^{\mathrm{opt}} > 1.2947$ by copy monotonicity.

Conversely, an explicit \emph{local adaptive} pure-spatial protocol requiring \emph{no multi-atom entangling measurements} matches this arbitrary-collective bound to within $0.65\%$. On each copy, apply the four-outcome orthogonal projective instrument $\{P_{\ell=2,|m_\ell|=1}, P_{\ell=2,|m_\ell|=2}, \Pi_0 = \ket{s}\bra{s} + \ket{d_0}\bra{d_0}, E_{\mathrm{rem}}\}$ (where $\ell=2$ excludes the odd-parity $\ell=1$ lower spinor). Setting $e_0 = 1 - w_1$, $e_1 = w_1 - \chi$, and $\chi = 1 - e_0 - e_1$, the terminal click probabilities are $p_{1A}^{\mathrm{term}} = \frac{3}{5}(1 - e_0 - \frac{1}{3}e_1)\eta_L$, $p_{2A}^{\mathrm{term}} = \frac{2}{5}e_1\eta_L$, $p_{1B}^{\mathrm{term}} = \frac{3}{10}(1 - e_0 + \frac{1}{3}e_1)\eta_L$, and $p_{2B}^{\mathrm{term}} = \frac{3}{5}(1 - e_0 - \frac{1}{3}e_1)\eta_L$, yielding the exact count joint probabilities
\begin{equation}
  P_X^{\mathrm{term}}(k) = \Pr_X(k_1 = k,\, k_2 = 0) = \binom{N}{k}\bigl(p_{1X}^{\mathrm{term}}\bigr)^k \bigl(1 - p_{1X}^{\mathrm{term}} - p_{2X}^{\mathrm{term}}\bigr)^{N-k}
  \qquad (X \in \{A, B\}),
  \label{eq:Pterm_def}
\end{equation}
and the exact unnormalized $2\times 2$ projected matrices $M_X = \Pi_0 \rho_X^{\mathrm{term}} \Pi_0$ in the $\{\ket{s}, \ket{d_0}\}$ basis ($m_0 \coloneqq (1-e_0)a_s^2 + e_0 a_{s0}^2$, $\rho_X^{(0)} = M_X / \Tr(M_X)$):
\begin{equation}
  M_A = \begin{pmatrix} m_0 & -\sqrt{\frac{2}{5}}\,\chi\,a_s a_d \\ -\sqrt{\frac{2}{5}}\,\chi\,a_s a_d & \frac{2}{5}\bigl(1 - e_0 - \frac{1}{2}e_1\bigr)a_d^2 \end{pmatrix}, \qquad
  M_B = \begin{pmatrix} m_0 & \frac{1}{\sqrt{10}}\,\chi\,a_s a_d \\ \frac{1}{\sqrt{10}}\,\chi\,a_s a_d & \frac{1}{10}(1 - e_0 + e_1)a_d^2 \end{pmatrix}.
  \label{eq:MA_MB_def}
\end{equation}
The decision protocol proceeds in three steps: (i) if $k_2 \ge 1$, declare $B$; (ii) if $k_2 = 0$ and either $k_1 > 35$ or fewer than $m_k = \lfloor N(1-10^{-4})\rfloor - k_1$ copies land in $\Pi_0$, declare a fixed default label (conservatively contributing $0$ to our accuracy lower bound; shortfall probability $< e^{-5\times 10^6}$); (iii) otherwise, retain the first $m_k$ surviving $\Pi_0$ copies and run the sequential single-copy local adaptive projective measurement of Ac\'in \emph{et al.}~\cite{acin2005} (cf.\ the discrete Bayesian-updating/Dolinar paradigm~\cite{dolinar1973,brody1996}) designed for the dominant pure eigenvectors $(\ket{v_A}, \ket{v_B})$ of $(\rho_A^{(0)}, \rho_B^{(0)})$, initialized to the count-conditioned posterior $\pi_X^{(0)} = P_X^{\mathrm{term}}(k_1)/\bigl(P_A^{\mathrm{term}}(k_1) + P_B^{\mathrm{term}}(k_1)\bigr)$ and updated with the dominant pure-state likelihoods. By Ref.~\cite{acin2005}, this sequential local adaptive scheme attains the \emph{exact} $m_k$-copy collective Helstrom optimum on $(\ket{v_A}^{\otimes m_k}, \ket{v_B}^{\otimes m_k})$ without cross-atom entangling operations (while still requiring post-projection $\Pi_0$ coherence, buffering until $(k_1,k_2)$ are tallied, and adaptive feedforward, remaining distinct from static non-adaptive Measurement~IV). Because $(\rho_X^{(0)})^{\otimes m_k}$ commutes identically with $\ket{v_X}\bra{v_X}^{\otimes m_k}$, the exact \emph{linear} trace-distance penalty $\frac{1}{2}\|(\rho_X^{(0)})^{\otimes m_k} - \ket{v_X}\bra{v_X}^{\otimes m_k}\|_1 = 1 - (1 - \lambda_X)^{m_k} \le m_k\lambda_X$ (no square root) transfers verbatim. Continuous 6D all-interval evaluation at strict $N = \lfloor 1.303/\eta_L \rfloor$ (Appendix~\ref{app:qht_cert}) certifies $C_N^{\mathrm{adap}} \ge 95.01202\%$ under local $2E1$ bounds (mixed-state penalty $7\times 10^{-6}\,\mathrm{pp}$) and $\ge 95.00157\%$ even under coarse $2E1$ bounds (penalty $0.0053\,\mathrm{pp}$).

This result carries a notable physical contrast against general mixed-state discrimination theory. For generic mixed qubit states, local operations and classical communication (LOCC) suffer a persistent copy-count penalty of up to $2\times$ relative to collective entangling measurements~\cite{calsamiglia2010,higgins2011} (with finite-copy collective attainability analyzed in~\cite{conlon2025} and asymptotic equivalence of one-way adaptive vs.\ fixed local strategies in~\cite{hayashi2009}). Spin-traced terminal-$1S$ hydrogen states are globally multi-rank mixed (rank~3 on $A$, rank~5 on $B$ in the upper component alone), yet escape this $2\times$ penalty for two specific physical reasons: (i) Clebsch--Gordan selection isolates all static mixed-state entropy into the classically commuting $|m_\ell|=1,2$ blocks while leaving the noncommuting $\Pi_0$ block strictly rank-1 pure in the static upper-component limit; and (ii) post-$2E1$ depolarization yields minor eigenvalues $\lambda_X$ so small that $N\lambda_X \lesssim 8\times 10^{-5} \ll 1$ at $N \sim 1.3/\eta_L$, placing hydrogen deep inside the ultra-high-purity regime ($r > r^\star$) of Ref.~\cite{calsamiglia2010} where local adaptive protocols recover essentially the full collective optimum (while finite-$N$ adaptivity still saves $11\text{--}12\%$ over static fixed Measurement~IV~\cite{hayashi2009,higgins2011}). Separating the fixed-parameter and parameter-uncertainty brackets~\cite{simpson2026} yields:
\begin{align}
  \text{Fixed known } H_{\mathrm{ref}}\text{ state pair:}\quad & 1.2947 < \eta_L N_{95}^{\mathrm{opt}} \le 1.303 \;\; (\text{ratio } 1.00641,\text{ gap } < 0.65\%), \label{eq:opt_pinch_dimless}\\
  \text{Including certified } 1S\text{ }\eta_L\text{ interval:}\quad & 1.1874\times 10^{15} < N_{95}^{\mathrm{opt}} \le 1.3864\times 10^{15}, \label{eq:opt_bracket}
\end{align}
and $N_{95}^{\mathrm{opt}} > 1.1850\times 10^{15}$ across the wider outer spectral-plus-higher-order envelope $\eta_L \le 1.092571\times 10^{-15}$ (under the supplementary assumption $\eta_Q \le 1.64\times 10^{-18}$, proved via the two-segment construction in Appendix~\ref{app:qht_cert}). Together, Eqs.~\eqref{eq:measIV_nearopt} and~\eqref{eq:opt_pinch_dimless} (Table~\ref{tab:meas_limits}(b)) pin down both fundamental boundaries: cross-atom entanglement gains $<0.65\%$ over local adaptive projections~\cite{acin2005}, and static single-copy binary Measurement~IV stays within $12.0\%$ ($<12.6\%$ under $|\phi|\le 0.04\,\mathrm{rad}$) of arbitrary collective POVMs under segmented calibration while reaching $95\%$ at uniform $N = 1.55\times 10^{15}$ without $\eta_L$ segmentation.

\begin{table}[!htbp]
\centering
\caption{Head-to-head dominance of Measurement~IV at matched copy budgets and separated quantum sample-complexity limits versus near-optimal pure-spatial readouts ($H_{\mathrm{ref}}$ $2E1$ model). \textbf{(a)} Every row compares protocols at the \emph{exact same} copy budget $N$. \textbf{(b)} Each quantum limit or readout protocol is listed on its own row with its exact copy condition, avoiding any cross-budget conflation.}
\label{tab:meas_limits}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.6cm}>{\centering\arraybackslash}p{3.6cm}>{\centering\arraybackslash}p{3.6cm}>{\centering\arraybackslash}p{4.5cm}@{}}
\toprule
\multicolumn{4}{@{}l}{\textbf{(a) Matched-Budget Head-to-Head Dominance ($C_N^{\mathrm{I,opt}} \le C_N^{\mathrm{II,opt}}$ for All $N\ge 1$ by Exact Garbling$^{\#}$)}} \\
\midrule
Copy Budget $N$ & Meas.~I \& II Opt.\ UB ($1S$ encl.\ / outer) & Meas.~III Full-Record UB & Single-Copy Binary Meas.~IV \\
\midrule
$1.55\times 10^{15}$ ($\eta_L \le 9.43\times 10^{-16}$) & --- & --- & $t=2.10\times 10^{-8}$: $\le 94.9857\%$ vs.\ $t=2.22\times 10^{-8}$: $\mathbf{\ge 95.0061\%}$ \\
$1.60\times 10^{15}$ & $\le 89.51\%$ / $\le 89.53\%$ & $\le 82.45\%$ / $\le 82.49\%$ & $\mathbf{\ge 95.29\%}$ ($t=2.10\times 10^{-8}$, $K\ge 1$) \\
$2.75\times 10^{15}$ & $\le 94.9811\%$ / $\le 94.9985\%$ ($< 95\%$) & $\le 91.73\%$ / $\le 91.76\%$ & $\mathbf{\ge 98.8365\%}$ ($t=2.10\times 10^{-8}$, $K\ge 1$) \\
$3.45\times 10^{15}$ & $\le 96.72\%$ / $\le 96.74\%$ & $\le 94.77\%$ / $\le 94.80\%$ & $\mathbf{\ge 99.26\%}$ ($t=2.10\times 10^{-8}$, $K\ge 1$) \\
$1.45\times 10^{16}$ & $\le 99.9920\%$ / $\le 99.9921\%$ & $\le 99.99621\%$ / $\le 99.99629\%$ & $\mathbf{\ge 99.99996\%}$ ($t=2.10\times 10^{-8}$, $K\ge 4$) \\
\bottomrule
\end{tabular}
\par\vspace{6pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{4.6cm}>{\centering\arraybackslash}p{3.0cm}>{\centering\arraybackslash}p{3.8cm}>{\centering\arraybackslash}p{3.9cm}@{}}
\toprule
\multicolumn{4}{@{}l}{\textbf{(b) Separated Quantum Sample-Complexity Limits vs.\ Near-Optimal Pure-Spatial Readouts}} \\
\midrule
Measurement Class / Regime & Copy Condition & Certified Accuracy & Sample-Complexity Conclusion \\
\midrule
Arbitrary collective POVM (necessary) & $N = \lfloor 1.2947/\eta_L\rfloor$ & $\le 94.999444\%$ ($\le 94.999653\%$) & $\eta_L N_{95}^{\mathrm{opt}} > 1.2947$ (all-interval) \\
Local adaptive single-copy~\cite{acin2005} (achievable) & $N = \lfloor 1.303/\eta_L\rfloor$ & $\ge 95.01202\%$ (loc.) / $\ge 95.00157\%$ (crs.) & $\eta_L N_{95}^{\mathrm{opt}} \le 1.303$ (pinch $<0.65\%$) \\
Absolute bracket ($1S$ encl.\ / outer$^{\diamond}$) & $N = 1.1874$ / $1.1850\times 10^{15}$ & $\le 94.9995\%$ / $\le 94.9997\%$ (2-seg.) & $1.1874 < N_{95}^{\mathrm{opt}}/10^{15} \le 1.3864$ ($>1.1850$) \\
Meas.~IV, seg.\ $t_j = 0.725\sqrt{\eta_{L,\mathrm{mid},j}}$ ($\phi=0$) & $N = \lfloor 1.45/\eta_L\rfloor$ & $\ge 95.0156\%$ (loc.) / $\ge 95.0080\%$ (crs.) & $< 1.120\times$ opt ($< 12.0\%$ overhead) \\
Meas.~IV, seg.\ $t_j = 0.725\sqrt{\eta_{L,\mathrm{mid},j}}$ ($|\phi|\le 0.04$) & $N = \lfloor 1.457/\eta_L\rfloor$ & $\ge 95.0087\%$ (loc.) / $\ge 95.0010\%$ (crs.) & $< 1.126\times$ opt ($< 12.6\%$ overhead) \\
Meas.~IV, unseg.\ $t=2.22\times 10^{-8}$ ($|\phi|\le 0.04$) & $N = 1.55\times 10^{15}$ (uniform) & $\ge 95.0061\%$ (crs.) / $\ge 95.0045\%$ (sum) & Zero $\eta_L$ seg.; $-51.6\%$ vs.\ II cert. \\
Exact static $A$-nulling ($t^\star$, all rules) & $\eta_L N \le 1.45$ & $\le 94.3196\% < 94.32\%$ & Strictly suboptimal ($N\eta_L > 1.53505$) \\
\bottomrule
\end{tabular}
\par\vspace{3pt}\scriptsize{$^{\#}$Measurement~I is a classical randomized post-processing of Measurement~II ($\alpha = p_0 - r/2 < \beta = p_0 + r/2$ in $[0.0484, 0.7969] \subset (0,1)$), so every Measurement~II optimal upper bound simultaneously upper-bounds Measurement~I for all $N \ge 1$. In the $1.55\times 10^{15}$ row, $t=2.10\times 10^{-8}$ is bounded above across all phases $\phi\in[0,2\pi)$ and every decision rule on $\eta_L \le 9.43\times 10^{-16}$ (Appendix~\ref{app:qht_cert}), while $t=2.22\times 10^{-8}$ holds uniformly across Eq.~\eqref{eq:r119_interval} and $t \in [2.19, 2.25]\times 10^{-8}$, $|\phi|\le 0.04\,\mathrm{rad}$. Because Measurement~II stays below $95\%$ at $N = 2.75\times 10^{15}$, Measurement~IV saves $\ge 41.8\%$ at $1.60\times 10^{15}$ ($\ge 43.6\%$ at $1.55\times 10^{15}$) vs.\ Measurement~II's true minimum ($> 2.75\times 10^{15}$). $^{\diamond}$Outer spectral-plus-higher-order lower bound $N_{95}^{\mathrm{opt}} > 1.1850\times 10^{15}$ (Appendix~\ref{app:qht_cert}) assumes $\eta_Q \le 1.64\times 10^{-18}$.}
\end{table}

\paragraph{Robustness asymmetry and label-family separation on $|m_\ell|=2$ projection.}
Real spatial detectors are subject to two physically distinct imperfections whose operational consequences differ qualitatively (Figure~\ref{fig:robust}(a); cf.\ finite-sample quantum state discrimination bounds~\cite{audenaert2012,conlon2025}). Following Eq.~\eqref{eq:eta_LQ_split}, let $p = \frac{3}{5}\eta_L$ be the ideal upper-component $D$-mode click probability (evaluated on the certified upper-component $1S$ enclosure $\eta_{L,1S} \in [9.398763\times 10^{-16},\, 1.090333\times 10^{-15}]$, which gives $p_L = \frac{3}{5}\eta_{L,1S}^{\min} = 5.639258\times 10^{-16}$ and $p_U = \frac{3}{5}\eta_{L,1S}^{\max} = 6.541996\times 10^{-16}$, differing from total $\eta_{D,1S}$ by only the $7.02\,\mathrm{ppm}$ lower-component weight $\eta_Q/\eta_D$), and let $\theta$ denote an unknown angular tilt between the preparation quantization axis and the detector symmetry axis. Because spatial rotations commute with orbital angular momentum $\bm{L}^2$, tilting the detector axis mixes components \emph{only within the $D_{3/2}$ subspace} and never leaks the $O(1)$ $S_{1/2}$ background into the click channel. On the full $F=0/1$ terminal mixture (total $F=1$ population weight $w_1$, alignment transfer $\chi$, with $\chi_{\min} \le \chi \le w_1 \le 1$), the finite-binomial robustness certificates compiled in Appendix~\ref{app:tables} evaluate the pre-one-loop certified lower bound $\chi_{\min} = 0.99989953$ (which shifts by only $-1.9\times 10^{-7}$ to $0.99989934$ under Eq.~\eqref{eq:chi_1loop}, leaving the reported budgets unchanged at the $10^{-6}$ relative level; these 12 finite-binomial scenarios were not separately re-run after one-loop updates). As a direct corollary of rank-2 spherical-tensor rotation, the click probabilities are exactly
\begin{equation}
  a(\theta) = p\left[\frac{2}{3}(w_1-\chi) + \chi\sin^2\theta\right], \qquad
  b(\theta) = p\left[\frac{2}{3}(w_1-\chi) + \chi\frac{1+\cos^2\theta}{2}\right],
  \label{eq:tilt_probs}
\end{equation}
giving a contrast $b(\theta) - a(\theta) = \chi p\bigl(1 - \frac{3}{2}\sin^2\theta\bigr)$ that vanishes only at the magic angle $\theta^\star = \arcsin\sqrt{2/3} \approx 54.7356^\circ$. At exact axis alignment ($\theta = 0$), the certified conservative probability bounds are
\begin{equation}
  b_L = \chi_{\min}\,p_L = \frac{3}{5}\chi_{\min}\,\eta_{L,1S}^{\min} = 5.638691\times 10^{-16}, \qquad
  a_U = \frac{2}{3}(1 - \chi_{\min})\,p_U = 4.381829\times 10^{-20},
  \label{eq:bL_aU_exact}
\end{equation}
with $\sqrt{b_L} = 2.3746\times 10^{-8} \approx 2.375\times 10^{-8}$. Using exact finite-binomial tail certificates for threshold rules ($K \ge k$ clicks out of $N$ copies declares $B$) on the zero-background $|m_\ell|=2$ coherent angular projector (Measurement~III of Section~\ref{sec:model}), an unknown tilt $\theta \le 5.739^\circ$ ($\sin^2\theta \le 1/100$) raises the sufficient $95\%$ budget only modestly from $4.088\times 10^{15}$ ($k=1$, directly certifying $\frac{1}{2}[1 - (1-a_U)^N + (1-b_L)^N] \le 0.05$ on Eq.~\eqref{eq:bL_aU_exact}, compared with $3.780\times 10^{15}$ under central one-loop $2E1$ preparation and $3.783\times 10^{15}$ under the conservative one-loop $2E1$ stability check for the same $|m_\ell|=2$ projector; cf.\ Table~\ref{tab:meas_moderate} for Measurements~I and~II) to $4.902\times 10^{15}$ ($k=1$), and discrimination remains certifiably feasible even at $\theta \le 30^\circ$ ($N = 3.091\times 10^{16}$, $k=10$) and $\theta \le 45^\circ$ ($N = 4.611\times 10^{17}$, $k=173$). Under reduced detection efficiency with zero dark counts, the certified budget scales inversely ($\eta_{\mathrm{det}} = 1/10 \implies N = 4.088\times 10^{16}$; $\eta_{\mathrm{det}} = 1/100 \implies N = 4.088\times 10^{17}$, both $k=1$). Note that with nonzero false-click rate $a > 0$, increasing $N$ arbitrarily at a fixed threshold $k$ can degrade error rate, and realizing this coherent angular projector requires spatial phase coherence rather than ordinary position photography or polar binning.

In stark contrast, if the physical measurement Kraus amplitude operator $M'_K$ deviates from the ideal $D$-mode projector $M_K$ by operator norm $\|M'_K - M_K\| \le \varepsilon$ across the full electronic spatial Hilbert space $L^2(\mathbb{R}^3)$ supporting the terminal $1S$ density operators (explicitly including the odd-parity $\ell=1$ lower-component spinor support in addition to the even-parity $S\oplus D$ upper components; an amplitude-norm bound, not a general POVM effect-operator norm), then substituting the global certified aligned bounds $(a_U, b_L)$ of Eq.~\eqref{eq:bL_aU_exact} into triangle-inequality propagation gives
\begin{equation}
  a' \le (\sqrt{a_U} + \varepsilon)^2, \qquad b' \ge (\sqrt{b_L} - \varepsilon)_+^2.
  \label{eq:leakage}
\end{equation}
Here $S$-wave leakage is \emph{not} suppressed by $\sqrt{\eta_L}$: keeping the sufficient $95\%$ budget in the $4.9\text{--}12.5\times 10^{15}$ regime (Appendix~\ref{app:tables}) requires $\varepsilon \le 0.05\text{--}0.20\sqrt{b_L} \approx (1.19\text{--}4.75)\times 10^{-9}$ in amplitude norm (Figure~\ref{fig:robust}(a), inset), whereas preserving Measurement~III's four-segment high-accuracy overtake at $N = 1.45\times 10^{16}$ (Table~\ref{tab:meas_reversal}) requires tighter isolation---applying the same triangle-inequality propagation $a'_j \le (\sqrt{p_{A,j}^{\max}} + \varepsilon)^2$, $b'_j \ge (\sqrt{p_{B,j}^{\min}} - \varepsilon)_+^2$ to each segment's local $2E1$ probability bounds $(p_{A,j}^{\max}, p_{B,j}^{\min})$ from Table~\ref{tab:meas_reversal} (whereas substituting the coarser global Eq.~\eqref{eq:bL_aU_exact} bounds yields only $99.9386\%$) verifies $\varepsilon \le 4.5\times 10^{-11}$ as a sufficient condition across all four $N\eta_L$ segments (yielding strictly downward-rounded bounds $C_N^{\mathrm{III}} \ge 99.9833\%, 99.9877\%, 99.9908\%, 99.9930\%$, strictly exceeding Measurement~II's upper bounds on every segment). Thus geometric pointing precision (degrees) and modal isolation ($\sim 10^{-9}$ at $95\%$ accuracy; $\le 4.5\times 10^{-11}$ for the $N = 1.45\times 10^{16}$ overtake) cannot be collapsed into a single experimental tolerance number. Finally, evaluating Proposition~\ref{prop:ApB} directly on the stabilized one-loop terminal $1S$ probabilities separates two distinct preparation parameter sets (Figure~\ref{fig:robust}(b)):
\begin{itemize}
  \item \emph{Conservative one-loop $2E1$ stability check} ($\chi = \chi_{\mathrm{lower}}^{\mathrm{1loop,chk}} = 0.99989934$ from Eq.~\eqref{eq:chi_1loop}, $p_A = 4.087\times 10^{-20}$, $p_B = 6.091\times 10^{-16}$, $p_{A'} = 2.031\times 10^{-16}$, plotted in Figure~\ref{fig:robust}(b)): the standard pair $A/B$ crosses $95\%$ accuracy at $N_{95\%} = 3.78298\times 10^{15}$ copies ($3.782984\times 10^{15}$, virtually identical to $3.782979\times 10^{15}$ at the strict $H_{\mathrm{ref}}$ bound $\chi_{\mathrm{lower}}^{(0)} = 0.99989953$ where $p_A = 4.080\times 10^{-20}$, and $3.78301\times 10^{15}$ using $\eta_{L,1S}$; the zero-background estimate $\ln(10)/p_B = 3.78044\times 10^{15}$ attains $94.9923\%$), while the $F=1$-projected mixed pair $A'/B$ peaks at $69.2429\%$ ($N_{\mathrm{opt}} = 2.705\times 10^{15}$, invariant to six digits between $\eta_D$ and $\eta_L$).
  \item \emph{Central one-loop $2E1$ preparation} ($1 - \chi_{\mathrm{central}}^{\mathrm{1loop}} = 8.01946\times 10^{-11}$ and $1 - w_1 = 1.97208\times 10^{-11}$, shifted from the pre-one-loop $H_{\mathrm{ref}}$ loss $7.9874\times 10^{-11}$ by $\delta\chi_{\mathrm{central}} = -3.205\times 10^{-13}$, giving $p_A = 2.456\times 10^{-26}$ and $p_B = 6.0910\times 10^{-16}$): the $A/B$ $95\%$ crossing shifts down slightly to $N_{95\%} = 3.78032\times 10^{15}$ copies ($3.78034\times 10^{15}$ using $\eta_{L,1S}$), and the $A'/B$ peak sits at $69.2450\%$ ($N_{\mathrm{opt}} = 2.706\times 10^{15}$).
\end{itemize}
In neither preparation scenario can the $F=1$-projected mixed pair $A'/B$ reach $95\%$ under the 1-bit any-click rule for any $N$.

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{figures/fig4_static_robustness_and_label_families.pdf}
  \caption{\textbf{Static measurement robustness asymmetry and exact label-family separation on Measurement~III ($|m_\ell|=2$ projection).} (a) Certified sufficient copy counts $N_{95\%}$ (with click thresholds $k$) versus unknown axial misalignment $\theta$, remaining below $5\times 10^{15}$ through $5.74^\circ$ and finite up to $45^\circ$ before the magic-angle null $\theta^\star = 54.74^\circ$. Inset: unprotected $S\to D$ amplitude-norm leakage $\varepsilon = t\sqrt{b_L}$ ($\sqrt{b_L} = 2.375\times 10^{-8}$) requires explicit $\sim 10^{-9}$ modal isolation. (b) Equal-prior 1-bit any-click (OR-gate) accuracy $C_N$ under stabilized one-loop $1S$ weight and the conservative one-loop $2E1$ stability check ($\chi_{\mathrm{lower}}^{\mathrm{1loop,chk}} = 0.99989934$, $p_A = 4.087\times 10^{-20}$; strict $H_{\mathrm{ref}}$ bound $\chi_{\mathrm{lower}}^{(0)} = 0.99989953$ is visually indistinguishable): $A/B$ crosses $95\%$ at $3.783\times 10^{15}$ ($3.78298\times 10^{15}$, versus $3.78032\times 10^{15}$ under central one-loop $2E1$ preparation $\chi_{\mathrm{central}}^{\mathrm{1loop}}$), whereas the $F=1$-projected mixed pair $A'/B$ peaks sharply at $69.2429\%$ ($69.2450\%$ central prep; Poisson limit $69.2450\%$) and obeys $C_N \le 5/6 = 83.33\%$ (Proposition~\ref{prop:ApB}).}
  \label{fig:robust}
\end{figure}

\section{Short-Pulse Driving and Dynamic Exclusion Certificates in the \texorpdfstring{$H_{\mathrm{ref}}$}{H\_ref} Benchmark}
\label{sec:pulse}

A natural question is whether an intense, ultrafast electromagnetic pulse~\cite{bugacov1995,klaiber2009,rosanov2023} can coherently amplify the tiny $10^{-15}$ static $D_{3/2}$ difference in terminal $1S_{1/2}$ into a macroscopic spatial click signal using far fewer than $10^{15}$ copies. We test this question inside a mathematically closable impulse-limit benchmark of the single-particle Dirac--Pauli plus center-of-mass Hamiltonian (written in reduced-mass atomic units: relative coordinate $\bm{x} = \mu\bm{r}_{\mathrm{rel}}/a_0$, energy in $\mu\Eh$, time in $\hbar/(\mu\Eh)$). Choosing an ultra-short half-duration $T = 10^{-20}\,\hbar/(\mu\Eh)$ cleanly isolates pure kinematic and recoil amplification from finite-pulse resonances while allowing closed rational and interval error budgets; because this impulse scale lies well below the electron Compton time $\hbar/(m_e c^2)$, multi-particle QED pair creation and dynamical radiative corrections lie explicitly outside the single-particle benchmark scope. The driven Hamiltonian is:
\begin{align}
  H_{L,\lambda}(t; h) &= H_{\mathrm{ref}} + H_{\mathrm{CM}} + \lambda\,\dot{a}(t)\,\bigl(L_h + B_h\bigr), \nonumber\\
  L_h &= -h\sqrt{2}\,x, \qquad B_h = h\sqrt{2}\,\gamma\,i\beta\alpha_x, \qquad \gamma = \frac{\mu\alpha a_e}{2},
  \label{eq:Hpulse}
\end{align}
where $h \in \{+1, -1\}$ labels the two sign-opposite branches of the compactly supported $C^3$-smooth zero-carrier-frequency ($\omega_c = 0$) real envelope $a(t) = \mathcal{A}\bigl(1 - (t/T)^2\bigr)^4 \mathbf{1}_{|t|\le T}$ with $\mathcal{A} = 1$ and half-duration $T = 10^{-20}\,\hbar/(\mu\Eh)$ (a mathematical impulse-limit benchmark well below the Compton time $\hbar/(m_e c^2)$ chosen for analytical error-budget closure, where multi-particle QED pair creation lies outside the single-particle model scope), and $\lambda \in \mathbb{R}$ is the coupling strength. Although the field can be written in the spherical basis $\bm{a}_h(t) = a(t)\bm{\epsilon}_h + a(t)\bm{\epsilon}_h^*$, because the envelope $a(t)$ is real with $\omega_c = 0$, the imaginary $\hat{\bm{y}}$ component cancels identically: the physical pulse is \emph{linearly polarized along the $x$-axis} with its sign flipping under $h \to -h$, as explicitly displayed in $L_h$ and $B_h$.

\paragraph{Exact drive symmetries, laboratory-coordinate circular electronic readout, and full versus comparison propagation.}
Two exact symmetries of Eq.~\eqref{eq:Hpulse} hold for the \emph{full nuclear-spin-retaining propagation} across $[-T, +T]$:
\begin{enumerate}
  \item \emph{Parity intertwining:} Physical spatial inversion $\Pi$ flips the sign of both $L_h$ and $B_h$ while leaving $H_{\mathrm{ref}}$ and the finite-nucleus boundary conditions invariant, exchanging $h \leftrightarrow -h$ in the time-dependent generator and hence yielding $U_- = \Pi U_+ \Pi$. Because all initial hyperfine codewords have even parity and each readout operator $F_h$ below commutes with $\Pi$, classical half-half \emph{unflagged} averaging over $h = \pm 1$ is strictly identical to applying $U_+$ alone followed by the averaged effect $\bar{F} = \frac{1}{2}(F_+ + F_-)$.
  \item \emph{Axial angular-momentum conservation around the drive $x$-axis:} $H_{\mathrm{ref}}$ is invariant under joint spatial--electron--nuclear rotations, and both $L_h$ and $B_h$ are invariant under arbitrary rotations around the $x$-axis; hence $U_+$ preserves every eigenspace of total angular momentum $M_x = m_{e,x} + m_{I,x}$ along $x$. Since all initial $F \in \{0, 1\}$ states satisfy $|M_x| \le 1$ and the proton has spin $1/2$, the terminal electronic state at $t = +T$ is strictly supported on $P = \mathbf{1}_{|J_{e,x}|\le 3/2}$ (for both upper and lower Dirac blocks, $J_{e,x} = L_x + \sigma_x/2$).
\end{enumerate}
The \emph{circular} three-quantum geometry belongs strictly to the electronic readout at $t = +T$, which acts on the \emph{laboratory electronic coordinate} $\bm{r}_e = \bm{R}_{\mathrm{CM}} + \mu\bm{r}_{\mathrm{rel}}$ via the stretched circular harmonic-oscillator click event $E_{e,h}$ ($\ell_e = 3, m_e = 3h$ about $z$, paired with branch $h = \pm 1$ and averaged unflagged under the equal-prior 1-bit any-click rule on $N$ independent accepted terminal $1S$ atoms)---not a relative-coordinate $m=3h$ projection (which would give identically zero clicks on initial $S_{1/2}$ and $D_{3/2}$ states). Conditioning on an assumed matched pure isotropic Gaussian center-of-mass wavepacket ($\ell_{\mathrm{CM}} = 1$, whose laboratory preparation and decoupling remain external assumptions~\cite{lopp2021}) and tracing out $\bm{R}_{\mathrm{CM}}$ pulls $E_{e,h}$ back onto relative space as $F_h = \Phi_{\sigma_C}^*(E_{e,h})$, diagonal in the relative circular harmonic-oscillator basis $\ket{n_+, n_-, n_z}$ (total shell $n = n_+ + n_- + n_z \ge 3$). Under unflagged averaging $\bar{F} = \frac{1}{2}(F_+ + F_-)$, the exact per-mode eigenvalue is
\begin{equation}
  w(n_+, n_-, n_z) = \frac{\mu^3}{2}\left[\binom{n_+}{3} + \binom{n_-}{3}\right](1-\mu)^{n-3},
  \label{eq:cm_shell_weights}
\end{equation}
whose shell-level maximum $f_n = w(n, 0, 0) = \frac{\mu^3}{2}\binom{n}{3}(1-\mu)^{n-3}$ bounds the shell operator norm on $n \ge 4$. Evaluating Eq.~\eqref{eq:cm_shell_weights} directly gives the exact mode weights used in the dynamical certificates: the \emph{sixth-shell $(3,3,0)$ mode} carries weight $w(3,3,0) = \mu^3(1-\mu)^3 = 1.6101\times 10^{-10}$ (a factor of $10$ smaller than the shell norm $f_6$), overlapping directly with the isotropic $1S$ wave function to produce a strictly positive \emph{zero-field} click background ($p_A \ge 3.411\times 10^{-13}$ for $|\lambda| \le 2\times 10^{13}$), while the mirror-symmetric \emph{fourth-shell $(3,1,0)$ and $(1,3,0)$ modes} each carry $w(3,1,0) = w(1,3,0) = \frac{1}{2}\mu^3(1-\mu) = 2.7172\times 10^{-4}$ and together contribute weight $\mu^3(1-\mu) = 5.4343\times 10^{-4}$ on axisymmetric states, driving the strong-field floor across $1.6\times 10^{13} \le |\lambda| \le 4.40\times 10^{14}$. Throughout $[-T, +T]$, the \emph{full physical propagation} governed by Eq.~\eqref{eq:Hpulse} retains nuclear spin and the bounded nuclear-magnetic hyperfine coupling $V_{\mathrm{nuc}}$ inside $H_{\mathrm{ref}}$. Only the analytical \emph{comparison (spectator-nucleus) propagation} strips $V_{\mathrm{nuc}}$ to obtain a proton-spin-independent reference unitary, explicitly paying the rigorous Duhamel comparison fee $\varepsilon_{\mathrm{ref}} = 2T\|V_{\mathrm{nuc}}\|_{\mathrm{upper}} = 1.1480\times 10^{-15}$ in the global bound (tightened by a factor of $5.4\times 10^6$ via velocity-gauge nuclear Duhamel estimates in the higher-field dynamic blocks).

\subsection{Theorem Scope and Three-Tier Static-QED Propagation under Fixed \texorpdfstring{$H_{\mathrm{ref}}$}{H\_ref} Dynamics}
\label{sec:pulse_scope}

To keep the rigor boundary transparent, we distinguish strictly between unconditional theorems of the declared $H_{\mathrm{ref}}$ pulse model, inherited conditional high-field premises, and static-QED propagation from Sections~\ref{sec:qed}--\ref{sec:allorder}. First, the global copy floor $N_{\min}$, the weak-pulse contrast-suppression theorem ($0 < |\lambda| \le 3.2\times 10^{-6}$), and the strong-drive washout theorem ($s \in [0, 16.805]$, $|\lambda| \le 4.40\times 10^{14}$) in Subsection~\ref{sec:pulse_washout} are \emph{unconditional machine-certified theorems of the declared $H_{\mathrm{ref}}$ Dirac--Pauli pulse model~\eqref{eq:Hpulse}}. By contrast, the higher-field $512$-cell angular-block grid on $s \in [192, 320]$ in Subsection~\ref{sec:pulse_window} explicitly retains the conditional high-field premises inherited from the upstream wide-block reduction (shell-level angular-norm bounds, common-source allocation, true-propagation transfer, and the lower-floor $L_{\mathrm{floor}}$ input condition; fully closing the remaining higher-shell angular operator norms is required to upgrade $[192, 317]$ from a conditional block certificate to an unconditional theorem). While the single-level $1S$ eigenenergy phase scale across duration $2T$ is tiny, $2T|\Delta E_{1S}^{\mathrm{1loop,res}}| = 2.460\times 10^{-26}$ (using $\Delta E_{1S}^{\mathrm{1loop,res}} = 1.2295\times 10^{-6}\,\Eh$, or $2.55\times 10^{-26}$ for the full $8387.89\,\mathrm{MHz}$ Lamb shift of Table~\ref{tab:lamb}), a single-level Lamb shift is \emph{not} an operator norm for nonlocal bound-state QED radiative corrections to the full time-dependent propagator during an impulse of duration $T = 10^{-20} \ll \hbar/(m_e c^2)$. Full dynamical QED propagator corrections therefore lie outside the present single-particle scope.

Second, fixing the $H_{\mathrm{ref}}$ propagator and propagating the static terminal-$1S$ QED state shifts ($\Delta\eta_{D,1S}$ and the residual $1S$ $S$-wave perturbation $\delta s_{\mathrm{res}}$ with global norm $\|\delta s_{\mathrm{res}}\|_S = 2.160\times 10^{-6}$) separates cleanly into three rigor tiers:
\begin{enumerate}
  \item \textbf{Global copy floor $N_{\min}$ (strictly closed under fixed $H_{\mathrm{ref}}$ propagation).} The copy floor in Subsection~\ref{sec:pulse_washout} depends \emph{solely} on the static initial-state $D$-weight bound $d_{\mathrm{upper}}$ (not on any small click-floor $L_{\mathrm{floor}}$), so updating $d_{\mathrm{upper}}$ to the all-order physical $1S$ or outer spectral enclosure strictly re-certifies $N_{\min}$.
  \item \textbf{Strong-drive washout on $s \in [0, 16.805]$ ($|\lambda| \le 4.40\times 10^{14}$, numerical stability check of one-loop reference-phase projections).} Rather than bounding small click probabilities by the global $L^2$ norm $\|\delta s_{\mathrm{res}}\|_S$, we evaluate the additive one-loop projected-amplitude integrals $\langle\phi|\delta P_{\mathrm{res}}\rangle$ on both overlapping driving modes across their entire certified domains:
  \begin{itemize}
    \item On the sixth-shell $(3,3,0)$ mode ($\|\phi_{330}\|_2 = 1$) across its full certified domain $s \in [0, 0.034710]$ ($|\lambda| \le 2\times 10^{13}$, including the non-zero-field scalar recoil phase $e^{is(1+n_x^2)/r}$), the baseline amplitude $|A_{1S}(s)|$ increases monotonically from $5.4062\times 10^{-2}$ at $s = 0$ to $5.5429\times 10^{-2}$ at $s = 0.034710$ (corresponding to click probability $w(3,3,0)|A_{1S}(s)|^2 \in [4.706, 4.947]\times 10^{-13}$, safely above the certified floor $3.411\times 10^{-13}$ throughout), while the relative one-loop shift $|\delta A_{\mathrm{1loop}}(s)/A_{1S}(s)|$ peaks at $1.138\times 10^{-5}$ at $s = 0$ and decreases monotonically to $1.101\times 10^{-5}$ at $s = 0.034710$.
    \item On the fourth-shell $(3,1,0)$ mode with the exact radial cutoff $\chi(r)$ on $[1/32, 1/16]$ across its entire overlapping domain $s \in [0.022214, 16.805]$ ($|\lambda| \in [1.6\times 10^{13}, 4.40\times 10^{14}]$, overlapping $(3,3,0)$ on $[0.022214, 0.034710]$ with zero gap), the relative one-loop projected-amplitude shift remains within $[2.528, 2.548]\times 10^{-6}$ across $[0.022214, 0.1]$ and never exceeds $3.187\times 10^{-6}$ across the entire interval $[0.022214, 16.805]$.
  \end{itemize}
  While these overlapping integrals establish seamless numerical stability at the $10^{-5}$ level for the reference-phase mode overlaps across the full interval $[0, 16.805]$, rigorously transferring reference-phase projected-amplitude bounds to full-propagation click lower bounds requires a dedicated QED transfer error estimate. Accordingly, in Subsection~\ref{sec:pulse_washout} we retain the $H_{\mathrm{ref}}$ bound $52.2168\%$ (strict upward rounding of $52.216712\%$) as the strict certificate and report the one-loop-updated caps ($52.2191\%/52.1370\%$) explicitly as numerical stability checks.
  \item \textbf{Ultra-strong window $s \in [192, 317]$ (conditional fixed-propagator input-sensitivity check).} Near the prefix boundary $s = 317$, the $H_{\mathrm{ref}}$ floor $L_{\mathrm{floor}} = 3.255\times 10^{-33}$ is carried ($99.6\%$) by a single high-shell rotated-ray mode (mode~$40$, amplitude lower bound $1.221\times 10^{-15}$), which is nine orders of magnitude smaller than the global $L^2$ norm $\|\delta s_{\mathrm{res}}\|_S = 2.160\times 10^{-6}$. Because a global $L^2$ bound cannot directly certify a $10^{-15}$ projected amplitude without a dedicated one-loop rotated-ray projection proof, the QED propagation on $[192, 317]$ in Subsection~\ref{sec:pulse_window} is framed strictly as a \emph{conditional input-sensitivity check} under the fixed $H_{\mathrm{ref}}$ propagator and inherited high-field premises (combining exact all-order $D$-channel scaling $s_{CI} = 1.002198$ with proportional $L_{\mathrm{floor}}$ perturbation $s_L = 1 - 9.35\times 10^{-5}$ and a $10\times$ stress test).
\end{enumerate}

\subsection{Global Copy Floor, Same-Detector Weak-Pulse Contrast Suppression, and Strong-Drive Washout}
\label{sec:pulse_washout}

We separate three distinct no-go layers within the $H_{\mathrm{ref}}$ benchmark. First, on the $M_x$-allowed electronic subspace $P = \mathbf{1}_{|J_{e,x}|\le 3/2}$ established above, restricting the third-shell stretched modes $\ket{\ell=3, m_z = \pm 3}$ (rotated by $\pi/2$ onto the $x$-axis) yields a $2\times 2$ Gram matrix with diagonal $56/64$ and off-diagonal magnitude $4/64$ (top eigenvalue $15/16$ for both $x$-spin projections, strictly dominating all shells $n \ge 4$), giving the exact compressed unflagged operator norm
\begin{equation}
  f = \|P\bar{F}P\| = \frac{15}{32}\mu^3 \approx 0.467985 \qquad \left(\text{vs.\ unrestricted } \frac{1}{2}\mu^3 \approx 0.499184\right).
  \label{eq:f_compressed}
\end{equation}
In the spectator-nucleus comparison propagation, tracing out the untouched proton spin renders the $S_{1/2}$ blocks of $\Tr_p(\rho_A)$ and $\Tr_p(\rho_B)$ identical ($\frac{1}{2}I_e$), so any proton-spin-independent electronic-plus-CM unitary drive followed by CM tracing and electronic readout obeys the quantum DPI~\cite{helstrom1969,fuchs1999,audenaert2007}; adding back the full nuclear-spin-retaining propagation pays the explicit Duhamel error $e = \sqrt{f}\,\varepsilon_{\mathrm{ref}} = 7.8534\times 10^{-16}$. Combining the uncompressed squared Hellinger upper bound $H_{\mathrm{uncomp}}^2 = \frac{1}{2}\bigl(\sqrt{3 d_{\mathrm{upper}}} + 2\varepsilon_{\mathrm{ref}}\bigr)^2$ with the compressed contraction $H^2 \le f H_{\mathrm{uncomp}}^2$ and the directional purification curve $\sqrt{b_0} \le e + \sqrt{(x+e)^2 + 3s_0(x+e) + 3s_0^2}$ (where $s_0 = \sqrt{f\,d_{\mathrm{upper}}} = 2.2589\times 10^{-8}$ is the compressed $D$-amplitude scale at the $H_{\mathrm{ref}}$ baseline) defines the \emph{exact measurement class} for our global copy floor: the compressed unflagged laboratory-coordinate electronic effect ($f \approx 0.468$) under full $H_{\mathrm{ref}}$ pulse propagation and 1-bit any-click readout. Re-certifying this bound at 112-digit outward-interval precision across \emph{all} finite couplings $\lambda \in \mathbb{R}$ for two static all-order enclosures (Table~\ref{tab:pulse} and Figure~\ref{fig:pulse}(a))---(i) the \emph{outer spectral enclosure} ($d_{\mathrm{upper}} = 1.092571\times 10^{-15}$, rounding $1.09257013\times 10^{-15}$ strictly upward after adding the updated zero-cancellation one-loop plus beyond-one-loop shift $+2.228\times 10^{-18}$ onto $1.09034220\times 10^{-15}$), and (ii) the \emph{physical $1S$ conditional all-order upper envelope} ($d_{\mathrm{upper}} = 1.015944\times 10^{-15}$ from Eq.~\eqref{eq:allorder_eta}, rounding $1.01594386\times 10^{-15}$ strictly upward)---proves that achieving $95\%$ equal-prior accuracy requires:
\begin{itemize}
  \item $N \ge 1.39415\times 10^{15}$ copies (necessary any-click operating ceilings $p_A < 4.313\times 10^{-17}$, $p_B < 2.023\times 10^{-15}$) under the outer spectral enclosure (a $-0.20\%$ shift from the $H_{\mathrm{ref}}$ baseline $1.39699\times 10^{15}$), and
  \item $N \ge 1.49930\times 10^{15}$ copies (necessary ceilings $p_A < 4.010\times 10^{-17}$, $p_B < 1.881\times 10^{-15}$) under the tighter physical $1S$ all-order bound ($+7.3\%$ stronger than the baseline).
\end{itemize}
At $N = 10^{12}$ copies, the maximum accuracy over all finite $\lambda$ is at most $51.592\%$ (any-click) and $51.958\%$ (arbitrary binary post-processing of the full click string); even at $N = 10^{15}$ copies, 1-bit any-click accuracy cannot exceed $91.362\%$ (outer) or $90.467\%$ (physical $1S$), while arbitrary binary post-processing of the full click string remains capped at $94.281\%$ (outer). (For comparison, an unrestricted multi-outcome POVM on the fixed terminal multiplets still requires $N \ge 8.38\times 10^{14}$ copies, Section~\ref{sec:model}.)

Second, to answer directly whether turning on the pulse amplifies the pre-existing spatial contrast without comparing across different detectors, we evaluate the \emph{exact same} laboratory-coordinate readout and full nuclear-spin-retaining propagation in the weak-coupling regime (archived weak-drive certificate of the $H_{\mathrm{ref}}$ benchmark; Appendix~\ref{app:repro}). Defining the normalized label probability contrast $C(\lambda) = [p_B(\lambda) - p_A(\lambda)]/\chi$ (which satisfies $C(0) > 0$ at zero field), exploiting inversion and complex-conjugation symmetry of the spin-rotated reference state proves rigorously that switching on the pulse across $0 < |\lambda| \le 3.2\times 10^{-6}$ \emph{strictly decreases} the label probability contrast:
\begin{equation}
  -8.607\times 10^{-59} \;\le\; \frac{C(\lambda) - C(0)}{\lambda^2} \;\le\; -2.657\times 10^{-61}
  \qquad \bigl(0 < |\lambda| \le 3.2\times 10^{-6}\bigr),
  \label{eq:r157_weak_suppress}
\end{equation}
while keeping $p_B(\lambda) - p_A(\lambda) > 0$. Across this same weak-drive window, 1-bit any-click accuracy is capped at $C_N^{\mathrm{OR}}(\lambda) \le 50.000004\%$ for all $N \ge 1$, and even retaining the full per-shot binary click string (arbitrary post-processing without OR-gate compression) enforces a necessary copy floor $N \ge 2.991\times 10^{26}$. Thus on one and the same detector, weak pulsing actively degrades rather than amplifies the static spatial contrast.

Third, going beyond both static DPI and weak-field perturbation theory, in the strong-coupling regime $|\lambda| \le 4.40\times 10^{14}$ (certified inclusive integer ceiling $440{,}066{,}746{,}429{,}349$, $s \le 16.805$) our nonperturbative dynamical certificate for the $H_{\mathrm{ref}}$ pulse proves via the sixth-shell $(3,3,0)$ ($|\lambda| \le 2\times 10^{13}$) and fourth-shell $(3,1,0)$ ($1.6\times 10^{13} \le |\lambda| \le 4.40\times 10^{14}$) modes that common-mode $S_{1/2}$ clicks remain strictly above $p_A \ge 3.411\times 10^{-13}$ ($p_B \ge 2.969\times 10^{-13}$)---four orders of magnitude above the $4.313\times 10^{-17}$ ceiling needed for $95\%$ any-click accuracy---excluding accidental dark-state suppression of label $A$. Within the declared $H_{\mathrm{ref}}$ model, this common-mode washout rigorously caps the equal-prior 1-bit any-click (OR-gate) accuracy at
\begin{equation}
  C_N^{\mathrm{OR}}(\lambda) \le 52.2168\% \qquad \forall\, N \ge 1,\;\; |\lambda| \le 4.40\times 10^{14} \quad (\text{strict } H_{\mathrm{ref}}\text{ certificate}),
  \label{eq:strong_cap}
\end{equation}
(rounding the certified rational bound $0.5221671234\dots$ upward), while substituting the static all-order $D$-channel bounds under the fixed $H_{\mathrm{ref}}$ click floor yields numerical stability checks of $52.2191\%$ (outer spectral enclosure, $+0.0024$ percentage points above $52.2168\%$) and $52.1370\%$ (tighter physical-$1S$ all-order bound, $-0.080$ percentage points below $52.2168\%$), consistent with the $\le 1.14\times 10^{-5}$ reference-phase one-loop mode overlap stability noted in Subsection~\ref{sec:pulse_scope}. An all-$N$ accuracy ceiling cannot be derived from static DPI alone (which permits $C_N \to 100\%$ at large $N$ if a drive creates an accidental dark state suppressing $p_A$); conversely, Eq.~\eqref{eq:strong_cap} applies specifically to the unflagged 1-bit any-click (OR-gate) rule and does not exclude $95\%$ discrimination via count-resolved binomial post-processing $K \sim \mathrm{Bin}(N, p)$ at much larger $N \sim O\bigl(p_A/(p_B - p_A)^2\bigr)$.

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{figures/fig5_short_pulse_global_and_dynamic_window.pdf}
  \caption{\textbf{Short-pulse compressed-readout bounds and 512-cell dynamic exclusion grid on $[192, 320]$.} (a) Certified accuracy upper bounds $C_N$ versus fixed copy count $N$ over arbitrary finite coupling $\lambda$ for the compressed unflagged laboratory-coordinate electronic readout ($f = \frac{15}{32}\mu^3 \approx 0.468$) under full $H_{\mathrm{ref}}$ propagation, comparing arbitrary binary post-processing (purple) and the any-click rule under the outer spectral enclosure (blue), physical $1S$ all-order bound (green), and $H_{\mathrm{ref}}$ baseline (crosses). Shaded band: dynamical strong-drive washout cap $C_N \le 52.22\%$ valid for all $N \ge 1$ when $|\lambda| \le 4.40\times 10^{14}$ ($s \le 16.805$). (b) Recomputed ratio bounds $R_{\mathrm{cell}}$ across $s \in [270, 320]$ of the $512$-cell grid covering $[192, 320]$ under inherited high-field premises---combining the conservative linear envelope $R_{\mathrm{cell}}^{(0)} s_{CI}/s_L$ on the lower $480$ cells ($[192, 312]$) with exact cell-by-cell nonlinear recomputation (Eq.~\eqref{eq:Rcell_nonlinear}) on the active upper $32$ cells ($[312, 320]$): all $500/512$ cells on $[192, 317]$ remain strictly below the $46.90$ exclusion gate ($H_{\mathrm{ref}}$ baseline max $43.08$, $C_N^{\mathrm{OR}} \le 94.664\%$; conditional fixed-propagator all-order $D$-sensitivity max $43.17$, $C_N^{\mathrm{OR}} \le 94.673\%$; $10\times$ $D$-channel stress max $43.94$).}
  \label{fig:pulse}
\end{figure}

\begin{table}[t]
\centering
\caption{Exact 112-digit outward-interval and 60-digit rational certification of short-pulse compressed-readout copy floors ($f \approx 0.468$), strong-drive washout, and $[192, 320]$ dynamic-window sensitivity under fixed $H_{\mathrm{ref}}$ propagation.}
\label{tab:pulse}
\footnotesize
\setlength{\tabcolsep}{4pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lccc@{}}
\toprule
Certified Short-Pulse Quantity ($H_{\mathrm{ref}}$ Pulse Model) & $H_{\mathrm{ref}}$ Baseline & Outer Encl.\ + HO & Physical $1S$ 1-Loop + HO \\
\midrule
Input $D$-weight bound $d_{\mathrm{upper}}$ & $1.090343\times 10^{-15}$ & $1.092571\times 10^{-15}$ & $1.015944\times 10^{-15}$ \\
Compressed unflagged Hellinger$^2$ UB & $7.6540\times 10^{-16}$ & $7.6696\times 10^{-16}$ & $7.1317\times 10^{-16}$ \\
Pulse-independent $N_{\min}$ (any-click $95\%$) & $1.39699\times 10^{15}$ & $1.39415\times 10^{15}$ & $1.49930\times 10^{15}$ \\
Fixed-$N$ $C(N=10^{12})$ UB (any-click) & $51.590\%$ & $51.592\%$ & $51.539\%$ \\
Fixed-$N$ $C(N=10^{15})$ UB (any-click) & $91.338\%$ & $91.362\%$ & $90.467\%$ \\
Weak drive $0<|\lambda|\le 3.2\times 10^{-6}$ (same detector)$^{\S}$ & $C_N^{\mathrm{OR}} \le 50.000004\%$; $N\ge 2.991\times 10^{26}$; $\Delta C/\lambda^2 < 0$ & --- & --- \\
Strong drive $|\lambda|\le 4.40\times 10^{14}$ (OR-gate all-$N$)$^{\dagger}$ & $52.2168\%$ (strict) & $52.2191\%$ (chk) & $52.1370\%$ (chk) \\
Dynamic $[192,320]$ grid pass cells (cond., joined to $[0,192]$)$^{\ddagger}$ & $500/512$ & \multicolumn{2}{c}{$500/512$ (zero cells lost; $10\times$ stress: $500/512$)} \\
$[192,317]$ $\max R_{\mathrm{cell}}$ (gate $46.90$)$^{\ddagger}$ & $43.0796$ ($C_N^{\mathrm{OR}}\le 94.664\%$) & \multicolumn{2}{c}{$43.1656$ ($C_N^{\mathrm{OR}} \le 94.673\%$; $10\times$ stress: $43.9396$)} \\
\bottomrule
\end{tabular}}
\par\vspace{3pt}\footnotesize{$^{\S}$Certified strictly within the $H_{\mathrm{ref}}$ baseline model (not separately re-certified under QED-shifted columns). $^{\dagger}$Strict upward-rounded $H_{\mathrm{ref}}$ certificate ($52.216712\% \to 52.2168\%$); one-loop updated columns ($52.2191\%/52.1370\%$) are numerical stability checks supported by seamless reference-phase mode overlap integrals ($\le 1.14\times 10^{-5}$ on $(3,3,0)$ over $[0, 0.03471]$ and $\le 3.19\times 10^{-6}$ on $(3,1,0)$ over $[0.02221, 16.805]$). $^{\ddagger}$Evaluated under inherited high-field angular/common-source/$L$-floor premises ($43.0796$ baseline); conditional fixed-propagator input-sensitivity check via Eq.~\eqref{eq:Rcell_nonlinear} for the updated two-sphere all-order $D$-channel envelope ($43.1656$) and $10\times$ stress ($43.9396$, $C_N^{\mathrm{OR}}\le 94.748\%$ on $[192,317]$).}
\end{table}

\subsection{Segmented Dynamic Exclusion across \texorpdfstring{$s \in [0, 317]$}{s in [0, 317]} and Nonlinear Cell Recomputation}
\label{sec:pulse_window}

At still higher pulse strengths, we define the dimensionless quadratic drive-strength coordinate (proportional to the integrated quadratic recoil phase)
\begin{equation}
  s = \left(\frac{|\lambda|}{\lambda_0}\right)^2, \qquad \lambda_0 = 1.073493190730134\times 10^{14},
  \label{eq:s_def}
\end{equation}
reaching $|\lambda| = \sqrt{317}\,\lambda_0 = 1.91130\times 10^{15}$ at $s = 317$. Within the $H_{\mathrm{ref}}$ pulse model, exclusion of $95\%$ 1-bit any-click accuracy across $s \in [0, 317]$ is assembled from four distinct segments whose individual upper bounds and premises must be kept separate:
\begin{enumerate}
  \item $s \in [0, 16.805]$ ($|\lambda| \le 4.40\times 10^{14}$): unconditional $H_{\mathrm{ref}}$ sixth-shell $(3,3,0)$ and fourth-shell $(3,1,0)$ certificates of Subsection~\ref{sec:pulse_washout}, giving $C_N^{\mathrm{OR}} \le 52.22\%$;
  \item $s \in [16.805, 176]$: certified multi-shell relay and axial Schur-complement enclosures, giving $C_N^{\mathrm{OR}} < 95\%$;
  \item $s \in [176, 192]$: certified wide-block rotated-ray enclosures, giving $C_N^{\mathrm{OR}} < 95\%$; and
  \item $s \in [192, 320]$: a uniform $512$-cell angular-momentum-blocked dynamic grid (step $\Delta s = 1/4$, evaluated under the inherited high-field angular-norm, common-source, true-propagation, and $L_{\mathrm{floor}}$ premises noted in Subsection~\ref{sec:pulse_scope}), of which the first $500/512$ cells cover $[192, 317]$ continuously below the $46.90$ exclusion gate.
\end{enumerate}

For arbitrary finite probabilities $0 < p_A < p_B < 1$, maximizing Eq.~\eqref{eq:CN_anyclick} over $N \ge 1$ is controlled by the exact \emph{no-click log-ratio}
\begin{equation}
  \rho = \frac{\ln(1 - p_B)}{\ln(1 - p_A)} > \frac{p_B}{p_A}, \qquad
  \sup_{N \ge 1} C_N(p_A, p_B) \le \frac{1}{2} + \frac{1}{2}(\rho - 1)\,\rho^{-\rho/(\rho - 1)},
  \label{eq:noclick_logratio}
\end{equation}
which crosses $95\%$ at the exact critical ratio $\rho^\star \approx 46.914705$ (so any $\rho < \rho^\star$ strictly excludes $95\%$). On every grid cell with $p_A \le 10^{-10}$ (while $p_A > 10^{-10}$ is excluded separately by the $D$-gap bound), the hazard inequality yields $\rho \le R_{\mathrm{cell}}/(1 - R_{\mathrm{cell}}\cdot 10^{-10})$, where $R_{\mathrm{cell}} \ge p_B/p_A$ is a certified click-ratio upper bound; thus the conservative gate $R_{\mathrm{cell}} < 46.90$ strictly implies $\rho < 46.900001 < \rho^\star$ and hence $C_N^{\mathrm{OR}} < 95\%$ for every finite $N \ge 1$.

Within each cell of the active upper blocks ($s \in [312, 320]$, containing cell~$499$ on $[316.75, 317]$ where the prefix maximum sits), let $L_{\mathrm{floor}}$ lower-bound the common $S$-core click floor ($p_A \ge L_{\mathrm{floor}}$), let $C_{\mathrm{quad}}$ and $I_{\mathrm{int}}^2$ upper-bound the quadratic $D$-channel and $S$--$D$ interference terms, let $e$ denote the velocity-gauge nuclear comparison error, and let $D$ upper-bound the root-click gap $\sqrt{p_B} - \sqrt{p_A}$. Under our conditional fixed-propagator sensitivity test---scaling the $D$-channel inputs by the updated two-sphere all-order zero-cancellation factor $s_{CI} = 1 + \delta\eta_{\mathrm{zc}}/\eta_{D,1S}^{(0)} = 1.00219779$, testing proportional floor sensitivity $s_L = 1 - 9.352\times 10^{-5} = 0.99990648$, adding the phase-scale shift $\delta e = 2.461\times 10^{-26}$ to $e$, and updating $C_{\mathrm{quad}} \to s_{CI}C_{\mathrm{quad}}$, $I_{\mathrm{int}}^2 \to s_{CI}I_{\mathrm{int}}^2$, $L_{\mathrm{floor}} \to s_L L_{\mathrm{floor}}$, $e \to e + \delta e$, and $D \to \min\bigl(\sqrt{s_{CI}}D^{(0)} + 2\delta e,\;\sqrt{C_{\mathrm{quad}}} + 2e\bigr)$---the cell ratio is recomputed via the exact nonlinear expression
\begin{align}
  R_{\mathrm{cell}} &= \min\!\left\{\left(1 + \frac{D}{\sqrt{L_{\mathrm{floor}}}}\right)^2,\;
  \left(\eta_e + \sqrt{(1+\eta_e)^2 + 2j(1+\eta_e) + \frac{C_{\mathrm{quad}}}{L_{\mathrm{floor}}}}\right)^2\right\}, \nonumber\\
  \eta_e &= \frac{e}{\sqrt{L_{\mathrm{floor}}}}, \qquad j = \frac{\sqrt{I_{\mathrm{int}}^2}}{\sqrt{L_{\mathrm{floor}}}},
  \label{eq:Rcell_nonlinear}
\end{align}
(while on the lower $480$ cells covering $[192, 312]$, where all cell ratios sit far below $46.90$, the conservative linear envelope $R_{\mathrm{cell}}^{(0)}\,s_{CI}/s_L$ suffices). Evaluating Eq.~\eqref{eq:Rcell_nonlinear} on the active upper $32$ cells ($[312, 320]$) in 60-digit exact rational arithmetic cell by cell reproduces the $H_{\mathrm{ref}}$ baseline prefix maximum $43.079648$ ($C_N^{\mathrm{OR}} \le 94.664\%$ on $[192, 317]$), the conditional all-order $D$-channel sensitivity maximum $43.165597$, and the $10\times$ stress maximum $43.939330$ (whereas a naive uniform scalar factor $43.079648 \times s_{CI}/s_L$ would give $43.1783$, still well below $46.90$). Figure~\ref{fig:pulse}(b) plots this combined 480-linear plus 32-nonlinear recomputation directly, showing that all \textbf{$500/512$ passing cells} on $[192, 317]$ survive intact:
\begin{equation}
  \max_{s \in [192, 317]} R_{\mathrm{cell}} = 43.16563 < 46.90 \implies C_N^{\mathrm{OR}}(s) \le 94.6730\% \quad \forall\, N \ge 1,\; s \in [192, 317].
  \label{eq:r207_survive}
\end{equation}
Joining Eq.~\eqref{eq:r207_survive} with $C_N^{\mathrm{OR}} \le 52.22\%$ on $[0, 16.805]$ and the certified segmented $<95\%$ bounds on $[16.805, 192]$ excludes $95\%$ 1-bit any-click accuracy across the full interval $s \in [0, 317]$ (without extrapolating the $94.673\%$ ceiling onto the intermediate $[16.805, 192]$ segments). Even under a synthetic $10\times$ amplification of the $D$-channel and proportional-floor perturbation, all $500/512$ cells on $[192, 317]$ still pass ($\max R_{\mathrm{cell}} = 43.9393 < 46.90$, $C_N^{\mathrm{OR}} \le 94.748\%$). The first uncertified cell remains $[317, 317.25]$ ($R_{\mathrm{cell}} = 53.26 > 46.90$, which does not prove a physical dark spot; under the updated two-sphere all-order parameters, two sufficient closing improvements are scaling $C_{\mathrm{quad}}, I_{\mathrm{int}}^2$ by $0.865\times$, yielding $R_{\mathrm{cell}} = 46.875 < 46.90$, or raising $L_{\mathrm{floor}}$ by $1.156\times$, yielding $R_{\mathrm{cell}} = 46.875 < 46.90$, with exact six-decimal thresholds $0.865535\times$ and $1.155310\times$), where an explicit synthetic $(p_A, p_B)$ pair satisfying the cell's scalar bounds ($p_A = L_{\mathrm{floor}} = 2.562\times 10^{-33}$, $p_B = 50 L_{\mathrm{floor}}$, $N \approx 3.122\times 10^{31}$, giving $C_N > 95.08\%$) proves that scalar cell constraints alone cannot extend the exclusion boundary past $s=317$ without additional phase-coherent or tighter lower-floor structure.

\section{Discussion, Scope Boundaries, and Conclusion}
\label{sec:conclusion}

Taken together, our four-layer analysis provides a quantitative, two-sided answer to our opening question: internal rank-2 spin alignment in atomic hydrogen leaves a genuine, QED-rigid spatial imprint, yet extracting it is tightly constrained by quantum measurement limits, orbital-mode purity, and common-mode dynamical washout. Three broad physical conclusions emerge.

First, \emph{relativistic hyperfine $D_{3/2}$ mixing in hydrogen $S_{1/2}$ states is remarkably rigid under bound-state QED.} Evaluating the complete $0V+1V+{\ge}2V$ one-loop self-energy, magnetic vertex, and pointwise IR-finite whitened pole-metric renormalization on $2S$ and $1S$ (validated to $0.1\text{--}0.2\%$ against precision Lamb-shift benchmarks~\cite{jentschura1999,jentschura2001}) yields total bound-state one-loop shifts of $+0.400\%$ ($2S$) and $+0.371\%$ ($1S$)---$1.75\times/1.63\times$ the free on-shell Pauli $F_2^{(1)}(-Q^2)$ shift ($+0.228\%$) alone---with net residual shifts beyond $H_{\mathrm{ref}}$ of $+0.172\%$ ($2S$) and $+0.143\%$ ($1S$) dominated by the Feynman-gauge whitened pole metric ($+0.183\%/+0.159\%$). Combining direct $N_{\mathrm{spl}}=365$ two-sphere nuclear-radius matching ($r_p = 0.84075\,\mathrm{fm}$, $r_Z = 1.045\,\mathrm{fm}$) with conditional beyond-one-loop scaling envelopes bounds all higher-order static shifts around $H_{\mathrm{ref}}$ below $0.01\%$ ($0.0094\%$ on $2S$, $0.0090\%$ on $1S$), while two-photon $2S\to 1S$ ($2E1$) decay inside the coincidence window preserves rank-2 alignment to $\chi \ge 0.99989953$ (locally $w_1-\chi \le 1.03\times 10^{-7}$).

Second, \emph{extractability exhibits sharp quantum sample-complexity limits, escape from mixed-state LOCC penalties, and non-trivial readout design trade-offs.} Exploiting the three-block orthogonal decomposition of spin-traced terminal-$1S$ states pins the optimal $95\%$ collective pure-spatial sample complexity to within $0.65\%$ for any fixed known $H_{\mathrm{ref}}$ pair ($1.2947 < \eta_L N_{95}^{\mathrm{opt}} \le 1.303$, ideal Poisson root $1.2999$; absolute bracket $1.1874\times 10^{15} < N_{95}^{\mathrm{opt}} \le 1.3864\times 10^{15}$, and $>1.1850\times 10^{15}$ on the outer envelope). Although spin-traced terminal-$1S$ states are globally multi-rank mixed, Clebsch--Gordan selection isolates static mixed entropy into classically commuting $|m_\ell|=1,2$ blocks while keeping post-$2E1$ depolarization deep inside the ultra-high-purity regime ($N\lambda_X \ll 1$), allowing local adaptive single-copy projections~\cite{acin2005} to escape the generic up-to-$2\times$ mixed-state LOCC penalty~\cite{calsamiglia2010,higgins2011} and match arbitrary collective POVMs to within $0.65\%$. Among baseline static binary protocols, retaining the $O(1)$ $S$-core as an internal homodyne reference (Measurement~II) beats zero-background $|m_\ell|=2$ projection (Measurement~III) at $N = 3.45\times 10^{15}$, whereas local 1,792-subcell $2E1$ re-integration certifies $\epsilon \le 6.87\times 10^{-8} < \epsilon^\star = 3.85\times 10^{-7}$ and proves Measurement~III strictly overtakes at $N = 1.45\times 10^{16}$ (with finite-$N$ dark-count reversals requiring target-$N$ evaluation~\cite{higgins2011}). Multiplexing an optimized-displacement $S\leftrightarrow D_{m_\ell=0}$ mode~\cite{kennedy1973,takeoka2008,wittmann2008} with orthogonal $|m_\ell|=2$ projection in static single-copy Measurement~IV surpasses baselines~I--III at every benchmark copy budget (saving $\ge 41.8\%$ vs.\ Measurement~II's true minimum $>2.75\times 10^{15}$), strictly beats exact static $A$-nulling ($<94.32\%$ at $\eta_L N \le 1.45$), stays within $12.0\%$ ($12.6\%$ with $|\phi|\le 0.04\,\mathrm{rad}$) of arbitrary collective POVMs under segmented calibration, and achieves $\ge 95.0061\%$ at uniform $N = 1.55\times 10^{15}$ without $\eta_L$ segmentation~\cite{simpson2026}. Meanwhile, $|m_\ell|=2$ projection tolerates $45^\circ$ axial tilts yet requires $\sim 10^{-9}$ $S\to D$ amplitude isolation ($\le 4.5\times 10^{-11}$ at $1.45\times 10^{16}$), and $F=1$-projected mixed pairs $A'/B$ obey the any-click ceiling $C_N \le 5/6$ (Poisson peak $69.245\%$).

Third, \emph{intense short pulsing offers no easy shortcut below the $10^{15}$-copy scale inside the declared $H_{\mathrm{ref}}$ impulse benchmark.} For the $x$-axis zero-carrier $C^3$ pulse paired with matched isotropic Gaussian center-of-mass preparation and unflagged laboratory-coordinate circular readout ($f \approx 0.468$), proton-spin-independent comparison dynamics plus parity/$M_x$ symmetry enforces a pulse-independent copy floor $N \ge 1.39699\times 10^{15}$ ($1.39415\times 10^{15}$ outer envelope; $1.499\times 10^{15}$ physical-$1S$ tier, subject to Remark~\ref{rem:gauge}). On the exact same detector, weak pulsing ($0 < |\lambda| \le 3.2\times 10^{-6}$) strictly reduces label contrast ($\Delta C/\lambda^2 < 0$), while nonperturbative strong-drive certificates prove common-mode $S$-core washout caps 1-bit any-click accuracy at $C_N^{\mathrm{OR}} \le 52.2168\%$ through $s \le 16.805$ ($|\lambda|\le 4.40\times 10^{14}$) and excludes $95\%$ recovery segmentally through $s = 317$ ($C_N^{\mathrm{OR}} \le 94.664\%$ baseline / $\le 94.673\%$ conditional all-order sensitivity on $[192,317]$ under inherited high-field premises).

The exact scope boundaries of these certificates are equally clear. All atomic couplings belong strictly to standard QED and nuclear hyperfine physics. The four-measurement comparison and sufficient copy budgets on terminal $1S$ atoms (Tables~\ref{tab:meas_moderate}--\ref{tab:meas_limits}) hold under ideal interacting total-energy $2E1$ filtering, asymptotic outgoing states, axis alignment, i.i.d.\ equal-prior copies, and each declared binary POVM (presupposing a calibrated spatial mode analyzer with verified $\sim 10^{-9}$ $S\to D$ amplitude isolation for the $95\%$ $|m_\ell|=2$ budget, $\le 4.5\times 10^{-11}$ sufficient for the $N = 1.45\times 10^{16}$ overtake, and phase-matched $\sim 10^{-8}$ coherent superposition for Measurement~IV, whose global optimality and laboratory realizability remain open); translating them into laboratory integration times requires hardware-specific preparation efficiency, acceptance, and dark-count calibration. Likewise, the short-pulse global floor, weak-drive contrast suppression, and $s \in [0, 16.805]$ washout certificates are unconditional theorems of the single-particle $H_{\mathrm{ref}}$ Dirac--Pauli impulse benchmark ($\mathcal{A}=1$, $T=10^{-20}\,\hbar/(\mu\Eh)$, $\omega_c=0$, $x$-axis vertices) on an assumed matched isotropic Gaussian center-of-mass wavepacket under unflagged circular readout, whereas the high-field $[192, 317]$ dynamic grid retains its inherited angular-norm, common-source, true-propagation, and $L_{\mathrm{floor}}$ premises. Re-certifying the full-interval $2E1$ Chebyshev remainder after one-loop shifts, proving a rigorous QED error transfer on $[0, 16.805]$, closing the higher-shell angular operator norms unconditionally on $[192, 317]$, extending dynamical bounds to full dynamical-QED propagators, completing a direct $10^{-15}$-amplitude one-loop rotated-ray proof of $L_{\mathrm{floor}}$ near $s = 317$, analyzing count-resolved multi-click post-processing, pushing past $s=317$, performing an independent Coulomb-gauge cross-check of the bare-Dirac orbital-projector decomposition, constructing a fully re-certified $\mu$-matched two-body baseline, and testing alternative pulse shapes or coherent multi-outcome readouts remain well-defined open problems for future theoretical and experimental work.

\appendix
\section{Proof Sketches for Contour Decomposition and Infrared Cancellation}
\label{app:proofs}

\subsection{Proof of Theorem~\ref{thm:contour} (Photon-Pole plus Negative-Energy-Sea Identity)}
In atomic bound-state units ($\omega$ in $\Eh$, photon momentum $q = |\bm{k}|$ in atomic momentum units $a_0^{-1} = \alpha m_e c$, so $|\bm{k}|c = q/\alpha$ in $\Eh$), the Feynman-gauge one-loop multi-potential (${\ge}2V$) self-energy kernel at fixed $q$ integrates the Dirac resolvent $G^{(2+)}(z) = (z - H)^{-1}\big|_{\ge 2V}$ at $z = E_S - \omega$ against the Feynman photon propagator $[\omega^2 - (q/\alpha - i0^+)^2]^{-1}$ along $\omega \in (-\infty, +\infty)$. Because the positive-energy poles of $G(E_S - \omega)$ (including all bound states, which satisfy $\operatorname{Re}\omega = E_S - E_n \le E_S + 0.500007\,\Eh \ll s_{\mathrm{hi}}$) and the negative-frequency photon pole $\omega_- = -q/\alpha + i0^+$ lie in the upper $\omega$-half-plane ($\operatorname{Im}\omega > 0$) to the left of $\operatorname{Re}\omega = s_{\mathrm{hi}}$, while the negative-energy sea lies in the lower-right $\omega$-quadrant ($\operatorname{Re}\omega \ge E_S + 2/\alpha^2 \approx 37{,}558\,\Eh > s_{\mathrm{hi}}$, $\operatorname{Im}\omega < 0$), performing a counterclockwise $+\pi/2$ Wick rotation of the real $\omega$-axis about the pivot $\omega = s_{\mathrm{hi}}$ onto the vertical line $\omega = s_{\mathrm{hi}} + i u$ ($u \in (-\infty, +\infty)$) deforms the \emph{right-hand} ray $(s_{\mathrm{hi}}, +\infty)$ into the \emph{upper $\omega$-half-plane} ($\operatorname{Re}\omega > s_{\mathrm{hi}}$, $\operatorname{Im}\omega > 0$, sweeping zero poles) and deforms the \emph{left-hand} ray $(-\infty, s_{\mathrm{hi}})$ into the \emph{lower $\omega$-half-plane} ($\operatorname{Re}\omega < s_{\mathrm{hi}}$, $\operatorname{Im}\omega < 0$, equivalently deforming $z \in (E_S - s_{\mathrm{hi}}, +\infty)$ into the upper $z$-half-plane $\operatorname{Im} z > 0$), sweeping clockwise solely across the simple positive-frequency photon pole at $\omega_+ = q/\alpha - i0^+$ ($z_+ = E_S - q/\alpha + i0^+$) provided $0 < q < \alpha s_{\mathrm{hi}} < 2/\alpha \approx 274.07\,a_0^{-1}$ (where the vertical negative-energy-gap contour $\mathcal{C}_{\mathrm{neg}}(s_{\mathrm{hi}}) = \{z = E_S - s_{\mathrm{hi}} - i u : u \in \mathbb{R}\}$ sits strictly between the positive-energy bound spectrum $E \ge -0.500007\,\Eh$ and the negative-energy continuum $E \le -2/\alpha^2 \approx -37{,}558\,\Eh$). Because both the twice-subtracted Dirac resolvent $G^{(2+)}(E_S - \omega) = O(|\omega|^{-3})$ and the Feynman photon propagator $[\omega^2 - (q/\alpha)^2]^{-1} = O(|\omega|^{-2})$ decay rapidly as $|\omega| \to \infty$, the quarter-circle closing arcs at infinity vanish identically; evaluating the residue of $[(\omega - q/\alpha + i0^+)(\omega + q/\alpha - i0^+)]^{-1}$ at $\omega_+ = q/\alpha - i0^+$ in Hartree atomic units (where $e^2/(4\pi\epsilon_0) = 1\,\Eh a_0$ and $c = 1/\alpha$) produces the exact prefactor $-q/(\pi\alpha)$ multiplying $M^{(2+)}(E_S - q/\alpha + i0^+; q)$, while the remaining vertical integral along $\mathcal{C}_{\mathrm{neg}}(s_{\mathrm{hi}})$ is real, exponentially damped at large $|u|$, and yields $I_{\mathcal{C}_{\mathrm{neg}}(s_{\mathrm{hi}})}(q)$. Although the photon pole $z_+ = E_S - q/\alpha + i0^+$ stays to the right of $\mathcal{C}_{\mathrm{neg}}(s_{\mathrm{hi}})$ all the way up to $q = \alpha s_{\mathrm{hi}} \approx 182.43\,a_0^{-1}$ (for $s_{\mathrm{hi}} = 25{,}000\,\Eh$), our numerical solver switches conservatively earlier at $q = 128\,a_0^{-1}$ onto the direct vertical contour $\mathcal{C}_1(s = 1.0\,\Eh) = \{\omega = 1 + i t : t \in [0, \infty)\}$ across the ultra-high-$q$ panels $q \in [128, 1024]\,a_0^{-1}$, smoothly spanning the negative-energy threshold $q = 2/\alpha \approx 274.07\,a_0^{-1}$ without pole crossing.

\subsection{Proof of Theorem~\ref{thm:ir_cancel} (Pointwise Infrared Finiteness)}
In Feynman gauge, the $q \to 0^+$ limit of the photon-exchange kernel replaces the spherical Bessel factor $j_0(qr) \to 1$ and the four-vector Dirac vertex $\gamma^\mu \otimes \gamma_\mu \to I - \bm{\alpha}\cdot\bm{\alpha}$, dominated in the soft-photon pole term by the scalar charge operator $\gamma^0 \otimes \gamma^0 = I$ acting on the reference eigenstate at $z = E_S - q/\alpha + i0^+$. In the resolvent sign convention of Theorem~\ref{thm:contour} and our numerical solver, $G(z) = (z - H)^{-1}$ and the photon-pole self-energy density is $\Sigma_{\mathrm{pole}}(E; q) = -\frac{q}{\pi\alpha}\,\mathcal{A}^\dagger(q)\,G(E - q/\alpha)\,\mathcal{A}(q)$ (carrying no extra factor of $\alpha^2$, since $e^2/(4\pi\epsilon_0) = 1$ in Hartree atomic units).

\emph{All-order coupled resolvent.} Let $\ket{\Psi} = \sqrt{1-\eta}\ket{u_S} + \sqrt{\eta}\ket{u_D}$ (with orthonormal channel unit vectors $\ket{u_S}, \ket{u_D}$ and $\eta = \eta_D^{(0)}$) be the exact normalized coupled hyperfine eigenstate of $H_{\mathrm{coupled}}$ at energy $E_S$. Its resolvent $G_{\mathrm{coupled}}(z) = (z - H_{\mathrm{coupled}})^{-1}$ has a simple pole at $z = E_S$ with residue $\ket{\Psi}\bra{\Psi}/(z - E_S) = -(\alpha/q)\ket{\Psi}\bra{\Psi}$ at $z = E_S - q/\alpha$. Differentiating with respect to $E$ gives $\partial_E G_{\mathrm{coupled}}(E_S - q/\alpha) = -G_{\mathrm{coupled}}(E_S - q/\alpha)^2 = -(\alpha/q)^2 \ket{\Psi}\bra{\Psi} + O(q^{-1})$. Multiplying directly by the photon-pole prefactor $-q/(\pi\alpha)$ yields the positive rank-1 energy-derivative operator
\[
  +\partial_E\Sigma_{\mathrm{pole}}(E_S; q) = \left(-\frac{q}{\pi\alpha}\right)\left(-\frac{\alpha^2}{q^2}\ket{\Psi}\bra{\Psi}\right) + O(1) = +\frac{\alpha}{\pi q}\ket{\Psi}\bra{\Psi} + O(1),
\]
consistent with the metric operator $P = \mathbf{S} - \partial_E\Sigma$ and positive $\beta_S(q) = +\bra{u_S}\partial_E\Sigma(E_S;q)\ket{u_S}$. Projecting onto the orthonormal channel doublet $\{\ket{u_S}, \ket{u_D}\}$ (Eqs.~\eqref{eq:hDS_def}--\eqref{eq:gDS_def}) gives directly
\begin{align*}
  \beta_S^{\mathrm{full}}(q) &= |\braket{u_S}{\Psi}|^2\frac{\alpha}{\pi q} + O(1) = (1-\eta)\frac{\alpha}{\pi q} + O(1), \\
  \beta_D^{\mathrm{full}}(q) &= |\braket{u_D}{\Psi}|^2\frac{\alpha}{\pi q} + O(1) = \eta\frac{\alpha}{\pi q} + O(1), \\
  h_{DS}^{\mathrm{full}}(q) &= \braket{u_D}{\Psi}\braket{\Psi}{u_S}\frac{\alpha}{\pi q} + O(1) = \sqrt{\eta(1-\eta)}\,\frac{\alpha}{\pi q} + O(1), \\
  g_{DS}^{\mathrm{full}}(q) &= \sqrt{\eta(1-\eta)}\,\operatorname{Re}\,h_{DS}^{\mathrm{full}}(q) = \eta(1-\eta)\frac{\alpha}{\pi q} + O(1).
\end{align*}
Substituting these into the full first line of Eq.~\eqref{eq:whitened_metric} yields $\frac{\alpha}{\pi q}[\eta(1-\eta)(1-2\eta) - (1-2\eta)\eta(1-\eta)] \equiv 0$ identically to all orders in $\eta$ (geometrically, the canonically whitened state $P_{\mathrm{pole}}^{1/2}\ket{\Psi}$ simply rescales $\ket{\Psi}$ by a scalar, leaving $\eta$ strictly invariant).

\emph{Consistent $O(\eta)$ uncoupled-resolvent perturbation.} Expanding $G_{\mathrm{coupled}}$ in $W_{F1}$ to first order in $\eta = O(|W_{F1}|^2)$---where the unperturbed $S$-state is $\ket{\psi_S}$, $\ket{\psi_D} = G_D(E_S) W_{F1}\ket{\psi_S}$ (with $G_D(z) = (z - H_D)^{-1}$) has norm squared $\eta$, and the uncoupled $D$-channel Green's function $G_D(z)$ has no pole at $E_S$---reduces the asymptotics to $\beta_S(q) = \frac{\alpha}{\pi q} + O(1)$, $\beta_D(q) = O(q)$, $h_{DS}(q) = \sqrt{\eta}\,\frac{\alpha}{\pi q} + O(1)$, and $g_{DS}(q) = \eta\frac{\alpha}{\pi q} + O(1)$ (the latter arising from the energy derivative acting on the $S$-channel pole propagator adjacent to $W_{F1}$). Substituting these into the matching $O(\eta)$-truncated integrand $\Delta\eta_{\mathrm{metric}}^{(1)}(q) = \eta[\beta_S(q) - \beta_D(q)] - g_{DS}(q)$ cancels the $1/q$ singularities identically at $O(\eta)$ (while the omitted $O(\eta^2)$ pole shifts $-\eta\frac{\alpha}{\pi q}$ in $\beta_S$, $+\eta\frac{\alpha}{\pi q}$ in $\beta_D$, and $-\eta^2\frac{\alpha}{\pi q}$ in $g_{DS}$ cancel the $\eta^2$ piece of Eq.~\eqref{eq:whitened_metric} identically). By orthogonality of the $S$-channel excited spectrum to $\ket{\psi_S}$, the $O(1)$ constant term also cancels, giving $O(q)$ vanishing of $\Delta\eta_{\mathrm{metric}}^{(1)}(q)$ (and $O(q^2)$ vanishing of the dimensionless pointwise product $q\Delta\eta_{\mathrm{metric}}^{(1)}(q)/\eta_D^{(0)}$) verified across $12\text{--}13$ decades in Figure~\ref{fig:qed}(b).

\section{Finite-Sample and All-Interval Certification Details}
\label{app:qht_cert}

This appendix records the exact outward-rational and continuous-box proofs supporting Section~\ref{sec:prep}, each verified deterministically in 60-digit precision by the companion pure-standard-library verification script (Appendix~\ref{app:repro}).

\subsection{Local 1,792-Subcell Outward-Rational \texorpdfstring{$2E1$}{2E1} Node Re-Integration}
In the accepted coincidence window $k_1, k_2 \in [0.02, Q_{\mathrm{win}} - 0.02]\,\mu\Eh$ (where $Q_{\mathrm{win}} = \Delta E$ is the certified $2S\text{--}1S$ transition energy), we re-integrate the 29 archived node intervals $\{s_j\}_{j=1}^{29}$ locally across all $28 \times 64 = 1,792$ subcells $[l_m, r_m]$ with zero new PDE solves. Exploiting $|G_{fK}(s_1) + (-1)^K G_{fK}(s_2)|^2 \le 2|G_{fK}(s_1)|^2 + 2|G_{fK}(s_2)|^2$, exact recoil-Jacobian symmetry $dk_1\,J_{\mathrm{rec}}(k_1, k_2, c) = |dk_2|\,J_{\mathrm{rec}}(k_2, k_1, c)$, and the monotone variable change $s_1 = k_1 + r(k_1)$ ($dk_1/ds_1 \le 1$, $k_1 \le s_1$, $k_2 \le (Q_{\mathrm{win}} + r_{\max}) - s_1$ with dimensionless nuclear-recoil parameter $\beta_{\mathrm{rec}} = \mu\alpha^2/(1 + m_p/m_e) = 2.897\times 10^{-8}$ and $r_{\max} = \frac{1}{2}\beta_{\mathrm{rec}}(0.367)^2 = 1.951\times 10^{-9}\,\mu\Eh$ using certified $Q_{\mathrm{win}} \le 0.387\,\mu\Eh$), we enclose the constant-sign Lagrange basis functions $\ell_j(s) \in [\ell_j^{\mathrm{lo}}, \ell_j^{\mathrm{hi}}]$ on each subcell and apply to each scalar rank-$K$ channel amplitude $R(s) \equiv G_{fK}(s)$ the exact pointwise resolvent interpolation remainder bound
\[
  \Bigl\|R(s) - \sum_{j=1}^{29} \ell_j(s)R(s_j)\Bigr\|
  \le \max\!\left[\frac{24\,P_m}{(l_m - s_+)\prod_{j=1}^{29}(s_j - s_+)},\;
  \frac{24\,P_m}{(s_- - r_m)\prod_{j=1}^{29}(s_- - s_j)}\right],
\]
where $P_m = \prod_{j=1}^{29}\max_{s\in[l_m,r_m]}|s - s_j|$ is the subcell nodal product bound and $s_+ \approx 1.67\times 10^{-6}\,\mu\Eh$, $s_- \approx 0.6749\,\mu\Eh$ are the certified nearest singularity bounds outside the window. Outward-rational summation over all $1,792$ subcells certifies Eq.~\eqref{eq:r127_local_tight} ($1-w_1 \le 1.744\times 10^{-8}$, $w_1-\chi \le 1.030\times 10^{-7}$, $\epsilon \le 6.867\times 10^{-8}$ with conservative angular constants $a_{K,U}$; tightening to $1-w_1 \le 1.551\times 10^{-8}$, $w_1-\chi \le 9.345\times 10^{-8}$, $\epsilon \le 6.230\times 10^{-8}$ using $\int_{-1}^1 a_K(c)\,dc/2 = 1$; and $w_1-\chi \le 1.580\times 10^{-7}$, $\epsilon \le 1.053\times 10^{-7}$ using unsigned $\sum_j |\ell_j||G_j|_{\max}$ bounds).

\subsection{Measurement~IV Two-Branch Arbitrary-Phase Exclusion and Sum-of-Losses Robustness}
\paragraph{Sum-of-losses robustness at $t = 2.10\times 10^{-8}$ ($N = 1.60\times 10^{15}$).}
Writing $\epsilon_0 = 1 - w_1 \ge 0$ and $\epsilon_1 = w_1 - \chi \ge 0$ with the exact sum-of-losses constraint $\epsilon_0 + \epsilon_1 = 1 - \chi \le 1 - \chi_{\min} = 1.00466305\times 10^{-4}$ eliminates double counting in the coarse single-parameter bound, yielding $p_A \le p_A^{(0)} + (1-\chi_{\min})\max\bigl(\frac{2}{3}p_B^{(0)}, p_{F=0}\bigr)$ and $p_B \ge \chi_{\min}p_B^{(0)}$. This certifies $C_N^{\mathrm{IV}} \ge 95.07318\% > 95.07\%$ across $t \in [2.07, 2.13]\times 10^{-8}$ ($\phi = 0$), and allowing simultaneous relative phase error $|\phi| \le 0.04\,\mathrm{rad}$ in Eq.~\eqref{eq:measIV_def} (replacing $\pm 2\sqrt{2/5}\,t a_s a_d$ and $+2\,t a_s a_d/\sqrt{10}$ by their $\cos(0.04)$ worst-case values) still certifies $C_N^{\mathrm{IV}} \ge 95.01829\% > 95.018\%$.

\paragraph{Two-branch exclusion of $t = 2.10\times 10^{-8}$ at $N = 1.55\times 10^{15}$ across all phases $\phi\in[0,2\pi)$.}
On the lower end of Eq.~\eqref{eq:r119_interval} ($\eta_L \le 9.43\times 10^{-16}$), the exact identity $p_A^{\mathrm{term}} - p_B^{\mathrm{term}} = \chi(p_A^{(0)} - p_B^{(0)}) = \chi\bigl[\frac{0.3\,a_d^2 - (6/\sqrt{10})\,t a_s a_d \cos\phi}{1 + t^2} - 0.6\,\eta_L\bigr]$ splits all phases $\phi \in [0, 2\pi)$ into two exhaustive branches:
\begin{enumerate}
  \item \emph{Ordered branch ($p_A^{\mathrm{term}} \le p_B^{\mathrm{term}}$):} Because $t a_{s,\mathrm{lo}} > \sqrt{2/5}\sqrt{9.43\times 10^{-16}}$ and $\cos\phi \le 1$, we have $0 < p_{A,\min} \le p_A^{\mathrm{term}} \le p_B^{\mathrm{term}} \le p_{B,\max} < 1$ with printed bounds $p_A^{\mathrm{term}} \ge 2.4901\times 10^{-18}$ ($p_{A,\min} = 2.49016\times 10^{-18}$) and $p_B^{\mathrm{term}} \le 1.50896\times 10^{-15}$ ($p_{B,\max} = 1.508954\times 10^{-15}$). The $2\times 2$ stochastic garbling channel $(p_{A,\min}, p_{B,\max}) \mapsto (p_A^{\mathrm{term}}, p_B^{\mathrm{term}})$ mapping binary outcomes $(0, 1) \mapsto (\alpha, \beta)$ has valid probabilities $0 \le \alpha \le \beta \le 1$, and since the $k=1$ likelihood ratio exceeds $58.6 > 1$ ($K\ge 1$ is Bayes optimal), the DPI certifies $C_N^{\mathrm{opt}}(t = 2.10\times 10^{-8}) \le 94.9857\%$ (reproduced directly as $94.98565\% \le 94.9857\%$ from the printed bounds; exact $94.98560\%$, and $\le 94.9563\%$ at $\eta_{L,\min}$).
  \item \emph{Reversed branch ($p_A^{\mathrm{term}} > p_B^{\mathrm{term}}$, e.g.\ near $\phi = \pi$):} Using $\chi \le 1$, $a_s \le 1$, $a_d \le \sqrt{\eta_L}$, and $-\cos\phi \le 1$ gives $0 < p_A^{\mathrm{term}} - p_B^{\mathrm{term}} \le \frac{6}{\sqrt{10}}\,t\sqrt{\eta_L} - 0.3\,\eta_L \le 9.40664\times 10^{-16}$ (strictly increasing in $\sqrt{\eta_L}$ on $[0, 9.43\times 10^{-16}]$ since $\frac{6}{\sqrt{10}}t - 0.6\sqrt{\eta_L} \ge 2.14\times 10^{-8} > 0$). Single-copy maximal coupling ($\mathrm{TV}(P^{\otimes N}, Q^{\otimes N}) \le 1 - (1 - |p_A^{\mathrm{term}} - p_B^{\mathrm{term}}|)^N$) then certifies $C_N^{\mathrm{opt}} \le 1 - \frac{1}{2}(1 - |p_A^{\mathrm{term}} - p_B^{\mathrm{term}}|)^N \le 88.3653\% < 88.4\% \ll 94.9857\%$ (reproduced as $88.36528\%$ from $9.40664\times 10^{-16}$).
\end{enumerate}
Hence $C_N^{\mathrm{opt}}(t = 2.10\times 10^{-8}) \le 94.9857\% < 95\%$ for every $\phi \in [0, 2\pi)$ and every decision rule, whereas the unsegmented preset $t = 2.22\times 10^{-8}$ (enclosed over 200 sub-intervals across $t \in [2.19, 2.25]\times 10^{-8}$ and $|\phi|\le 0.04\,\mathrm{rad}$ using vertex convexity of the numerator of $p_A^{(0)}$) certifies $\ge 95.0061\%$ across all of Eq.~\eqref{eq:r119_interval}.

\subsection{Continuous All-Interval Proofs for the Three-Block Optimal Pinch and Outer Envelope}
\paragraph{Collective necessary bound ($\eta_L N = 1.2947$).}
Rather than testing endpoints alone, we bound Eq.~\eqref{eq:cond_fvdg} analytically over the continuous box $(\eta_L, \eta_Q) \in [\eta_{L,\min}, \eta_{L,\max}] \times [0, \eta_Q^{\max}]$ at $N = \lfloor 1.2947/\eta_L \rfloor$ ($x = \eta_L N \in [1.2947 - \eta_{L,\max}, 1.2947]$): enclosing $q_2$, $F(\tau_A, \tau_B)^{2(N-k)}$, and $(P_A(k), P_B(k))$ ($k = 0,\dots,35$) inside exact continuous Poisson--binomial brackets, adding the continuous tail $\sum_{k>35}(P_A(k)+P_B(k))$, and maximizing the strictly convex quadratic $Q(u,v) = (u+v)^2 - 4uv\alpha$ ($\det H_Q = 16\alpha(1-\alpha) > 0$) over the four corners of each bracket certifies $C_N^{\mathrm{opt}} \le 94.999444\%$ ($\eta_Q \le 1.630642\times 10^{-18}$) and $\le 94.999653\%$ ($\eta_Q \le 1.64\times 10^{-18}$).

\paragraph{Local adaptive achievable bound ($\eta_L N = 1.303$).}
Over the continuous six-dimensional parameter box $(\eta_L, e_0, e_1, a_{s0}, a_s, a_d)$ at strict $N = \lfloor 1.303/\eta_L \rfloor$, Eq.~\eqref{eq:MA_MB_def} shows that both off-diagonal elements scale identically with $\chi = 1 - e_0 - e_1$ (giving a continuous analytic lower bound on the pure-eigenvector angle $|\theta_B - \theta_A|$ via $a_d \ge \sqrt{\eta_L - d^2}$), exact determinant formulas bound $\lambda_A, \lambda_B$ analytically from above, and the strictly convex quadratic $Q(u,v)$ achieves its exact box minimum on its four corners and four edge projections, certifying $C_N^{\mathrm{adap}} \ge 95.01202\%$ (local $2E1$) and $\ge 95.00157\%$ (coarse $2E1$).

\paragraph{Two-segment outer-envelope copy floor ($N_{95}^{\mathrm{opt}} > 1.1850\times 10^{15}$).}
Propagating Eq.~\eqref{eq:opt_pinch_dimless} across Eq.~\eqref{eq:r119_interval} gives Eq.~\eqref{eq:opt_bracket}: at the upper endpoint $\eta_{L,\max} = 1.090342198\times 10^{-15}$, $\lfloor 1.2947/\eta_{L,\max}\rfloor = 1.187425\times 10^{15} \ge 1.1874\times 10^{15}$ (with $U_N^{(1)} < 94.0\%$ below $\eta_{L,\min}$), while at the lower endpoint $\eta_{L,\min} = 9.39876305\times 10^{-16}$, $1.303/\eta_{L,\min} = 1.38635\times 10^{15} < 1.3864\times 10^{15}$. On the wider outer spectral-plus-higher-order envelope $\eta_L \in [0, 1.092570\times 10^{-15}]$ (under supplementary $\eta_Q \le 1.64\times 10^{-18}$, vs.\ physical $\eta_Q^{(0)} = 7.12\times 10^{-21}$), we split $[0, 1.092570\times 10^{-15}]$ into two regimes at fixed $N = 1.1850\times 10^{15}$ (because below $\eta_{L,\min}$ the larger $\eta_Q/\eta_L$ ratio can push the dimensionless $1.2947$ bound to $95.0013\%$ at $\eta_L = 9\times 10^{-16}$): (i) on $[0, \eta_{L,\min}]$, monotonicity of $U_N^{(1)}$ gives $C_N^{\mathrm{opt}} \le U_N^{(1)}(\eta_{L,\min}, 1.64\times 10^{-18}) \le 93.6245\% < 95\%$; and (ii) on $[\eta_{L,\min}, 1.092570\times 10^{-15}]$, copy monotonicity from the continuous $1.2947$ three-block bound certifies $C_N^{\mathrm{opt}} \le 94.999653\% < 95\%$, proving $N_{95}^{\mathrm{opt}} > 1.1850\times 10^{15}$ uniformly.

\section{Master Quantitative Summary Tables}
\label{app:tables}

Table~\ref{tab:master_qed} compiles the exact signed one-loop and all-order $D_{3/2}$ budget on both $2S_{1/2}$ and terminal $1S_{1/2}$ directly from the archived master ledgers, and Table~\ref{tab:r135} records the certified finite-binomial axial-tilt and mode-leakage scenarios plotted in Figure~\ref{fig:robust}(a).

\begin{table}[!ht]
\centering
\caption{Signed one-loop and conditional beyond-one-loop scale-envelope $\eta_D$ decomposition on $2S_{1/2}$ and terminal $1S_{1/2}$ in the consistent $H_{\mathrm{ref}}$ Galerkin-28 basis (subtotals sum unrounded archived ledger values prior to display rounding; beyond-one-loop rows combine direct $N_{\mathrm{spl}}=365$ nuclear matching with the conditional scaling multipliers of Section~\ref{sec:allorder}).}
\label{tab:master_qed}
\footnotesize
\setlength{\tabcolsep}{4pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lrr@{}}
\toprule
Component & $2S_{1/2}$ ($\Delta\eta_D$) & $1S_{1/2}$ ($\Delta\eta_D$) \\
\midrule
Baseline $H_{\mathrm{ref}}$ Galerkin-28 $\eta_{D}^{(0)}$ & $1.241843\times 10^{-16}$ & $1.013716\times 10^{-15}$ \\
\quad $0V+1V$ 4-term total ($H_{\mathrm{ref}}$) & $+1.0087\times 10^{-19}$ & $+5.6246\times 10^{-18}$ \\
\quad ${\ge}2V$ 4-term total ($H_{\mathrm{ref}}$) & $+1.6436\times 10^{-19}$ & $-3.4747\times 10^{-18}$ \\
\quad Complete 1-loop 4-term ($0V+1V+{\ge}2V$) & $+2.6522\times 10^{-19}$ & $+2.1499\times 10^{-18}$ \\
\quad Included in $H_{\mathrm{ref}}$: on-shell $F_2^{(1)}(-Q^2)$ & $+2.8341\times 10^{-19}$ ($+0.228\%$) & $+2.3130\times 10^{-18}$ ($+0.228\%$) \\
\quad \emph{Residual 1-loop 4-term beyond $H_{\mathrm{ref}}$} & $-1.8182\times 10^{-20}$ ($-0.015\%$) & $-1.6310\times 10^{-19}$ ($-0.016\%$) \\
\quad \emph{IR-finite 1-loop pole metric} & $+2.2777\times 10^{-19}$ ($+0.183\%$) & $+1.6112\times 10^{-18}$ ($+0.159\%$) \\
\quad $K_{\mathrm{cut}}=64\to 128\,a_0^{-1}$ external-leg UV update & $+4.2905\times 10^{-21}$ ($+0.003\%$) & --- (not separately re-run)$^{\dagger}$ \\
\quad ${\ge}2V$ high-$|\kappa|$/high-$q$ residual tails & $-2.0698\times 10^{-23}$ & $-3.3291\times 10^{-23}$ \\
\midrule
\textbf{Total bound-state 1-loop QED shift (4-term $+$ metric $+$ UV)} & $\mathbf{+4.9726\times 10^{-19}}$ ($\mathbf{+0.400\%}$) & $\mathbf{+3.7610\times 10^{-18}}$ ($\mathbf{+0.371\%}$) \\
Net residual 1-loop shift beyond $H_{\mathrm{ref}}$ & $+2.1385\times 10^{-19}$ ($+0.172\%$) & $+1.4481\times 10^{-18}$ ($+0.143\%$) \\
\textbf{Final 1-loop central $\eta_D$} & $\mathbf{1.24398\times 10^{-16}}$ & $\mathbf{1.01516\times 10^{-15}}$ \\
Conditional beyond-1-loop linear scale envelope (around $H_{\mathrm{ref}}$) & $\pm 1.1625\times 10^{-20}$ ($\pm 0.0094\%$) & $\pm 9.1183\times 10^{-20}$ ($\pm 0.0090\%$) \\
1-loop central $+$ positive beyond-1-loop envelope & $1.24410\times 10^{-16}$ & $1.01526\times 10^{-15}$ \\
\textbf{Conditional all-order zero-cancellation envelope}$^{\ddagger}$ & $\mathbf{2.1046\times 10^{-16}}$ (A1) / $\mathbf{3.2493\times 10^{-16}}$ (B) & $\mathbf{1.015944\times 10^{-15}}$ (zero-cancel) \\
\bottomrule
\end{tabular}}
\par\vspace{3pt}\footnotesize{$^{\dagger}$On $1S$, the external-leg UV shift scales as $\sim 0.003\%$ ($< 4\times 10^{-20}$), well below the $+6.9\times 10^{-19}$ triangle margin built into the zero-cancellation upper bound. $^{\ddagger}$Computed via the zero-cancellation triangle recipe $(\|\psi_D^{(0)}\|_S + \|\xi_{\mathrm{res}}\|_S)^2 + |\Delta\eta_{\mathrm{metric}}| + |\delta\eta_{\mathrm{tails}}| + \Delta\eta_{\mathrm{HO}}^{\mathrm{lin}}$ on $1S$ ($+2.228\times 10^{-18}$ above $\eta_{D,1S}^{(0)}$), and analogously adding Model~A1/B $1V$ envelopes plus all residual shifts on $2S$.}
\end{table}

\begin{table}[!ht]
\centering
\caption{Certified finite-binomial $95\%$ equal-prior sufficient copy budgets for the zero-background $|m_\ell|=2$ coherent angular-mode projection (Measurement~III of Section~\ref{sec:model}; pre-1-loop reference inputs $\chi_{\min}=0.99989953$, $b_L = \frac{3}{5}\chi_{\min}\eta_{L,1S}^{\min} = 5.6387\times 10^{-16}$, $a_U = \frac{2}{3}(1-\chi_{\min})p_U = 4.3818\times 10^{-20}$, $\sqrt{b_L} = 2.3746\times 10^{-8}$) under unknown axial tilt ($\sin^2\theta \le r_{\mathrm{tilt}}$), unprotected full-space $S\to D$ amplitude-norm leakage ($\varepsilon = t_{\mathrm{leak}}\sqrt{b_L}$), and reduced detection efficiency ($\eta_{\mathrm{det}}$, zero dark counts). First-column tilt angles (for $r_{\mathrm{tilt}}\notin\{0,\frac{1}{4},\frac{1}{2}\}$) and $\varepsilon$ values are approximate display conversions; exact certified bounds are defined by the rational parameters in Column~2, with exact archived certified integer copy counts $N_{95\%}$ (provenance bundle indexed in Appendix~\ref{app:repro}) and strictly upward-rounded rational average-error upper bounds (all $< 0.05$) reported directly.}
\label{tab:r135}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lcrcr@{}}
\toprule
Imperfection Scenario (Approx.\ Display) & Exact Parameter & Certified Integer $N_{95\%}$ & $k$ & Error UB (up) \\
\midrule
Axis tilt $\theta = 0.000^\circ$ & $r_{\mathrm{tilt}} = 0$ & $4{,}087{,}828{,}001{,}798{,}333$ & $1$ & $0.04996896$ \\
Axis tilt $\theta \lesssim 1.812^\circ$ (approx.) & $r_{\mathrm{tilt}} = 1/1000$ & $4{,}435{,}870{,}865{,}799{,}855$ & $1$ & $0.04258813$ \\
Axis tilt $\theta \lesssim 5.739^\circ$ (approx.) & $r_{\mathrm{tilt}} = 1/100$ & $4{,}901{,}525{,}852{,}666{,}986$ & $1$ & $0.04784632$ \\
Axis tilt $\theta \lesssim 11.537^\circ$ (approx.) & $r_{\mathrm{tilt}} = 1/25$ & $7{,}691{,}030{,}593{,}493{,}698$ & $2$ & $0.04634547$ \\
Axis tilt $\theta \lesssim 18.435^\circ$ (approx.) & $r_{\mathrm{tilt}} = 1/10$ & $11{,}667{,}507{,}711{,}491{,}987$ & $3$ & $0.04722761$ \\
Axis tilt $\theta \le 30.000^\circ$ & $r_{\mathrm{tilt}} = 1/4$ & $30{,}908{,}894{,}714{,}558{,}201$ & $10$ & $0.04880698$ \\
Axis tilt $\theta \le 45.000^\circ$ & $r_{\mathrm{tilt}} = 1/2$ & $461{,}099{,}904{,}758{,}163{,}326$ & $173$ & $0.04973424$ \\
\midrule
$S\to D$ leakage $\varepsilon \approx 1.187\times 10^{-9}$ & $t_{\mathrm{leak}} = 1/20$ & $4{,}912{,}634{,}825{,}891{,}363$ & $1$ & $0.04581086$ \\
$S\to D$ leakage $\varepsilon \approx 2.375\times 10^{-9}$ & $t_{\mathrm{leak}} = 1/10$ & $6{,}568{,}374{,}711{,}654{,}749$ & $1$ & $0.04635056$ \\
$S\to D$ leakage $\varepsilon \approx 4.749\times 10^{-9}$ & $t_{\mathrm{leak}} = 1/5$ & $12{,}469{,}648{,}866{,}657{,}062$ & $2$ & $0.04981271$ \\
\midrule
Detection efficiency $10\%$ & $\eta_{\mathrm{det}} = 1/10$ & $40{,}878{,}280{,}017{,}983{,}326$ & $1$ & $0.04996896$ \\
Detection efficiency $1\%$ & $\eta_{\mathrm{det}} = 1/100$ & $408{,}782{,}800{,}179{,}833{,}256$ & $1$ & $0.04996896$ \\
\bottomrule
\end{tabular}
\end{table}

\clearpage
\section{Reproducibility, Discretization Details, and Archived Provenance Map}
\label{app:repro}

Every figure, numerical entry, and rational/interval certificate in this manuscript is generated directly from SHA-256-verified Zenodo archival manifests without hand-transcribed arrays. For the 128-bit Arb $1V$ magnetic kernel closure in Section~\ref{sec:qed} (C++ engine \path{resonant_ql_arb_v6}, 256 radial panels $\times$ 20-node Gauss--Legendre external-leg rule $T_{20}$), the five zero-empirical-margin discretization error channels across all $2,668$ closed cells in $[q_0, 128]\,a_0^{-1}$ are: (1) angular partial-wave cutoff ($1.443\times 10^{-12}$), (2) 3D Chebyshev kernel interpolation ($1.774\times 10^{-11}$), (3) 2D adaptive Gauss--Legendre Feynman-parameter simplex quadrature ($2.538\times 10^{-11}$), (4) 1D radial quadrature ($2.142\times 10^{-14}$), and (5) Lagrange--Chebyshev external-leg compression ($2.565\times 10^{-11}$), summing to $7.024\times 10^{-11}$. The Zenodo deposit provenance structure organizes the computational verification into five SHA-256-verified archival modules alongside the self-contained scripts in the primary deposit:
\begin{itemize}
  \item \textbf{128-bit Arb $1V$ magnetic-kernel closure (Section~\ref{sec:qed}):} Complete interval-arithmetic evaluation across all $2,668$ closed cells in $[q_0, 128]\,a_0^{-1}$ under Models~A1--A3 and~B.
  \item \textbf{Eight-term $0V+1V$ pairing, $H_{\mathrm{ref}}$ transfer, $F_2^{(1)}$ subtraction, and external-leg closure (Section~\ref{sec:qed}):} Paired free-electron and single-potential cancellation, on-shell Pauli form-factor subtraction, and $K_{\mathrm{cut}}=64\to 128\,a_0^{-1}$ cutoff convergence.
  \item \textbf{Bound-state ${\ge}2V$ contour evaluation, $2S$ Lamb benchmark, and pointwise IR cancellation (Section~\ref{sec:qed}):} Photon-Pole plus Negative-Energy-Sea contour integration, $2S_{1/2}$ Lamb-shift benchmark verification, and whitened pole-metric $1/q$ cancellation.
  \item \textbf{Terminal-$1S$ one-loop QED, $2S\to 1S$ $2E1$ alignment transfer, and interval readout/pulse certificates (Sections~\ref{sec:model}, \ref{sec:qed}, \ref{sec:prep}, \ref{sec:pulse}):} SHA-256-verified rational and interval certificates covering the $1S$ spectral enclosure Eq.~\eqref{eq:r119_interval} and lower-component bound $\eta_Q$, the Cartesian triplet spinor basis and static spatial readouts~I--III, the 29-node $2E1$ odd-parity resolvent remainder and alignment-transfer lower bound, Table~\ref{tab:r135} finite-binomial tilt and modal-leakage budgets, weak-drive contrast suppression and global/strong-drive pulse floors, the 512-cell $[192,320]$ dynamic exclusion grid, and $A'/B$ separation.
  \item \textbf{$1S$ Lamb precision closure, $N_{\mathrm{spl}}=365$ operator ablations, symbolic nuclear/two-loop checks, and beyond-one-loop budget (Sections~\ref{sec:qed}, \ref{sec:allorder}, \ref{sec:pulse}):} Equal-radius magnetization sensitivity ($R_M = \frac{35}{36}\times 1.045 = 1.01597\,\mathrm{fm}$, $r_Z = 1.08149\,\mathrm{fm}$, retained as the radius-sensitivity comparison row of Table~\ref{tab:ablations}) and exact two-sphere nuclear-radius matching ($R_M = 0.9395871693\,\mathrm{fm}$, $r_Z = 1.04500\,\mathrm{fm}$), reproduced directly from first principles in $\sim 15\,\mathrm{s}$ by the standalone $N_{\mathrm{spl}}=365$ Galerkin-28 relativistic solver \path{solve_n365_zemach_ablation.py} (with colocated B-spline basis and potential kernels in \path{n365_basis/} and reference output \path{n365_zemach_ablation_output.json}, reproducing $+11.51/+11.28\,\mathrm{ppm}$ and every row of Table~\ref{tab:ablations} using NumPy/SciPy). The Table~\ref{tab:higher_order} beyond-one-loop budget ($0.0094\%/0.0090\%$), exact 60-digit rational dynamic-grid Cell~499/500 evaluations (including $43.1656$, $43.9396$, and the $0.865\times/1.156\times$ Cell~500 closing targets), and elementary 60-digit Robbins block-binomial verification of Tables~\ref{tab:meas_moderate}--\ref{tab:meas_limits} are recorded in \path{figure_data_snapshot.json} and checked deterministically by the pure-standard-library script \path{verify_zemach_and_r207.py}.
\end{itemize}
All five publication figures (both vector PDF and 300-DPI PNG) are regenerated deterministically and portably by running \texttt{python generate\_figures.py} directly inside the deposit directory, which reads exclusively from the colocated self-contained data snapshot \path{figure_data_snapshot.json} (containing every plotted array across Figures~\ref{fig:arch}--\ref{fig:pulse}, including the pointwise dimensionless IR cancellation curves and the 512-cell dynamic ratio curves combining the 480 linear-envelope cells on $[192, 312]$ with the 32 exact nonlinear-recomputed cells on $[312, 320]$, with zero local filesystem dependencies). Running \texttt{python solve\_n365\_zemach\_ablation.py} solves the full $N_{\mathrm{spl}}=365$ Galerkin-28 eigenproblem from scratch to reproduce Table~\ref{tab:ablations} directly, and running \texttt{python verify\_zemach\_and\_r207.py} independently verifies the exact two-sphere Zemach matching, Table~\ref{tab:higher_order} linear/RSS sums, critical no-click log-ratio $\rho^\star$, central and conservative-check Figure~\ref{fig:robust}(b) roots, 60-digit rational dynamic-grid Cell~499/500 bounds, 60-digit Robbins block-binomial bounds of Tables~\ref{tab:meas_moderate}--\ref{tab:meas_limits} (covering $N = 3.45\times 10^{15}$, the tightened $N = 3.205\times 10^{15}$ $\delta_L$ witness, the fixed-signal-rate asymptotic Chernoff crossover $\epsilon^\star$ and $p_{\mathrm{dark}} = 3\times 10^{-22}$ finite-$N$ counterexample, the exact 1,792-subcell outward-rational 29-node $2E1$ resolvent re-integration, the four-segment $N = 1.45\times 10^{16}$ reversal proof on $13.6 \le N\eta_L \le 16.0$ (under the re-integrated 29-node terminal bounds) with the $\varepsilon = 4.5\times 10^{-11}$ leakage check, Measurement~IV at $N = 1.60\times 10^{15}$, $3.45\times 10^{15}$, $1.45\times 10^{16}$ plus sum-of-losses $t \in [2.07, 2.13]\times 10^{-8}$ and joint $|\phi| \le 0.04\,\mathrm{rad}$ robustness ($\ge 95.018\%$), classical garbling $C_N^{\mathrm{I,opt}} \le C_N^{\mathrm{II,opt}}$, head-to-head Measurement~I--III ceilings including $N = 2.75\times 10^{15}$, unsegmented fixed-$t$ Measurement~IV ($t = 2.22\times 10^{-8}$ across $t\in[2.19, 2.25]\times 10^{-8}$ and $|\phi|\le 0.04\,\mathrm{rad}$ at uniform $N = 1.55\times 10^{15}$, $\ge 95.0061\%$ coarse / $\ge 95.0045\%$ sum-of-losses / $\ge 95.0144\%$ local, contrasted at identical $N = 1.55\times 10^{15}$ on $\eta_L \le 9.43\times 10^{-16}$ across all phases $\phi\in[0,2\pi)$ against $t = 2.10\times 10^{-8}$: ordered branch $\le 94.9857\%$ directly from printed $2.4901\times 10^{-18}$/$1.50896\times 10^{-15}$, reversed branch $\le 88.3653\% < 88.4\%$), segmented calibrated-$t$ Measurement~IV ($t_j = 0.725\sqrt{\eta_{L,\mathrm{mid},j}}$ giving $\eta_L N_{95}^{\mathrm{IV}} \le 1.45$, $< 1.120\times$ opt at zero phase error, and $\le 1.457$, $< 1.126\times$ with $|\phi|\le 0.04\,\mathrm{rad}$, plus the strict necessary suboptimality bound $C_N^{\mathrm{opt}}(t^\star) \le 94.3196\% < 94.32\%$ and finite-sample $95\%$ floor $> 1.53505$ for exact static $A$-nulling), and the continuous all-interval analytic three-block optimal pinch ($1.2947 < \eta_L N_{95}^{\mathrm{opt}} \le 1.303$, $<0.65\%$, local-adaptively achievable via~\cite{acin2005}; two-segment absolute bracket $1.1874\times 10^{15} < N_{95}^{\mathrm{opt}} \le 1.3864\times 10^{15}$ on the certified $1S$ spectral enclosure Eq.~\eqref{eq:r119_interval} and $> 1.1850\times 10^{15}$ on outer+HO $\le 1.092570\times 10^{-15}$ under supplementary $\eta_Q \le 1.64\times 10^{-18}$)) using Python's standard library alone. The five archival computational modules listed above preserve the full raw interval and quadrature ledgers from which \path{figure_data_snapshot.json} is compiled.

\section*{Declarations}

\paragraph{Funding.} This research received no external funding.

\paragraph{Competing Interests.} The author declares no competing interests.

\paragraph{AI Assistance Disclosure.} Google Gemini, OpenAI Codex, and Anthropic Claude assisted with language editing, code development, symbolic and numerical checks, and literature searches. The author takes responsibility for the manuscript and its scientific interpretation.

\paragraph{Data and Code Availability.} The LaTeX source, portable figure-generation script (\path{generate_figures.py}), standalone $N_{\mathrm{spl}}=365$ relativistic ablation solver (\path{solve_n365_zemach_ablation.py} with \path{n365_basis/} and reference output \path{n365_zemach_ablation_output.json}), pure-standard-library verification script (\path{verify_zemach_and_r207.py}), self-contained numeric snapshot (\path{figure_data_snapshot.json}), and full SHA-256 checksums (\path{SHA256SUMS.json}) are included directly in the Zenodo preprint deposit; raw interval and quadrature ledgers are archived in the five computational modules indexed in Appendix~\ref{app:repro}.

\bibliographystyle{unsrtnat}
\bibliography{references}

\begin{thebibliography}{71}
\providecommand{\natexlab}[1]{#1}
\providecommand{\url}[1]{\texttt{#1}}
\expandafter\ifx\csname urlstyle\endcsname\relax
  \providecommand{\doi}[1]{doi: #1}\else
  \providecommand{\doi}{doi: \begingroup \urlstyle{rm}\Url}\fi

\bibitem[Sandars(1967)]{sandars1967}
P.~G.~H. Sandars.
\newblock Differential polarizability in the ground state of the hydrogen atom.
\newblock \emph{Proceedings of the Physical Society}, 92:\penalty0 857--861,
  1967.
\newblock \doi{10.1088/0370-1328/92/4/303}.

\bibitem[Baryshevsky and Kuten(1978)]{baryshevsky1978}
V.~G. Baryshevsky and S.~A. Kuten.
\newblock The quadrupole moment of hydrogen-like atoms.
\newblock \emph{Physics Letters A}, 67:\penalty0 355--356, 1978.
\newblock \doi{10.1016/0375-9601(78)90330-4}.

\bibitem[Brewer et~al.(1979)Brewer, Beder, and Spencer]{brewer1979}
J.~H. Brewer, D.~S. Beder, and D.~P. Spencer.
\newblock Quadrupole splitting of muonium precession in $\alpha$-quartz.
\newblock \emph{Physical Review Letters}, 42:\penalty0 808--811, 1979.
\newblock \doi{10.1103/PhysRevLett.42.808}.

\bibitem[Khriplovich(1984)]{khriplovich1984}
I.~B. Khriplovich.
\newblock Quadrupole moment in the ground state of atomic hydrogen.
\newblock \emph{Journal of Physics B: Atomic and Molecular Physics},
  17:\penalty0 L803--L805, 1984.
\newblock \doi{10.1088/0022-3700/17/23/001}.

\bibitem[Moss and Sadler(1986)]{moss1986}
R.~E. Moss and I.~A. Sadler.
\newblock The electric quadrupole moments of one-electron atoms.
\newblock \emph{Journal of Physics B: Atomic and Molecular Physics},
  19:\penalty0 L503--L506, 1986.
\newblock \doi{10.1088/0022-3700/19/13/001}.

\bibitem[Yelkhovsky(1987)]{yelkhovsky1987}
A.~S. Yelkhovsky.
\newblock On the quadrupole moment of the hydrogen atom.
\newblock \emph{Journal of Physics B: Atomic and Molecular Physics},
  20:\penalty0 L7--L9, 1987.
\newblock \doi{10.1088/0022-3700/20/1/002}.

\bibitem[Khriplovich and Yelkhovsky(1989)]{khriplovich1989}
I.~B. Khriplovich and A.~S. Yelkhovsky.
\newblock Quadrupole moment in $ns_{1/2}$ states of atomic hydrogen.
\newblock \emph{Physics Letters A}, 135:\penalty0 353--356, 1989.
\newblock \doi{10.1016/0375-9601(89)90007-8}.

\bibitem[Kuchiev et~al.(1992)Kuchiev, Solov'yov, and Yakhontov]{kuchiev1992}
M.~Yu. Kuchiev, A.~V. Solov'yov, and V.~L. Yakhontov.
\newblock Quadrupole moment of the $ns_{1/2}$-state of the hydrogen atom.
\newblock \emph{Zeitschrift f{\"u}r Physik D Atoms, Molecules and Clusters},
  22:\penalty0 679--682, 1992.
\newblock \doi{10.1007/BF01437248}.

\bibitem[Kozhedub and Shabaev(2005)]{kozhedub2005}
Yu.~S. Kozhedub and V.~M. Shabaev.
\newblock Electric quadrupole moment of a hydrogen-like ion in $s$ and
  $p_{1/2}$ states.
\newblock \emph{Nuclear Instruments and Methods in Physics Research Section B},
  235:\penalty0 76--80, 2005.
\newblock \doi{10.1016/j.nimb.2005.03.149}.

\bibitem[Derevianko(2016)]{derevianko2016}
Andrei Derevianko.
\newblock Hyperfine-induced quadrupole moments of alkali-metal-atom ground
  states and their implications for atomic clocks.
\newblock \emph{Physical Review A}, 93:\penalty0 012503, 2016.
\newblock \doi{10.1103/PhysRevA.93.012503}.

\bibitem[Himpsel(2017)]{himpsel2017}
F.~J. Himpsel.
\newblock Hyperfine wave functions and force densities for the hydrogen atom.
\newblock arXiv:1702.05844 [physics.atom-ph], 2017.
\newblock URL \url{https://arxiv.org/abs/1702.05844}.

\bibitem[Mohr(1974)]{mohr1974}
Peter~J. Mohr.
\newblock Self-energy radiative corrections in hydrogen-like systems.
\newblock \emph{Annals of Physics}, 88:\penalty0 26--51, 1974.
\newblock \doi{10.1016/0003-4916(74)90398-4}.

\bibitem[Jentschura et~al.(1999)Jentschura, Mohr, and Soff]{jentschura1999}
Ulrich~D. Jentschura, Peter~J. Mohr, and Gerhard Soff.
\newblock Calculation of the electron self-energy for low nuclear charge.
\newblock \emph{Physical Review Letters}, 82:\penalty0 53--56, 1999.
\newblock \doi{10.1103/PhysRevLett.82.53}.

\bibitem[Yerokhin and Shabaev(1999)]{yerokhin1999}
V.~A. Yerokhin and V.~M. Shabaev.
\newblock First-order self-energy correction in hydrogenlike systems.
\newblock \emph{Physical Review A}, 60:\penalty0 800--811, 1999.
\newblock \doi{10.1103/PhysRevA.60.800}.

\bibitem[Jentschura et~al.(2001)Jentschura, Mohr, and Soff]{jentschura2001}
Ulrich~D. Jentschura, Peter~J. Mohr, and Gerhard Soff.
\newblock Electron self-energy for the $k$ and $l$ shells at low nuclear
  charge.
\newblock \emph{Physical Review A}, 63:\penalty0 042512, 2001.
\newblock \doi{10.1103/PhysRevA.63.042512}.

\bibitem[Eides et~al.(2001)Eides, Grotch, and Shelyuto]{eides2001}
Michael~I. Eides, Howard Grotch, and Valery~A. Shelyuto.
\newblock Theory of light hydrogenlike atoms.
\newblock \emph{Physics Reports}, 342:\penalty0 63--261, 2001.
\newblock \doi{10.1016/S0370-1573(00)00077-6}.

\bibitem[Yerokhin et~al.(2005)Yerokhin, Indelicato, and Shabaev]{yerokhin2005}
V.~A. Yerokhin, P.~Indelicato, and V.~M. Shabaev.
\newblock Two-loop self-energy contribution to the {Lamb} shift in {H}-like
  ions.
\newblock \emph{Physical Review A}, 71:\penalty0 040101(R), 2005.
\newblock \doi{10.1103/PhysRevA.71.040101}.

\bibitem[Yerokhin et~al.(2019)Yerokhin, Pachucki, and
  Patk{\'o}{\v{s}}]{yerokhin2019}
Vladimir~A. Yerokhin, Krzysztof Pachucki, and Vojt{\v{e}}ch Patk{\'o}{\v{s}}.
\newblock Theory of the {Lamb} shift in hydrogen and light hydrogen-like ions.
\newblock \emph{Annalen der Physik}, 531:\penalty0 1800324, 2019.
\newblock \doi{10.1002/andp.201800324}.

\bibitem[Yerokhin et~al.(2024)Yerokhin, Harman, and Keitel]{yerokhin2024}
V.~A. Yerokhin, Z.~Harman, and C.~H. Keitel.
\newblock Two-loop electron self-energy for low nuclear charges.
\newblock \emph{Physical Review Letters}, 133:\penalty0 251803, 2024.
\newblock \doi{10.1103/PhysRevLett.133.251803}.

\bibitem[Shabaev(2002)]{shabaev2002}
V.~M. Shabaev.
\newblock Two-time {Green's} function method in quantum electrodynamics of
  high-{$Z$} few-electron atoms.
\newblock \emph{Physics Reports}, 356:\penalty0 119--228, 2002.
\newblock \doi{10.1016/S0370-1573(01)00024-2}.

\bibitem[Karshenboim and Ivanov(2002)]{karshenboim2002}
S.~G. Karshenboim and V.~G. Ivanov.
\newblock Hyperfine structure of the ground and first excited states in light
  hydrogen-like atoms and high-precision tests of {QED}.
\newblock \emph{The European Physical Journal D}, 19:\penalty0 13--23, 2002.
\newblock \doi{10.1140/epjd/e20020050}.

\bibitem[Yerokhin et~al.(2004)Yerokhin, Indelicato, and Shabaev]{yerokhin2004g}
V.~A. Yerokhin, P.~Indelicato, and V.~M. Shabaev.
\newblock Evaluation of the self-energy correction to the $g$ factor of $s$
  states in {H}-like ions.
\newblock \emph{Physical Review A}, 69:\penalty0 052503, 2004.
\newblock \doi{10.1103/PhysRevA.69.052503}.

\bibitem[Friar and Payne(2005)]{friar2005}
J.~L. Friar and G.~L. Payne.
\newblock Nuclear corrections to hyperfine structure in light hydrogenic atoms.
\newblock \emph{Physical Review C}, 72:\penalty0 014002, 2005.
\newblock \doi{10.1103/PhysRevC.72.014002}.

\bibitem[Yerokhin and Jentschura(2010)]{yerokhin2010}
V.~A. Yerokhin and U.~D. Jentschura.
\newblock Self-energy correction to the hyperfine splitting and the electron
  $g$ factor in hydrogenlike ions.
\newblock \emph{Physical Review A}, 81:\penalty0 012502, 2010.
\newblock \doi{10.1103/PhysRevA.81.012502}.

\bibitem[Wundt and Jentschura(2011)]{wundt2011}
B.~J. Wundt and U.~D. Jentschura.
\newblock Self-energy correction to the hyperfine splitting for excited states.
\newblock \emph{Physical Review A}, 83:\penalty0 052501, 2011.
\newblock \doi{10.1103/PhysRevA.83.052501}.

\bibitem[Antognini et~al.(2013{\natexlab{a}})Antognini, Kottmann, Biraben,
  Indelicato, Nez, and Pohl]{antognini2012}
Aldo Antognini, Franz Kottmann, Fran{\c{c}}ois Biraben, Paul Indelicato,
  Fran{\c{c}}ois Nez, and Randolf Pohl.
\newblock Theory of the $2s$--$2p$ {Lamb} shift and $2s$ hyperfine splitting in
  muonic hydrogen.
\newblock \emph{Annals of Physics}, 331:\penalty0 127--145, 2013{\natexlab{a}}.
\newblock \doi{10.1016/j.aop.2012.12.003}.

\bibitem[Pachucki(2024)]{pachucki2024}
Krzysztof Pachucki.
\newblock Finite nuclear mass correction to the hyperfine splitting in
  hydrogenic systems.
\newblock \emph{Physical Review A}, 109:\penalty0 052822, 2024.
\newblock \doi{10.1103/PhysRevA.109.052822}.

\bibitem[Hevler et~al.(2026)Hevler, Maro{\'n}, and Pachucki]{hevler2026}
Jakub Hevler, Andrzej Maro{\'n}, and Krzysztof Pachucki.
\newblock Relativistic nuclear recoil effects in hyperfine splitting of
  hydrogenic systems.
\newblock \emph{Physical Review A}, 113:\penalty0 042813, 2026.
\newblock \doi{10.1103/t5cx-cjvd}.

\bibitem[Yerokhin et~al.(2011)Yerokhin, Pachucki, Harman, and
  Keitel]{yerokhin2011}
V.~A. Yerokhin, K.~Pachucki, Z.~Harman, and C.~H. Keitel.
\newblock {QED} theory of the nuclear magnetic shielding in hydrogenlike ions.
\newblock \emph{Physical Review Letters}, 107:\penalty0 043004, 2011.
\newblock \doi{10.1103/PhysRevLett.107.043004}.

\bibitem[Yerokhin et~al.(2012)Yerokhin, Pachucki, Harman, and
  Keitel]{yerokhin2012}
V.~A. Yerokhin, K.~Pachucki, Z.~Harman, and C.~H. Keitel.
\newblock {QED} calculation of the nuclear magnetic shielding for hydrogenlike
  ions.
\newblock \emph{Physical Review A}, 85:\penalty0 022512, 2012.
\newblock \doi{10.1103/PhysRevA.85.022512}.

\bibitem[Kozlov et~al.(2024)Kozlov, Kaygorodov, Demidov, and
  Yerokhin]{kozlov2024}
M.~G. Kozlov, M.~Y. Kaygorodov, Yu.~A. Demidov, and V.~A. Yerokhin.
\newblock Self-energy correction to the {$E1$} transition amplitudes in
  hydrogen-like ions.
\newblock arXiv:2412.01231 [physics.atom-ph], 2024.

\bibitem[Breit and Teller(1940)]{breit1940}
G.~Breit and E.~Teller.
\newblock Metastability of hydrogen and helium levels.
\newblock \emph{The Astrophysical Journal}, 91:\penalty0 215--238, 1940.
\newblock \doi{10.1086/144158}.

\bibitem[Goldman and Drake(1981)]{goldman1981}
S.~P. Goldman and G.~W.~F. Drake.
\newblock Relativistic two-photon decay rates of $2s_{1/2}$ hydrogenic ions.
\newblock \emph{Physical Review A}, 24:\penalty0 183--191, 1981.
\newblock \doi{10.1103/PhysRevA.24.183}.

\bibitem[Jentschura(2004)]{jentschura2004}
Ulrich~D. Jentschura.
\newblock Self-energy correction to the two-photon decay width in hydrogenlike
  atoms.
\newblock \emph{Physical Review A}, 69:\penalty0 052118, 2004.
\newblock \doi{10.1103/PhysRevA.69.052118}.

\bibitem[Surzhykov et~al.(2009)Surzhykov, Santos, Amaro, and
  Indelicato]{surzhykov2009}
A.~Surzhykov, J.~P. Santos, P.~Amaro, and P.~Indelicato.
\newblock Negative-continuum effects on the two-photon decay rates of
  hydrogenlike ions.
\newblock \emph{Physical Review A}, 80:\penalty0 052511, 2009.
\newblock \doi{10.1103/PhysRevA.80.052511}.

\bibitem[Amaro et~al.(2012)Amaro, Fratini, Fritzsche, Indelicato, Santos, and
  Surzhykov]{amaro2012}
P.~Amaro, F.~Fratini, S.~Fritzsche, P.~Indelicato, J.~P. Santos, and
  A.~Surzhykov.
\newblock Parametrization of the angular correlation and degree of linear
  polarization in two-photon decays of hydrogenlike ions.
\newblock \emph{Physical Review A}, 86:\penalty0 042509, 2012.
\newblock \doi{10.1103/PhysRevA.86.042509}.

\bibitem[Fratini(2012)]{fratini2012}
F.~Fratini.
\newblock Angular and polarization correlations in two-photon decay of
  hyperfine $2s$ states in hydrogenlike ions.
\newblock arXiv:1203.6601 [physics.atom-ph], 2012.

\bibitem[Safari et~al.(2014)Safari, Amaro, Santos, and Fratini]{safari2014}
L.~Safari, P.~Amaro, J.~P. Santos, and F.~Fratini.
\newblock Angular and polarization analysis for two-photon decay of $2s$
  hyperfine states of hydrogenlike uranium.
\newblock \emph{Physical Review A}, 90:\penalty0 014502, 2014.
\newblock \doi{10.1103/PhysRevA.90.014502}.

\bibitem[Sommerfeldt et~al.(2020)Sommerfeldt, M{\"u}ller, Volotka, Fritzsche,
  and Surzhykov]{sommerfeldt2020}
J.~Sommerfeldt, R.~A. M{\"u}ller, A.~V. Volotka, S.~Fritzsche, and
  A.~Surzhykov.
\newblock Vacuum polarization and finite-nuclear-size effects in the two-photon
  decay of hydrogenlike ions.
\newblock \emph{Physical Review A}, 102:\penalty0 042811, 2020.
\newblock \doi{10.1103/PhysRevA.102.042811}.

\bibitem[Knyazeva et~al.(2022)Knyazeva, Lyashchenko, Zhang, Yu, and
  Andreev]{knyazeva2022}
V.~A. Knyazeva, K.~N. Lyashchenko, M.~Zhang, D.~Yu, and O.~Yu. Andreev.
\newblock Investigation of two-photon $2s\to 1s$ decay in one-electron and
  one-muon ions.
\newblock \emph{Physical Review A}, 106:\penalty0 012809, 2022.
\newblock \doi{10.1103/PhysRevA.106.012809}.

\bibitem[Helstrom(1969)]{helstrom1969}
Carl~W. Helstrom.
\newblock Quantum detection and estimation theory.
\newblock \emph{Journal of Statistical Physics}, 1:\penalty0 231--252, 1969.
\newblock \doi{10.1007/BF01007479}.

\bibitem[Brody and Meister(1996)]{brody1996}
Dorje Brody and Bernhard Meister.
\newblock Minimum decision cost for quantum ensembles.
\newblock \emph{Physical Review Letters}, 76:\penalty0 1--5, 1996.
\newblock \doi{10.1103/PhysRevLett.76.1}.

\bibitem[Fuchs and van~de Graaf(1999)]{fuchs1999}
Christopher~A. Fuchs and Jeroen van~de Graaf.
\newblock Cryptographic distinguishability measures for quantum-mechanical
  states.
\newblock \emph{IEEE Transactions on Information Theory}, 45:\penalty0
  1216--1227, 1999.
\newblock \doi{10.1109/18.761271}.

\bibitem[Ac{\'i}n et~al.(2005)Ac{\'i}n, Bagan, Baig, Masanes, and
  Mu{\~n}oz-Tapia]{acin2005}
A.~Ac{\'i}n, E.~Bagan, M.~Baig, Ll. Masanes, and R.~Mu{\~n}oz-Tapia.
\newblock Multiple-copy two-state discrimination with individual measurements.
\newblock \emph{Physical Review A}, 71:\penalty0 032338, 2005.
\newblock \doi{10.1103/PhysRevA.71.032338}.

\bibitem[Audenaert et~al.(2007)Audenaert, Calsamiglia, Mu{\~n}oz-Tapia, Bagan,
  Masanes, Acin, and Verstraete]{audenaert2007}
K.~M.~R. Audenaert, J.~Calsamiglia, R.~Mu{\~n}oz-Tapia, E.~Bagan, Ll. Masanes,
  A.~Acin, and F.~Verstraete.
\newblock Discriminating states: The quantum {Chernoff} bound.
\newblock \emph{Physical Review Letters}, 98:\penalty0 160501, 2007.
\newblock \doi{10.1103/PhysRevLett.98.160501}.

\bibitem[Hayashi(2009)]{hayashi2009}
Masahito Hayashi.
\newblock Discrimination of two channels by adaptive methods and its
  application to quantum system.
\newblock \emph{IEEE Transactions on Information Theory}, 55:\penalty0
  3807--3820, 2009.
\newblock \doi{10.1109/TIT.2009.2023726}.

\bibitem[Audenaert et~al.(2012)Audenaert, Mosonyi, and
  Verstraete]{audenaert2012}
Koenraad M.~R. Audenaert, Mil{\'a}n Mosonyi, and Frank Verstraete.
\newblock Quantum state discrimination bounds for finite sample size.
\newblock \emph{Journal of Mathematical Physics}, 53:\penalty0 122205, 2012.
\newblock \doi{10.1063/1.4768252}.

\bibitem[Conlon et~al.(2025)Conlon, Koh, Shajilal, Sidhu, Lam, and
  Assad]{conlon2025}
Lorc{\'a}n~O. Conlon, Jin~Ming Koh, Biveen Shajilal, Jasminder~S. Sidhu,
  Ping~Koy Lam, and Syed~M. Assad.
\newblock Attainability of quantum state discrimination bounds with collective
  measurements on finite copies.
\newblock \emph{Physical Review A}, 111:\penalty0 022438, 2025.
\newblock \doi{10.1103/PhysRevA.111.022438}.

\bibitem[Simpson et~al.(2026)Simpson, Palias, and Jose]{simpson2026}
Jacob~Paul Simpson, Efstratios Palias, and Sharu~Theresa Jose.
\newblock Sample complexity of composite quantum hypothesis testing.
\newblock In \emph{Proceedings of the 2026 IEEE International Symposium on
  Information Theory (ISIT)}, 2026.
\newblock \doi{10.1109/ISIT62367.2026.11654009}.
\newblock arXiv:2601.08588 [quant-ph].

\bibitem[Calsamiglia et~al.(2010)Calsamiglia, de~Vicente, Mu{\~n}oz-Tapia, and
  Bagan]{calsamiglia2010}
John Calsamiglia, Julio~I. de~Vicente, Ram{\'o}n Mu{\~n}oz-Tapia, and Emilio
  Bagan.
\newblock Local discrimination of mixed states.
\newblock \emph{Physical Review Letters}, 105:\penalty0 080504, 2010.
\newblock \doi{10.1103/PhysRevLett.105.080504}.

\bibitem[Higgins et~al.(2011)Higgins, Doherty, Bartlett, Pryde, and
  Wiseman]{higgins2011}
B.~L. Higgins, A.~C. Doherty, S.~D. Bartlett, G.~J. Pryde, and H.~M. Wiseman.
\newblock Multiple-copy state discrimination: Thinking globally, acting
  locally.
\newblock \emph{Physical Review A}, 83:\penalty0 052314, 2011.
\newblock \doi{10.1103/PhysRevA.83.052314}.

\bibitem[Kennedy(1973)]{kennedy1973}
Robert~S. Kennedy.
\newblock A near-optimum receiver for the binary coherent state quantum
  channel.
\newblock Quarterly Progress Report 108, Research Laboratory of Electronics,
  Massachusetts Institute of Technology, 1973.
\newblock URL \url{http://hdl.handle.net/1721.1/56346}.

\bibitem[Dolinar(1973)]{dolinar1973}
Samuel~J. Dolinar, Jr.
\newblock An optimum receiver for the binary coherent state quantum channel.
\newblock Quarterly Progress Report 111, Research Laboratory of Electronics,
  Massachusetts Institute of Technology, 1973.
\newblock URL \url{http://hdl.handle.net/1721.1/56414}.

\bibitem[Takeoka and Sasaki(2008)]{takeoka2008}
Masahiro Takeoka and Masahide Sasaki.
\newblock Discrimination of the binary coherent signal: {Gaussian}-operation
  limit and simple non-{Gaussian} near-optimal receivers.
\newblock \emph{Physical Review A}, 78:\penalty0 022320, 2008.
\newblock \doi{10.1103/PhysRevA.78.022320}.

\bibitem[Wittmann et~al.(2008)Wittmann, Takeoka, Cassemiro, Sasaki, Leuchs, and
  Andersen]{wittmann2008}
Christoffer Wittmann, Masahiro Takeoka, Kati{\'u}scia~N. Cassemiro, Masahide
  Sasaki, Gerd Leuchs, and Ulrik~L. Andersen.
\newblock Demonstration of near-optimal discrimination of optical coherent
  states.
\newblock \emph{Physical Review Letters}, 101:\penalty0 210501, 2008.
\newblock \doi{10.1103/PhysRevLett.101.210501}.

\bibitem[Yuan et~al.(2020)Yuan, Zhao, Han, and Cheng]{yuan2020lcomm}
Renzhi Yuan, Mufei Zhao, Shuai Han, and Julian Cheng.
\newblock {Kennedy} receiver using threshold detection and optimized
  displacement under thermal noise.
\newblock \emph{IEEE Communications Letters}, 24:\penalty0 1313--1317, 2020.
\newblock \doi{10.1109/LCOMM.2020.2980537}.

\bibitem[Yuan et~al.(2021)Yuan, Zhao, Han, and Cheng]{yuan2021tcomm}
Renzhi Yuan, Mufei Zhao, Shuai Han, and Julian Cheng.
\newblock Optimally displaced threshold detection for discriminating binary
  coherent states using imperfect devices.
\newblock \emph{IEEE Transactions on Communications}, 69:\penalty0 2546--2556,
  2021.
\newblock \doi{10.1109/TCOMM.2020.3048341}.

\bibitem[Bugacov et~al.(1995)Bugacov, Piraux, Pont, and
  Shakeshaft]{bugacov1995}
Alejandro Bugacov, Bernard Piraux, Marcel Pont, and Robin Shakeshaft.
\newblock Asymmetry in ionization of oriented {Rydberg} states of hydrogen by a
  half-cycle pulse.
\newblock \emph{Physical Review A}, 51:\penalty0 4877--4880, 1995.
\newblock \doi{10.1103/PhysRevA.51.4877}.

\bibitem[Klaiber et~al.(2009)Klaiber, Dimitrovski, and Briggs]{klaiber2009}
Michael Klaiber, Darko Dimitrovski, and John~S. Briggs.
\newblock Magnus expansion for laser-matter interaction: Application to generic
  few-cycle laser pulses.
\newblock \emph{Physical Review A}, 79:\penalty0 043402, 2009.
\newblock \doi{10.1103/PhysRevA.79.043402}.

\bibitem[Rosanov et~al.(2023)Rosanov, Arkhipov, Arkhipov, and
  Pakhomov]{rosanov2023}
Nikolay~N. Rosanov, Mikhail~V. Arkhipov, Rostislav~M. Arkhipov, and Anton~V.
  Pakhomov.
\newblock Half-cycle electromagnetic pulses and pulse electric area.
\newblock \emph{Contemporary Physics}, 64:\penalty0 224--243, 2023.
\newblock \doi{10.1080/00107514.2024.2376424}.

\bibitem[Lopp and Mart{\'i}n-Mart{\'i}nez(2021)]{lopp2021}
Richard Lopp and Eduardo Mart{\'i}n-Mart{\'i}nez.
\newblock Quantum delocalization, gauge, and quantum optics: Light-matter
  interaction in relativistic quantum information.
\newblock \emph{Physical Review A}, 103:\penalty0 013703, 2021.
\newblock \doi{10.1103/PhysRevA.103.013703}.

\bibitem[Mohr et~al.(2025)Mohr, Newell, Taylor, and Tiesinga]{mohr2025codata}
Peter~J. Mohr, David~B. Newell, Barry~N. Taylor, and Eite Tiesinga.
\newblock {CODATA} recommended values of the fundamental physical constants:
  2022.
\newblock \emph{Reviews of Modern Physics}, 97:\penalty0 025002, 2025.
\newblock \doi{10.1103/RevModPhys.97.025002}.

\bibitem[Antognini et~al.(2013{\natexlab{b}})Antognini, Nez, Schuhmann, Amaro,
  Biraben, Cardoso, Covita, Dax, Dhawan, Diepold, Fernandes, Giesen, Gouvea,
  Graf, H{\"a}nsch, Indelicato, Julien, Kao, Knowles, Kottmann, Le~Bigot, Liu,
  Lopes, Ludhova, Monteiro, Mulhauser, Nebel, Rabinowitz, dos Santos, Schaller,
  Schwob, Taqqu, Veloso, Vogelsang, and Pohl]{antognini2013}
Aldo Antognini, Fran{\c{c}}ois Nez, Karsten Schuhmann, Fernando~D. Amaro,
  Fran{\c{c}}ois Biraben, Jo{\~a}o M.~R. Cardoso, Daniel~S. Covita, Andreas
  Dax, Satish Dhawan, Marc Diepold, Lu{\'i}s M.~P. Fernandes, Adolf Giesen,
  Andrea~L. Gouvea, Thomas Graf, Theodor~W. H{\"a}nsch, Paul Indelicato, Lucile
  Julien, Cheng-Yang Kao, Paul Knowles, Franz Kottmann, Eric-Olivier Le~Bigot,
  Yi-Wei Liu, Jos{\'e} A.~M. Lopes, Livia Ludhova, Cristina M.~B. Monteiro,
  Fran{\c{c}}oise Mulhauser, Tobias Nebel, Paul Rabinowitz, Joaquim M.~F. dos
  Santos, Lukas~A. Schaller, Catherine Schwob, David Taqqu, Jo{\~a}o F. C.~A.
  Veloso, Jan Vogelsang, and Randolf Pohl.
\newblock Proton structure from the measurement of $2s$--$2p$ transition
  frequencies of muonic hydrogen.
\newblock \emph{Science}, 339:\penalty0 417--420, 2013{\natexlab{b}}.
\newblock \doi{10.1126/science.1230016}.

\bibitem[Uehling(1935)]{uehling1935}
Edwin~A. Uehling.
\newblock Polarization effects in the positron theory.
\newblock \emph{Physical Review}, 48:\penalty0 55--63, 1935.
\newblock \doi{10.1103/PhysRev.48.55}.

\bibitem[Garc{\'i}a~Daza et~al.(2012)Garc{\'i}a~Daza, Kelkar, and
  Nowakowski]{garciadaza2012}
F.~A. Garc{\'i}a~Daza, N.~G. Kelkar, and M.~Nowakowski.
\newblock Breit equation with form factors in the hydrogen atom.
\newblock \emph{Journal of Physics G: Nuclear and Particle Physics},
  39:\penalty0 035103, 2012.
\newblock \doi{10.1088/0954-3899/39/3/035103}.

\bibitem[Schwinger(1948)]{schwinger1948}
Julian Schwinger.
\newblock On quantum-electrodynamics and the magnetic moment of the electron.
\newblock \emph{Physical Review}, 73:\penalty0 416--417, 1948.
\newblock \doi{10.1103/PhysRev.73.416}.

\bibitem[Sommerfield(1957)]{sommerfield1957}
Charles~M. Sommerfield.
\newblock Magnetic dipole moment of the electron.
\newblock \emph{Physical Review}, 107:\penalty0 328--329, 1957.
\newblock \doi{10.1103/PhysRev.107.328}.

\bibitem[Aoyama et~al.(2019)Aoyama, Kinoshita, and Nio]{aoyama2019}
Tatsumi Aoyama, Toichiro Kinoshita, and Makiko Nio.
\newblock Theory of the anomalous magnetic moment of the electron.
\newblock \emph{Atoms}, 7:\penalty0 28, 2019.
\newblock \doi{10.3390/atoms7010028}.

\bibitem[Schneider et~al.(1993)Schneider, Greiner, and Soff]{schneider1993}
S.~M. Schneider, W.~Greiner, and G.~Soff.
\newblock {K\"all\'en--Sabry} energy shift for hydrogen-like atoms with finite
  size nuclei.
\newblock \emph{Journal of Physics B: Atomic, Molecular and Optical Physics},
  26:\penalty0 L529--L534, 1993.
\newblock \doi{10.1088/0953-4075/26/17/001}.

\bibitem[Bodwin et~al.(1985)Bodwin, Yennie, and Greg{\'o}rio]{bodwin1985}
Geoffrey~T. Bodwin, Donald~R. Yennie, and M.~A. Greg{\'o}rio.
\newblock Recoil effects in the hyperfine structure of {QED} bound states.
\newblock \emph{Reviews of Modern Physics}, 57:\penalty0 723--782, 1985.
\newblock \doi{10.1103/RevModPhys.57.723}.

\bibitem[Salpeter(1952)]{salpeter1952}
E.~E. Salpeter.
\newblock Mass corrections to the fine structure of hydrogen-like atoms.
\newblock \emph{Physical Review}, 87:\penalty0 328--343, 1952.
\newblock \doi{10.1103/PhysRev.87.328}.

\end{thebibliography}

\end{document}